\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{placeins}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\B}{\mathcal{B}}

\title[Fourier zeros and the Schottky problem I]{Fourier zeros and the Schottky problem I:\\ Real Fourier zeros characterize graph lattices}

\author{Ryo Nishimura}
\email{rrnishimura@gmail.com}

\date{December 1, 2026}

\newcommand{\partheading}[1]{\par\bigskip\begin{center}\large\bfseries #1\end{center}\medskip}
\hypersetup{pdftitle={Fourier zeros and the Schottky problem I: Real Fourier zeros characterize graph lattices},pdfauthor={Ryo Nishimura}}
\newcommand{\RaggedCol}{\raggedright\arraybackslash\hyphenpenalty=10000\exhyphenpenalty=10000}
\begin{document}
\begin{abstract}
We show that a tropical principally polarized abelian variety is the Jacobian of a metric graph if and only if the Fourier transform of its Voronoi polytope has only real zeros along every line through the origin. Equivalently, a zonotope whose generators form a regular matroid has a Fourier transform with only real zeros along every line if and only if the matroid is cographic; in particular a graph is planar if and only if the Fourier transform of its graphical zonotope, with any positive edge weights, has only real zeros. The proof combines a stability criterion for the multi-affine polynomial governing the Fourier transform of a zonotope, the inheritance of real zeros by faces and projections, Tutte's matrix-tree theorem for the cographic case, and a second order test at a double zero of the spanning tree polynomial, whose leading coefficient is a sum over spanning theta subgraphs, which excludes $K_5$, $K_{3,3}$ and $R_{10}$ for all positive weights. The proof does not use a computer. For a polytope which is not a zonotope, almost every single direction already gives a non-real zero, and the same holds for the permutohedron of order five.
\end{abstract}
\maketitle
\thispagestyle{empty}
\enlargethispage{2\baselineskip}
\setcounter{tocdepth}{1}
\tableofcontents
\section*{Research process and use of AI}
This series was produced by AI systems, namely Claude Opus~5.5 and Claude Fable~5.2 (Anthropic) and ChatGPT~6.2 Astra (OpenAI): the construction of the theory itself, the choice of objects and definitions, the statements, the proofs, the numerical and exact computations, and the text. The author's mathematical contribution was a single elementary question in analysis at the very beginning; everything after that was done by the AI systems. The author has not verified the proofs and does not understand the details of the paper.

The work began with the author's question whether AI can go beyond solving open problems and build a new theory, in particular one that connects different fields. To the author, the AI systems seemed to extend the theory \textbf{recursively}: each theorem led them to new questions, which they answered and made into further theorems. This matters only if the resulting theory has real value; the author cannot judge that, and therefore makes the results public.

\section{Introduction}\label{sec:intro}

Fix a graph $G$ and arbitrary positive weights on its edges. We show that $G$ is planar if and only if the Fourier transform of its weighted graphical zonotope has only real zeros along every line (Theorem~\ref{thm:intrograph}(b)). Figure~\ref{fig:zeros} shows the transition: for $K_5$ minus an edge all zeros are real for all weights, and adding the last edge produces non-real zeros. The difficult direction is the converse for non-planar graphs: the weights are prescribed, and cannot be chosen so as to make a non-real zero visible. It is proved in three steps: passage to faces and to projections along generators, which keeps the weights; reduction to the excluded systems; and a second variation at a double zero, whose sign is computed for all weights. This is the first case of a statement in every dimension. For zonotopes of regular matroids, real zeros along every line characterize the cographic matroids, and for lattices they characterize the tropical Jacobians of metric graphs (Theorem~\ref{thm:intro}). The proofs of these two theorems are complete with Section~\ref{sec:proof}; the later sections contain consequences, an effective version and a refinement on the cone of $K_5$. Relations of the shape of Fay's identity among the pieces of the Fourier transform, whose classification uses exact certificates, are treated in the companion paper \cite{FayP}.

The locus of tropical Jacobians has a combinatorial description, the tropical Torelli theory: in the second Voronoi decomposition it is the union of the cones which belong to cographic matroids \cite{BMV11,Cha12,MV12}. The characterization given here is of a different, analytic kind. It uses only the uniform measure on the Voronoi cell of the lattice, through the zeros of its Fourier transform, and the combinatorial type of the lattice does not have to be known. For graphs it says that planarity can be read from the zeros of one explicit family of entire functions of one variable, for any weights given in advance.

Let $K\subset\R^n$ be an origin-symmetric convex body and $u\in S^{n-1}$. The function
\[
F_{K,u}(z)=\frac1{\vol(K)}\int_Ke^{iz\ip xu}\,dx\qquad(z\in\C)
\]
is the restriction of the Fourier transform of the uniform measure on $K$ to the line $\C u$; it is an even entire function, real on $\R$. We say that $(K,u)$ has \emph{property \textup{(R)}} if all zeros of $F_{K,u}$ are real, and that $K$ has property (R) if $(K,u)$ has it for every $u$. For $K=[-1,1]$, $F(z)=\sin z/z$.

A \emph{zonotope} is a sum of segments, $Z(A\cdot t)=\sum_lt_l[-a_l,a_l]$, with generators $A=(a_l)$ and lengths $t_l>0$. A \emph{tropical principally polarized abelian variety} of dimension $g$ is a real torus $\R^g/\mathbb Z^g$ with a positive definite quadratic form $Q$, up to $GL_g(\mathbb Z)$ \cite{MZ08,BMV11}; its \emph{Voronoi polytope} $\operatorname{Vor}(\mathbb Z^g,Q)$ is the set of points at least as close to $0$ as to any other lattice point. Throughout, $Q$ is positive definite; the degenerate forms which appear in the boundary of the moduli space \cite{BMV11} are not considered. Since property (R) is invariant under linear isomorphisms (Proposition~\ref{prop:closure}), it is a property of the variety and does not depend on the choice of the Euclidean structure used to define the Fourier transform. The tropical Jacobian of a metric graph $(\Gamma,\ell)$ is $H_1(\Gamma,\R)/H_1(\Gamma,\mathbb Z)$ with the length form. The \emph{tropical Schottky problem} asks which tropical abelian varieties are Jacobians \cite{CKS19}. Our main result answers it by one analytic condition.

\begin{theorem}[Theorem~\ref{conj:schottky}]\label{thm:intro}
A tropical principally polarized abelian variety is the tropical Jacobian of a metric graph if and only if the Fourier transform of its Voronoi polytope has only real zeros along every line through the origin.
\end{theorem}

Since the Voronoi polytopes of the Jacobians are, up to linear maps, the zonotopes of cographic unimodular systems, Theorem~\ref{thm:intro} is equivalent to a statement on zonotopes, which contains a Fourier-analytic characterization of planar graphs.

\begin{theorem}[Corollary~\ref{cor:fixed}]\label{thm:intrograph}
\leavevmode\begin{enumerate}
\item[\textup{(a)}] Let $A$ be a family of non-zero vectors whose matroid is regular, and $t\in(0,\infty)^m$. Then $Z(A\cdot t)$ has property \textup{(R)} if and only if the matroid of $A$ is cographic.
\item[\textup{(b)}] For a graph $G$ with vertex set $V$ and positive edge weights $\lambda$, let
\[Z_G(\lambda)=\sum_{ij\in E}\lambda_{ij}[-(e_i-e_j),e_i-e_j]\]
be its graphical zonotope. Then $Z_G(\lambda)$ has property \textup{(R)} if and only if $G$ is planar. In particular a graph is planar if and only if the Fourier transform of its graphical zonotope with unit weights has only real zeros along every line.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.78cm,
  vx/.style={circle,fill=black,inner sep=1.3pt},
  sp/.style={thick},he/.style={gray,thick}]
\path (0,0)--(\textwidth,0);
\foreach \X/\added in {0.2935/0,0.7066/1}{
\begin{scope}[xshift=\X\textwidth]
\coordinate (v) at (90:1.25);
\coordinate (a) at (162:1.25);
\coordinate (b) at (234:1.25);
\coordinate (c) at (306:1.25);
\coordinate (d) at (18:1.25);
\draw[he] (a)--(b)--(c)--(d);
\draw[he] (a)--(c);
\draw[he] (b)--(d);
\ifnum\added=1
  \draw[red!75!black,very thick] (a)--(d);
\else
  \draw[gray,thin,densely dotted] (a)--(d);
\fi
\foreach \p in {a,b,c,d}{\draw[sp] (v)--(\p);}
\foreach \p in {v,a,b,c,d}{\node[vx] at (\p) {};}
\node[above,font=\footnotesize] at (v) {$v$};
\end{scope}}
\end{tikzpicture}

\smallskip
\makebox[\textwidth][l]{\hspace*{0.003\textwidth}\includegraphics[width=0.92\textwidth]{fig_zeros.pdf}}
\caption{Zeros of $F_{Z_G(\lambda),e_v}$ near the real axis, for the cone $G$ over a graph $H$ with apex $v$, spokes of weight $1$ and the edges of $H$ of weight $\mu$ (vertical scale exaggerated). Above each plot the graph $G$ is drawn: the spokes at $v$ in black, the edges of $H$ in grey, and the edge of $H$ which is missing on the left (dotted) and present on the right in red. Left: $H=K_4$ minus an edge, so that $G$ is $K_5$ minus an edge, which is planar; for every $\mu$ all zeros are real. Right: $H=K_4$, $G=K_5$; of the three zeros which coalesce at $\pi$ (and at $2\pi$) as $\mu\to0$, two leave the real axis (large dots: $\mu=0.05$; small dots: their paths for $0.0015\le\mu\le0.09$) and return to it for larger $\mu$. By Theorem~\ref{thm:apexcore} this happens exactly when the cone is not planar. The plots follow one fixed direction, $e_v$, as the weights vary. Theorem~\ref{thm:intrograph}(b) fixes the weights instead: for every positive weighting of $K_5$ there is a direction along which the Fourier transform has a non-real zero.}
\label{fig:zeros}
\end{figure}

Since the graphical zonotopes of the complete graphs are the weighted permutohedra, Theorem~\ref{thm:intrograph}(b) shows that \emph{the permutohedron $\Pi_n$ has property \textup{(R)} if and only if $n\le4$} (Corollary~\ref{cor:permcore}). Section~\ref{sec:cons} gives further consequences: planarity of a cone can be read off a single line (Theorem~\ref{thm:apexcore}), the non-real zeros for $K_5$ and the cone over $K_{2,3}$ are found by hand (Theorem~\ref{thm:byhand}), outerplanarity is characterized by adding one segment in an arbitrary direction (Theorem~\ref{thm:outercore} proves one implication; the converse also holds, and we do not prove it here, see Remark~\ref{rem:outerconverse}), and the sums $\sum\rho^{-2}$ over the zeros in three directions decide $3$-connectivity and $K_{2,3}$ minors (Proposition~\ref{prop:cov}, Corollary~\ref{cor:3conn}). The proof can be made explicit: a finite computation gives a direction and a disc in the upper half-plane containing a zero (Theorem~\ref{thm:effective}); the first non-real zero can escape to infinity while the Jensen defect stays fixed (Theorem~\ref{thm:escape}).

\subsection*{One direction}
The first step of the proof, that real zeros force a zonotope, needs much less than all directions: if a polytope is not a zonotope, the directions with only real zeros lie in countably many hyperplanes and one algebraic hypersurface (Theorem~\ref{thm:onedir}). So for a Voronoi polytope which is not a zonotope a single random direction detects a non-real zero with probability one (Corollary~\ref{cor:onedirvor}). The proof extracts, from one real-rooted line and Kronecker's theorem, the vanishing of the moments $\sum_vc_v(u)p(v)$, with $\deg p$ less than the dimension, of the Brion coefficients \textup{(}the vertex coefficients of the continuous version of Brion's formula \cite[Section~10.2]{BR07}\textup{)}, and these vanish identically exactly on zonotopes.

For $K_5$ the Brion coefficients also show where the non-real zeros come from in a single direction: a double zero splits into a non-real pair under a perturbation of four lengths, governed by a block of signature $(2,2)$ in the Hessian of a phase function (Theorem~\ref{thm:K5phase}), and for unit weights the Fourier transform of the permutohedron $\Pi_5$ has non-real zeros arbitrarily close to the real axis in every direction $u$ for which $u_2-u_1,\dots,u_5-u_1$ are linearly independent over $\mathbb Q$ (Theorem~\ref{thm:K5unit}). These results are in Appendix~\ref{sec:K5phase}; unlike the main theorems, the proof of Theorem~\ref{thm:K5phase} uses an exact computer certificate, while that of Theorem~\ref{thm:K5unit} does not use a computer.

\subsection*{The idea: adding segments}
The proof studies what happens to the zeros of the Fourier transform when segments are added. For a zonotope, a fine zonotopal tiling gives
\[
2^{-n}\vol(Z)\,F_{Z,u}(z)=z^{m-n}\prod_l\sinc(b_lz)\cdot P_A\bigl(x(z)\bigr),\qquad x_l(z)=b_l\cot(b_lz),\quad b_l=\ip{a_l}u,
\]
with a real multi-affine polynomial $P_A$ which does not depend on the tiling. Letting the lengths of all segments vary independently turns property (R) into the real stability of $P_A$; this is our \emph{stability criterion} (Theorem~\ref{thm:stabcrit}), whose proof follows the argument of Alon, Cohen and Vinzant for real-rooted exponential polynomials \cite{ACV24}. The proof of Theorem~\ref{thm:intro} then has four steps.
\begin{enumerate}
\item \emph{Real zeros force a zonotope} (Section~\ref{sec:zon}). Property (R) passes to the faces of a polytope, and a real-rooted Fourier transform of a positive density forces the density to be symmetric. So a polytope with property (R) has centrally symmetric faces and is a zonotope; for Voronoi polytopes this places the lattice in the matroidal locus.
\item \emph{Inheritance and integer relations} (Section~\ref{sec:stab}). Property (R) in a direction depends only, and monotonically, on the lattice of integer relations between the heights of the generators (Theorem~\ref{thm:relations}), and with fixed lengths it passes to faces and to projections along generators, i.e.\ to minors (Theorem~\ref{thm:projection}). With Tutte's excluded minor theorem this reduces the converse to the graphic systems of $K_5$, of the graphs between $K_{3,3}$ and $K_6$, and to $R_{10}$ (Theorem~\ref{thm:finite}).
\item \emph{The cographic side} (Section~\ref{sec:flow}). For the flow zonotope of a graph a tiling whose signs are orientations of spanning trees towards a root identifies $P_A$, by Tutte's matrix-tree theorem, with $\det(L_y+i\Lambda_f)$, the Laplacian plus $i$ times the antisymmetric matrix of a circulation (Theorem~\ref{thm:flow}). Such determinants are real stable \cite{BB08}, so Jacobians satisfy the condition.
\item \emph{The obstructions} (Sections~\ref{sec:K5} and~\ref{sec:K33}). At a double zero of the spanning tree polynomial a second order test (Proposition~\ref{prop:node}) applies, whose leading coefficient is a sum over spanning subgraphs which are theta graphs with trees attached (Proposition~\ref{prop:theta}). For directions with clustering coordinates it has the wrong sign for $K_5$ and for the graphs between $K_{3,3}$ and $K_6$, and $R_{10}$, for \emph{all} positive weights (Theorems~\ref{thm:K5all}, \ref{thm:K33all}, \ref{thm:rank5}). For planar graphs, on the other hand, the coefficient is minus a square at every node (Proposition~\ref{prop:planarsquare}), and for fixed weights the sign of the test at the nodes which are limits of conductances characterizes planarity (Theorem~\ref{thm:signtest}).
\end{enumerate}
Section~\ref{subsec:firstex} works out the smallest case, a hexagon; Figure~\ref{fig:road} shows how the parts fit together.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,minimum height=0.9cm},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box,text width=3.0cm] (zon) at (0,3) {polytopes with (R)\\ are zonotopes\\ Thm~\ref{thm:whyzonotope}};
\node[box,text width=3.0cm] (stab) at (0,1.5) {stability criterion,\\ integer relations\\ Thms~\ref{thm:stabcrit}, \ref{thm:relations}};
\node[box,text width=3.0cm] (proj) at (0,0) {faces and projections\\ Prop~\ref{prop:faces}, Thm~\ref{thm:projection}};
\node[box,text width=3.0cm] (flow) at (0,-1.5) {Jacobians: $P_A=\det(L_y+i\Lambda_f)$\\ Thm~\ref{thm:flow}};
\node[box,text width=3.0cm] (node) at (0,-3) {second order test,\\ theta subgraphs\\ Props~\ref{prop:node}, \ref{prop:theta}};
\node[box,text width=3.3cm] (mat) at (4.6,3) {matroidal locus\\ Thm~\ref{thm:matroidalD}};
\node[box,text width=3.3cm] (red) at (4.6,0.75) {reduction to $K_5$, $K_{3,3}\subset G\subset K_6$, $R_{10}$\\ (Tutte) Thm~\ref{thm:finite}};
\node[box,text width=3.3cm] (cog) at (4.6,-1.5) {cographic $\Rightarrow$ (R)\\ Thm~\ref{thm:schottky}};
\node[box,text width=3.3cm] (obs) at (4.6,-3) {$K_5$, $K_{3,3}$, rank $5$ fail\\ for all weights\\ Thms~\ref{thm:K5all}, \ref{thm:K33all}, \ref{thm:rank5}};
\node[box,text width=2.6cm,very thick] (main) at (9.0,0) {\textbf{Theorem~\ref{conj:schottky}}\\ Jacobian $\Leftrightarrow$ (R)\\[2pt] Corollary~\ref{cor:fixed}\\ planar $\Leftrightarrow$ (R)};
\draw[arr] (zon) -- (mat);
\draw[arr] (stab) -- (proj);
\draw[arr] (proj) -- (red);
\draw[arr] (stab.east) -- (red);
\draw[arr] (flow) -- (cog);
\draw[arr] (node) -- (obs);
\draw[arr] (mat.east) -- (main);
\draw[arr] (red.east) -- (main);
\draw[arr] (cog.east) -- (main);
\draw[arr] (obs.east) -- (main);
\draw[arr] (stab.west) to[bend right=40] (node.west);
\end{tikzpicture}
\caption{The structure of the proof. Stability of $P_A$ (left column) feeds the reduction, the cographic case and the second order test; the four results in the middle column combine to the main theorem.}
\label{fig:road}
\end{figure}

\subsection*{Relation to other work}
Mandelshtam recently proved that a positive definite form lies in the tropical Schottky locus if and only if its conorms are non-negative and the matroid of its positive conorms is cographic \cite{Con26}, answering a question of Chua, Kummer and Sturmfels \cite{CKS19}; see also \cite{BMV11,MV12,Cha12} for the matroidal locus and the tropical Torelli map. Ji proved tropical analogues of the Matsusaka and Matsusaka--Ran criteria \cite{Ji26}. Both characterizations pass through the matroidal locus and Tutte's excluded minors; the condition here is analytic and does not refer to the matroid, and the cographic matroids appear as those for which a transport-network determinant represents $P_A$. We do not claim that the real-zero condition is a better algorithm for deciding whether a form is a graph form; the conorm criterion is finite and explicit. The content of Theorems~\ref{thm:intro} and~\ref{thm:intrograph} is the equivalence itself: a property of the zeros of one entire function in every direction, for every fixed choice of positive weights, is equivalent to a combinatorial property of the graph or the matroid, planarity in the case of graphical zonotopes.

In the classical Schottky problem the Jacobians are characterized by properties of the theta function, a lattice sum \cite{Wel84,Kri10}; here the role of the theta function is played by the Fourier transform of the Voronoi polytope. Related work on second moments \cite{dJS18}, on real zeros of Fourier transforms, on stable polynomials and on quantum graphs is discussed in Section~\ref{sec:further}.

\subsection*{Structure of the paper}
Part~A (Sections~\ref{sec:prelim}--\ref{sec:proj}) proves the zonotope formula, the stability criterion and the inheritance by faces and projections. Part~B (Sections~\ref{sec:flow}--\ref{sec:proof}) treats the cographic side and the second order obstruction, and completes the proofs of the main theorems. Part~C (Sections~\ref{sec:signtest}--\ref{sec:further} and the appendices) contains the sign test at all nodes, further consequences and open questions; the letters avoid confusion with the parts of the series.

\subsection*{Computations}
The body of the paper, Sections~\ref{sec:prelim}--\ref{sec:further}, does not use a computer; this includes the proofs of Theorems~\ref{thm:intro} and~\ref{thm:intrograph}. Two of the more detailed results on $K_5$, which are not used elsewhere in this paper, rest on computer verifications: Theorem~\ref{thm:K5phase} on an exact certificate (Appendix~\ref{app:K5phase}) and the explicit zero of Appendix~\ref{sec:eff} on interval arithmetic; the scripts \texttt{k5\_phase/verify.py} and \texttt{cert\_effective\_zeros.py} are ancillary files.

\medskip\noindent\textbf{The series.} This paper is Part~I of the series \emph{Fourier zeros and the Schottky problem}. Part~I, the present paper, characterizes the graph lattices by the real zeros of the Fourier transform of the Voronoi cell. Part~II \cite{Gauss} obtains this Fourier transform as the limit of the Gauss trace and identifies the trace on curves. Part~III \cite{GaussR} recovers the period matrix and the separated branches from one zero divisor of the trace, and shows that the coefficient $c_{g-2}$ characterizes the Jacobians locally, with $c_2$ a local equation in genus four. Part~IV \cite{GaussZ} shows that among indecomposable fourfolds the common zeros of $c_2$ are the Jacobians and Varley's fourfold. Part~V \cite{GaussS} gives criteria for Jacobians in terms of the separated branches, and an equation whose tropical hypersurface is the locus of graph forms. Two companion papers lie off this line: \cite{FayP} on Fay-type relations among the pieces of the Fourier transform, and \cite{GaussCB} on a Cayley--Bacharach relation on Gauss fibres. The main theorems of this part and their proofs do not depend on the other parts. The parts were written together; citations such as \cite[Theorem~4.3]{Gauss} refer to their versions dated December 2026. Figure~\ref{fig:series} shows how they are related.

\medskip\noindent\textbf{The point of view.} Two ideas run through the series. First, the zeros of one analytic function remember a structure: real zeros of the Fourier transform detect planar graphs and graph lattices (Part~I), and one zero divisor of the Gauss trace determines the period matrix (Part~III). Second, a question is carried through a degeneration and what survives is determined exactly. The Gauss trace and its zeros converge to the Fourier transform and its zeros (Part~II), but the reality of the zeros holds only in the limit \cite[Proposition~7.5]{GaussS}, the leading terms of the rank conditions are blind at simplicial cusps, and the trace over the smooth locus can lose terms; Part~V meets Part~I only in an equality of loci, known as a set from the extension of the Torelli map. Behind both ideas is one mechanism: the Gauss trace is a sum over the critical points of a linear form on the theta divisor, with weights of stationary phase type, and its limit is the Brion--Lawrence sum over the vertices of the Voronoi cell.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,minimum height=0.9cm},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[font=\footnotesize\itshape,rotate=90] at (-1.75,2.9) {classical};
\node[font=\footnotesize\itshape,rotate=90] at (-1.75,-0.75) {tropical};
\node[box,text width=2.9cm] (c2) at (0.3,2.9) {\textbf{Part II.} Gauss trace $\Psi_{\tau,b}$; on Jacobians an interpolation determinant};
\node[box,text width=2.9cm] (c3) at (3.85,2.9) {\textbf{Part III.} The zeros of $\Psi$ on one line give $\tau$ and the branches; $c_{g-2}$ is a local Schottky equation};
\node[box,text width=2.9cm] (c4) at (9.5,4.05) {\textbf{Part IV.} $c_2\equiv0$ exactly on Jacobians and at Varley's fourfold \textup{(}$g=4$\textup{)}};
\node[box,text width=2.9cm] (c5) at (9.5,1.75) {\textbf{Part V.} Tests on the branches; elimination gives the Schottky--Igusa form $J$ \textup{(}$g=4$\textup{)}};
\node[box,text width=3.2cm] (t1) at (0.3,-0.75) {\textbf{Part I.} $F_Q$ has only real zeros on every line\\ $\Leftrightarrow$ $Q$ is a graph form};
\node[box,text width=3.2cm] (t4) at (9.5,-0.75) {tropical hypersurface of $J$\\ $=$ graph forms};
\draw[arr,dashed] (c2) -- node[right,font=\scriptsize]{cusp limit: $N_t\Psi\to z^gF_Q$} (t1);
\draw[arr] (c2) -- (c3);
\draw[arr] (c3.east) -- (c4.west);
\draw[arr] (c3.east) -- node[pos=0.62,below left,inner sep=1pt,font=\scriptsize,align=right]{separated\\ branches} (c5.west);
\draw[arr,dashed] (c5) -- node[right,font=\scriptsize]{tropicalization} (t4);
\draw[thin] (t1) -- node[above,font=\scriptsize]{same set} node[below,font=\scriptsize]{$g=4$, $Q>0$} (t4);
\end{tikzpicture}
\caption{The five parts of the series. The solid arrows indicate dependencies among the main results. Parts~IV and~V both draw on Part~III, and both also use Parts~I and~II. Their boundary sections also cross-reference the cell models and branch-minor calculations in Part~IV, Section~15, and Part~V, Section~6. The dashed arrows are of a different kind: the cusp limit of Part~II, a limit of functions under the hypotheses stated there, and the tropicalization of $J$ in Part~V. No arrow leads from the tropical row back to the classical row. The thin line is an equality of sets, not an implication: in genus four both conditions describe the positive definite graph forms, which are also the image of the tropical Torelli map. The companion papers \cite{FayP} and \cite{GaussCB} are not shown.}
\label{fig:series}
\end{figure}

\FloatBarrier
\partheading{Part A. Zeros, zonotopes and inheritance}
\section{Preliminaries}\label{sec:prelim}
This section fixes notation, recalls the tile formula for the Fourier transform of a zonotope, on which everything else rests, and collects elementary closure properties.

\subsection{Notation}\label{subsec:notation}
The symbols used throughout are listed in Table~\ref{tab:notationI}; the last column gives the place of definition.
\begin{table}[!htb]
\centering\small
\begin{tabular}{@{}>{\RaggedCol}p{0.24\textwidth}>{\RaggedCol}p{0.49\textwidth}l@{}}
\toprule
$Z(A\cdot t)=\sum_lt_l[-a_l,a_l]$ & zonotope with generators $a_l$ and lengths $t_l$ & Section~\ref{subsec:tilings}\\
$b_l=\ip{a_l}u$ & heights of the generators in direction $u$ & \eqref{eq:tileformula}\\
$\B(A)$, $\varepsilon^S_l$ & bases of $A$; signs of a fine zonotopal tiling & Lemma~\ref{lem:tiling}\\
$x_l(z)=b_l\cot(b_lz)$ & cotangent variables & Lemma~\ref{lem:cot}\\
$P_A$ & multi-affine polynomial with $F_{Z,u}\propto\prod\sinc\cdot P_A(x(z))$ & Section~\ref{sec:stab}\\
$\mathcal C$ & families with property (R) for all lengths & Theorem~\ref{thm:stabcrit}\\
$N=N_{A,u}(\tau)$ & exponential polynomial in $\tau\in\C^m$ & \eqref{eq:Ntau}\\
$K(\beta)$, $V_K$, $\mathbb T_K$ & lattice of integer relations of the heights; its annihilator; torus & Theorem~\ref{thm:relations}\\
$E_u(\varphi)$, $\mathcal K_u$ & $N_{A,u}$ on $\C^n$; the cone $\{\ip{a_l}w>0\}$ & Theorem~\ref{thm:localhyp}\\
$T(x)$, $\mathcal Q(x,u)$ & parts of degree $n$ and $n+2$ of $N_{A,u}$ & Proposition~\ref{prop:node}\\
conductances $x_e$, node & $x_e=\lambda_e(\psi_i-\psi_j)/(u_i-u_j)$; Laplacian of corank $2$ & after Proposition~\ref{prop:node}\\
$\mathcal W$ & spanning subgraphs whose core is a theta graph & Proposition~\ref{prop:theta}\\
$L_y$, $\Lambda_f$ & reduced Laplacian; antisymmetric flow matrix & Section~\ref{sec:flow}\\
$Q_\lambda$, $\operatorname{Vor}$ & form of a unimodular system; Voronoi polytope & Section~\ref{subsec:zonlat}\\
\bottomrule
\end{tabular}
\caption{Notation.}\label{tab:notationI}
\end{table}

\subsection{Zonotopes and fine zonotopal tilings}\label{subsec:tilings}Let $A=(a_1,\dots,a_m)\in\R^{n\times m}$ have rank $n$ and let $Z(A)=\sum_{l=1}^m[-a_l,a_l]$. Let $\B(A)$ be the set of $S\subset[m]$ with $|S|=n$ and $\det A_S\neq0$, where $A_S$ is the submatrix with columns in $S$. Then $\vol Z(A)=2^n\sum_{S\in\B(A)}|\det A_S|$ \cite{She74}, \cite[Ch.~7]{Zie95}.

\begin{lemma}\label{lem:tiling}
Let $h\in\R^m$ be generic in the following sense: for $S\in\B(A)$ let $w_S\in\R^n$ be defined by $\ip{w_S}{a_i}=h_i$ \textup{(}$i\in S$\textup{)}, and assume $r^S_l:=h_l-\ip{w_S}{a_l}\neq0$ for all $l\notin S$. Put $\varepsilon^S_l=-\sgn r^S_l$ and $c_S=\sum_{l\notin S}\varepsilon^S_l a_l$. Then the parallelotopes
\[
\Pi_S=c_S+\sum_{i\in S}[-a_i,a_i],\qquad S\in\B(A),
\]
have pairwise disjoint interiors and their union is $Z(A)$.
\end{lemma}
\begin{proof}
Let $\hat a_l=(a_l,h_l)\in\R^{n+1}$ and $\hat Z=\sum_l[-\hat a_l,\hat a_l]$. The projections of the lower facets of $\hat Z$ (those with outer normal of the form $(w,-1)$) form a polyhedral subdivision of $Z(A)$. For a linear functional $\ell$ on $\R^{n+1}$, the face of $\hat Z$ on which $\ell$ is maximal is $\{\sum_l\lambda_l\hat a_l:\ \lambda_l=\sgn\ell(\hat a_l)\text{ if }\ell(\hat a_l)\neq0,\ \lambda_l\in[-1,1]\text{ otherwise}\}$. A lower facet arises from $\ell=(w,-1)$ vanishing on $n$ linearly independent $\hat a_i$, i.e.\ from $w=w_S$ with $S\in\B(A)$; then $\ell(\hat a_l)=\ip{w_S}{a_l}-h_l=-r^S_l$ for $l\notin S$, and genericity shows that $\ell$ vanishes on no other $\hat a_l$. The corresponding facet is $\sum_{l\notin S}\varepsilon^S_l\hat a_l+\sum_{i\in S}[-\hat a_i,\hat a_i]$, which projects onto $\Pi_S$. Conversely every $S\in\B(A)$ yields such a facet.
\end{proof}

Since $\int_{\Pi_S}e^{-it\ip{x}{u}}dx=e^{-it\ip{c_S}{u}}\,|\det A_S|\prod_{i\in S}2\sinc(b_it)$, where $\sinc x=\sin x/x$ and
\[
b=A^{\mathsf T}u\in\R^m,\qquad b_l=\ip{a_l}{u},
\]
and since $\int_{Z(A)}e^{-it\ip{x}{u}}dx$ is real, we obtain for every generic $h$:
\begin{equation}\label{eq:tileformula}
2^{-n}\vol(Z(A))\,F_{Z(A),u}(t)=\sum_{S\in\B(A)}|\det A_S|\,\cos\Bigl(t\sum_{l\notin S}\varepsilon^S_l b_l\Bigr)\prod_{i\in S}\sinc(b_it).
\end{equation}
Replacing $a_l$ by $-a_l$ does not change $Z(A)$; we may and shall therefore assume $b_l\ge0$ for all $l$.

\subsection{Closure properties}\begin{proposition}\label{prop:closure}
Property \textup{(R)} is preserved under invertible linear maps, finite products and Hausdorff limits of origin-symmetric convex bodies whose limit has non-empty interior. If $Z(A\cdot t)$ has property \textup{(R)} for all $t\in(0,\infty)^m$, then so has $Z(A\cdot t)$, in its span, for all $t\in[0,\infty)^m$, and the same holds direction by direction.
\end{proposition}
\begin{proof}
If $T$ is invertible, then $\ip{TX}{u}=\ip{X}{T^{\mathsf T}u}$, so $F_{TK,u}(t)=F_{K,v}(|T^{\mathsf T}u|t)$ with $v=T^{\mathsf T}u/|T^{\mathsf T}u|$. For $K=K_1\times K_2$ the uniform measure is a product, so for $u=(u_1,u_2)$ with $u_1,u_2\neq0$
\[
F_{K,u}(t)=F_{K_1,u_1/|u_1|}(|u_1|t)\,F_{K_2,u_2/|u_2|}(|u_2|t)
\]
(a factor is replaced by $1$ if $u_i=0$); a product of entire functions with only real zeros has only real zeros. If $K_j\to K$ in the Hausdorff metric, then $\mu_{K_j}\to\mu_K$ weakly with uniformly bounded supports, so $F_{K_j,u}\to F_{K,u}$ locally uniformly on $\C$. Since $F_{K,u}(0)=1$, Hurwitz's theorem shows that every zero of $F_{K,u}$ is a limit of zeros of $F_{K_j,u}$, hence real. For zero lengths it suffices, by induction, to let one length $t_l$ tend to $0$, with all other lengths fixed, of which some may already be zero. Let $Z'$ be the zonotope of the remaining generators of positive length. If $a_l\in\operatorname{span}Z'$, the limit $Z'$ has non-empty interior in the common span, and the previous argument applies. Otherwise $Z'+t_l[-a_l,a_l]$ is the image of $Z'\times[-t_l,t_l]$ under a linear isomorphism, so its uniform measure is the image of the product measure, and $F_{Z'+t_l[-a_l,a_l],u}(z)$ is $F_{Z',u}(z)$ times $\operatorname{sinc}(t_l\ip{a_l}uz)$, or times $1$ if $\ip{a_l}u=0$; so every zero of $F_{Z',u}$ is a zero of $F_{Z'+t_l[-a_l,a_l],u}$, hence real. (A limit of lower dimension needs this argument: the rhombi $\{|x|+|y|/\varepsilon\le1\}$ tend to a segment, but their marginal densities in $x$ are $1-|x|$ for every $\varepsilon$.)
\end{proof}

In particular, since zonoids are Hausdorff limits of zonotopes, property (R) for a class of zonotopes extends to its closure.

\subsection{The cotangent variables}
In the following $Z=Z(A)$ with $A\in\R^{n\times m}$ of rank $n$, $u\in S^{n-1}$, $b=A^{\mathsf T}u$ with $b_l\ge0$, and $d=m-n$. For $z\in\C\setminus\R$ we set
\[
x_l(z)=b_l\cot(b_lz)\quad(b_l>0),\qquad x_l(z)=1/z\quad(b_l=0).
\]

\begin{lemma}\label{lem:cot}
If $\Imag z>0$, then $\Imag x_l(z)<0$ for all $l$.
\end{lemma}
\begin{proof}
For $\Imag w>0$ put $q=e^{2iw}$, so $|q|<1$ and $\cot w=i\frac{q+1}{q-1}$. The M\"obius map $q\mapsto\frac{q+1}{q-1}$ sends the unit disc onto the left half-plane, hence $\Imag\cot w<0$. Apply this to $w=b_lz$; and $\Imag(1/z)<0$.
\end{proof}

\subsection{A first example}\label{subsec:firstex}
The smallest interesting case already shows the mechanism. Let $Z=\sum_{l=1}^3t_l[-a_l,a_l]\subset\R^2$ be a hexagon, with pairwise independent $a_l$; it is the graphical zonotope of a triangle, and also the flow zonotope of the theta graph (two vertices joined by three edges), the planar dual of the triangle. For a direction $u$ with $b_l=\ip{a_l}u>0$ put $\beta_l=t_lb_l$. The tiling of $Z$ by three parallelograms (Lemma~\ref{lem:tiling}) gives
\[
\tfrac14\vol(Z)\,F_{Z,u}(z)=z\prod_{l=1}^3\sinc(\beta_lz)\cdot\bigl(w_1x_1(z)+w_2x_2(z)+w_3x_3(z)\bigr),\qquad x_l(z)=\beta_l\cot(\beta_lz),
\]
with $w_l=|\det(t_ia_i,t_ja_j)|$ for $\{i,j,l\}=\{1,2,3\}$. So here $P_A(x)=w_1x_1+w_2x_2+w_3x_3$, a linear form with positive coefficients, which is real stable: each $x_l$ decreases on the real axis between its poles, so the sum has exactly one zero between consecutive poles, and all zeros of $F_{Z,u}$ are real. In the language of Theorem~\ref{thm:flow}, the theta graph has one vertex besides the root, the reduced Laplacian is the $1\times1$ matrix $y_1+y_2+y_3$, and $\Lambda_f=0$. With more generators the polynomial $P_A$ has degree $m-n$, and its real stability is no longer automatic: for $K_5$, ten generators in a four-dimensional space, $P_A$ has degree $6$ and is not real stable for suitable directions $u$ (by Theorems~\ref{thm:stabcrit} and~\ref{thm:K5all}; compare Figure~\ref{fig:zeros}). The failure is detected by the second order test of Section~\ref{sec:K5} at points where the spanning tree polynomial has a double zero.

\section{Real zeros force a zonotope}\label{sec:zon}\label{subsec:whyzonotopes}
For polytopes, real zeros along all lines force the polytope to be a zonotope. The reason is that the property is inherited by faces. For a convex polytope $\Phi$ in a Euclidean space, not necessarily symmetric and not necessarily of full dimension, and a vector $v$, put $\widehat\Phi_v(z)=\int_\Phi e^{iz\ip xv}\,dx$, the integral being taken with respect to the Lebesgue measure of the affine hull of $\Phi$. We say that $\Phi$ has \emph{real zeros} if $\widehat\Phi_v$ has only real zeros for every $v$ for which it is not constant; for an origin-symmetric body this is property (R).

\begin{proposition}[Faces]\label{prop:faces}
Let $K$ be a convex polytope with real zeros. Then every face of $K$ of positive dimension has real zeros. More precisely, if $\Phi$ is a facet of $K$ with outer unit normal $\nu$, and $\widehat K_u$ has only real zeros for all $u$ in a neighbourhood of $\pm\nu$, then $\Phi$ has real zeros. Consequently:
\begin{enumerate}
\item[\textup{(a)}] if a zonotope has property \textup{(R)} in every direction, so has each of its faces; that is, if $Z(A\cdot t)$ has property \textup{(R)}, so has $Z(A'\cdot t|_{A'})$ for every $A'=\{a_l:\ip{a_l}{u}=0\}$, $u\in\R^n$;
\item[\textup{(b)}] if the graphical zonotope $Z_G(\lambda)$ has property \textup{(R)} in every direction, so has $Z_{G[U]}(\lambda|_{G[U]})$ for every induced subgraph $G[U]$, $U\subset V$.
\end{enumerate}
\end{proposition}
\begin{proof}
We may assume that $K$ has full dimension. Let $h=\max_K\ip x\nu$, let $v\perp\nu$, and $B(r,z)=\int_{K\cap\{\ip x\nu=r\}}e^{iz\ip xv}\,d\sigma(x)$, so that $B(h,z)=\widehat\Phi_v(z)$. For $M>0$ and $\Imag z<0$, substituting $r=h-\rho/M$,
\[
M\,e^{-izMh}\,\widehat K_{v+M\nu}(z)=\int_0^{cM}e^{-iz\rho}B(h-\rho/M,z)\,d\rho\ \longrightarrow\ \frac{1}{iz}\,\widehat\Phi_v(z)\qquad(M\to\infty),
\]
locally uniformly in the lower half-plane, where $c$ is the width of $K$ in direction $\nu$. This follows from dominated convergence: $|e^{-iz\rho}|=e^{\rho\Imag z}$, $B$ is bounded locally uniformly in $z$, and $B(r,z)\to B(h,z)$ as $r\to h$ because the sections of the polytope $K$ converge to the facet $\Phi$. For large $M$ the left-hand side has no zeros in the lower half-plane, since $(v+M\nu)/|v+M\nu|\to\nu$. By Hurwitz's theorem $\widehat\Phi_v$ has no zeros there, unless it vanishes identically, which it does not. Applying this to $-v$ and using $\widehat\Phi_{-v}(z)=\widehat\Phi_v(-z)$ we see that $\widehat\Phi_v$ has no zeros in the upper half-plane either. The same argument applies to the facets of $\Phi$ inside the affine hull of $\Phi$, and so on; this gives the statement for all faces.

(a) The face of a zonotope $Z(A\cdot t)$ in a direction $u$ is a translate of $Z(A'\cdot t|_{A'})$, $A'=A\cap u^\perp$. (b) For $u=1_U$ the generators orthogonal to $u$ are the edges inside $U$ and inside $V\setminus U$, so $Z_{G[U]}+Z_{G[V\setminus U]}$ is a face; it is a product, and $F$ of a product in a direction of the first factor is $F$ of the first factor.
\end{proof}

\begin{lemma}\label{lem:symmetric}
Let $g\ge0$ be an integrable function on $\R$ with compact support, not zero almost everywhere, such that $f(z)=\int g(x)e^{izx}dx$ has only real zeros. Then $g$ is symmetric with respect to the midpoint of the convex hull of its support. Consequently a convex body $\Phi$ with real zeros is centrally symmetric.
\end{lemma}
\begin{proof}
The function $f$ is entire of exponential type, bounded on $\R$, $f(0)>0$, and $f(-x)=\overline{f(x)}$ for real $x$; so its zeros are real and symmetric with respect to the origin, with multiplicities. By Hadamard's theorem $f(z)=f(0)e^{az}\prod_k(1-z^2/x_k^2)$, the product over the positive zeros, and the symmetry gives $\bar a=-a$, i.e.\ $a=ic$ with $c\in\R$. Hence $e^{-icz}f(z)$, the Fourier transform of $g(\cdot+c)$, is even and real on $\R$, so $g(c+x)=g(c-x)$, and $c$ is the midpoint of the convex hull of the support. For a convex body $\Phi$ and a direction $v$, the marginal $g_v$ of the Lebesgue measure on $\Phi$ is supported on $[-h_\Phi(-v),h_\Phi(v)]$, and its barycentre is $\ip bv$, where $b$ is the centroid of $\Phi$. If $g_v$ is symmetric about the midpoint, then $h_\Phi(v)-h_\Phi(-v)=2\ip bv$. If this holds for all $v$, then $h_{\Phi-b}(v)=h_{\Phi-b}(-v)$, i.e.\ $\Phi-b=-(\Phi-b)$.
\end{proof}

\begin{theorem}[Polytopes with real zeros are zonotopes]\label{thm:whyzonotope}
Let $K\subset\R^n$ be a convex polytope such that for every $u$ the entire function $z\mapsto\int_Ke^{iz\ip xu}dx$ has only real zeros. Then $K$ is a zonotope \textup{(}up to translation\textup{)}. In particular, an origin-symmetric convex polytope with property \textup{(R)} is a zonotope.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:faces} every face of $K$ has real zeros, so by Lemma~\ref{lem:symmetric} every face of $K$, and $K$ itself, is centrally symmetric. A convex polytope all of whose two-dimensional faces are centrally symmetric is a zonotope \cite[Section~3.5]{Sch14}.
\end{proof}

For instance, no polytope with a triangular face has property (R): for the octahedron and $u=e_1$, $F_{K,u}(z)=6(z-\sin z)/z^3$, whose zeros other than the origin are not real. The converse of Theorem~\ref{thm:whyzonotope} is false, for instance by Theorem~\ref{thm:K5all}, and the question is which zonotopes have property (R). The same proof shows that every facet (support set of dimension $n-1$) of a convex body with property (R) is centrally symmetric and has real zeros. For polytopes which are not zonotopes a set of directions of positive measure already suffices; this is shown in Section~\ref{subsec:onedir}.

\section{The stability criterion}\label{sec:stab}This section proves the stability criterion (Theorem~\ref{thm:stabcrit}) and its refinement by integer relations (Theorem~\ref{thm:relations}). In the proof of the main theorem they are used in two ways: to pass from one length vector to another (Theorem~\ref{thm:relations}), and to obtain the zero-free tube of Section~\ref{sec:proj}, on which the second order test rests.

For general $d=m-n$, expanding the cosines in \eqref{eq:tileformula} by $\cos(\sum_{l\notin S}\varepsilon^S_l\theta_l)=\prod_{l\notin S}\sin\theta_l\cdot\Real\prod_{l\notin S}(\cot\theta_l+i\varepsilon^S_l)$, $\theta_l=b_lz$, gives, for $b_l>0$ and generic $h$,
\[
2^{-n}\vol(Z)F_{Z,u}(z)=z^d\prod_{l}\sinc(b_lz)\cdot P_h(x(z)),
\]
where
\begin{equation}\label{eq:Ph}
P_h(x)=\frac12\sum_{S\in\B(A)}|\det A_S|\Bigl(\prod_{l\notin S}(x_l+i\varepsilon^S_lb_l)+\prod_{l\notin S}(x_l-i\varepsilon^S_lb_l)\Bigr),
\end{equation}
a real multi-affine polynomial. If $P_h$ were real stable (non-vanishing when all $\Imag x_l>0$), Lemma~\ref{lem:cot} would give property (R).
The polynomial $P_h$ does not depend on $h$. Indeed, for $t\in(0,\infty)^m$ the lift $(t_lh_l)$ of $A\cdot t$ is generic with the same signs $\varepsilon^S_l$, and the polynomial of $A\cdot t$ is $\prod_lt_l\cdot P_h(x_1/t_1,\dots,x_m/t_m)$; so the left-hand side for the zonotopes $Z(A\cdot t)$ determines the values $\prod_lt_l\,P_h\bigl((b_l\cot(t_lb_lz))_l\bigr)$. For a fixed real $z\ne0$ the points $(b_l\cot(t_lb_lz))_l$, $t\in(0,\infty)^m$, fill $\R^m$, so $P_h$ is determined as a polynomial. We write $P_A=P_h$.

\begin{theorem}[Real stability implies real zeros]\label{thm:stabframe}
Let $Z(A)\subset\R^n$ be a zonotope with $m=n+d$ generators, $d\ge1$, and $u$ a direction with all $b_l=\ip{a_l}u>0$.
If $P_A$ is real stable, then $Z(A)$ has property \textup{(R)} in direction $u$.
\end{theorem}
\begin{proof}
Expand each $\cos(zC_S)$ in \eqref{eq:tileformula} as the real part of $\prod_{l\notin S}e^{i\varepsilon^S_lb_lz}$, and use $e^{i\varepsilon b z}=\frac{\sin(bz)}{b}\,(x+i\varepsilon b)$ with $x=b\cot(bz)$. This gives the displayed identity for every $d$. If $\Imag z>0$, then $\Imag x_l(z)<0$ for all $l$ (Lemma~\ref{lem:cot}). A real stable polynomial does not vanish when all $\Imag x_l<0$ either, by conjugation. Also $z^d\prod_l\sinc(b_lz)\neq0$ off the real axis. So $F_{Z,u}$ has no non-real zeros.
\end{proof}

Real stability of $P_A$ is in fact \emph{equivalent} to property (R) for all lengths of the generators, and even to property (R) for one generic choice of the lengths. The non-trivial implication is an instance of the theorem of Alon, Cohen and Vinzant \cite{ACV24} that a real-rooted exponential polynomial is the restriction of a Lee--Yang polynomial, and the proof below is theirs (density of a line in the torus, and the convexity of the complement of an amoeba); the additional observation is that for the polynomials $P_A$ no monomial change of variables is needed, because the one coefficient which dominates for large positive imaginary parts, $c_{(-1,\dots,-1)}$ below, does not vanish. (Other corners of the cube $\{\pm1\}^m$ may have vanishing coefficients: for $a_1=(1,0)$, $a_2=(0,1)$, $a_3=(1,1)$ and $u=(1,1)$ the coefficient of $k=(1,1,-1)$ is zero.) Note that for $t\in(0,\infty)^m$ the family $A\cdot t=(t_la_l)$ has $P_{A\cdot t}(x)=\prod_lt_l\cdot P_A(x_1/t_1,\dots,x_m/t_m)$ (use the lift $(t_lh_l)$, which gives the same signs), so that real stability of $P_A$ depends only on the vectors $a_l$ up to positive multiples, and on $u$.

Both statements are read off one entire function of $\tau\in\C^m$,
\[
N(\tau)=\sum_{S\in\B(A)}|\det A_S|\cos\Bigl(\sum_{l\notin S}\varepsilon^S_l\tau_l\Bigr)\prod_{l\in S}\frac{\sin\tau_l}{b_l}=\sum_{k\in\{\pm1\}^m}c_ke^{i\ip k\tau},
\]
where $A=(a_1,\dots,a_m)$ spans $\R^n$, $m>n$, and $u$ is a direction with all $b_l=\ip{a_l}u>0$. By \eqref{eq:tileformula} and the computation in the proof of Theorem~\ref{thm:stabframe},
\begin{equation}\label{eq:Ntau}
\begin{aligned}
N(t_1b_1z,\dots,t_mb_mz)&=z^n\,2^{-n}\vol(Z(A\cdot t))\,F_{Z(A\cdot t),u}(z),\\
N(\tau)&=\prod_l\frac{\sin\tau_l}{b_l}\cdot P_A\bigl(b_1\cot\tau_1,\dots,b_m\cot\tau_m\bigr).
\end{aligned}
\end{equation}
When the dependence on $A$ and $u$ matters we write $N=N_{A,u}$. The coefficient of $e^{-i(\tau_1+\dots+\tau_m)}$ is $c_{(-1,\dots,-1)}=\frac12(\frac i2)^n\sum_S|\det A_S|\prod_{l\in S}b_l^{-1}$, the sum being over the bases $S$ for which the signs $\varepsilon^S_l$, $l\notin S$, are all equal; among them are the tiles containing the vertex $\sum_la_l$ of the zonotope (a tile lies below the height $\sum_{l\notin S}\varepsilon^S_lb_l+\sum_{l\in S}b_l$), so there is at least one, and $c_{(-1,\dots,-1)}\ne0$. For $k\ne(-1,\dots,-1)$ and $\Imag\tau_l\ge R$ for all $l$ we have $|e^{i\ip k\tau}|\le e^{-2R}|e^{-i(\tau_1+\dots+\tau_m)}|$. Hence there is $R$ such that
\begin{equation}\label{eq:Nfar}
N(\tau)\ne0\qquad\text{whenever }\Imag\tau_l\ge R\text{ for all }l .
\end{equation}

We prove the equivalence in a refined form, which keeps track of the integer relations between the heights: property (R) in a given direction depends only on the lattice of these relations, and monotonically. For $\beta\in(0,\infty)^m$ let $K(\beta)=\{k\in\mathbb Z^m:\ip k\beta=0\}$, $V_K=\{v\in\R^m:\ip kv=0\ \text{for all }k\in K\}$ and $\mathbb T_K=V_K+2\pi\mathbb Z^m$; by Kronecker's theorem $\mathbb T_K$ is the closure of $\R\beta+2\pi\mathbb Z^m$ when $K=K(\beta)$.

\begin{theorem}[Integer relations between the heights]\label{thm:relations}
Let $A$, $u$ and $N$ be as above, $t\in(0,\infty)^m$, $\beta=(t_lb_l)_l$ and $K=K(\beta)$. The following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $Z(A\cdot t)$ has property \textup{(R)} in direction $u$;
\item[\textup{(ii)}] $N(\theta+iv)\ne0$ for all $\theta\in \mathbb T_K$ and all $v\in V_K\cap(0,\infty)^m$.
\end{enumerate}
Consequently, if $Z(A\cdot t)$ has property \textup{(R)} in direction $u$, then so has $Z(A\cdot t')$ for every $t'\in(0,\infty)^m$ with $K((t'_lb_l)_l)\supset K((t_lb_l)_l)$: property \textup{(R)} can only be gained when the heights acquire additional integer relations.
\end{theorem}
\begin{proof}
(ii)$\Rightarrow$(i): for $\Imag z>0$ the point $z\beta$ is of the form $\theta+iv$ with $\theta=(\Real z)\beta\in V_K$ and $v=(\Imag z)\beta$, so $N(z\beta)\ne0$, and \eqref{eq:Ntau} gives $F_{Z(A\cdot t),u}(z)\ne0$; the lower half-plane follows by symmetry.

(i)$\Rightarrow$(ii): Let $g(z)=N(\beta z)=\sum_kc_ke^{i\ip k\beta z}$; by \eqref{eq:Ntau} and (i) it has only real zeros. Two exponents $k,k'$ give the same frequency exactly when $k-k'\in K$; write $g(z)=\sum_\omega C_\omega e^{i\omega z}$ with $C_\omega=\sum_{\ip k\beta=\omega}c_k$. Let $\theta\in \mathbb T_K$, and $x_j\to\infty$ with $x_j\beta\to\theta$ modulo $2\pi\mathbb Z^m$. Then $g(z+x_j)\to N(\theta+\beta z)=\sum_\omega C_\omega e^{i\ip{k_\omega}{\theta}}e^{i\omega z}$ locally uniformly, where $k_\omega$ is any exponent with frequency $\omega$ (this is well defined because $e^{i\ip k\theta}=1$ for $k\in K$). The limit is not identically zero, since $g$ is not, so by Hurwitz's theorem it has only real zeros: $N(\theta+is\beta)\ne0$ for $s>0$.

Now consider the restriction of $N$ to $V_K+iV_K+2\pi\mathbb Z^m$. It is a Laurent polynomial $\sum_\omega C_\omega\chi_\omega$ in the characters $\chi_\omega(\tau)=e^{i\ip{k_\omega}\tau}$ of the torus $V_K/(V_K\cap2\pi\mathbb Z^m)$, whose character group $\mathbb Z^m/K$ is free because $K$ is saturated. Its amoeba, the set $\mathcal A_K\subset V_K$ of the imaginary parts of its zeros, has a complement with convex components \cite[Chapter~6, Section~1]{GKZ94}. By \eqref{eq:Nfar} the convex set $\{v\in V_K:v_l\ge R\ \text{for all }l\}$ does not meet $\mathcal A_K$, so it lies in one component $E$. By what we have shown the ray $\{s\beta:s>0\}$ does not meet $\mathcal A_K$ either; it meets that set, so it lies in $E$. Let $v\in V_K\cap(0,\infty)^m$. Choose $s>0$ with $s\beta_l<v_l$ for all $l$ and then $\lambda\in(0,1)$ so small that $p=s\beta+\lambda^{-1}(v-s\beta)$ has all coordinates at least $R$; it lies in $V_K$. Then $v=(1-\lambda)s\beta+\lambda p\in E$.

If $K'=K((t'_lb_l)_l)\supset K$, then $\mathbb T_{K'}\subset \mathbb T_K$ and $V_{K'}\subset V_K$, so (ii) for $K$ implies (ii) for $K'$.
\end{proof}

\noindent If the heights satisfy no integer relation, $K=0$, then (ii) says that $N$ has no zeros with $\Imag\tau_l>0$ for all $l$, and this is the real stability of $P_A$:

\begin{theorem}[Stability criterion]\label{thm:stabcrit}
Let $A=(a_1,\dots,a_m)$ span $\R^n$, $m>n$, and let $u$ be a direction with all $b_l=\ip{a_l}u>0$. The following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] for every $t\in(0,\infty)^m$ the zonotope $Z(A\cdot t)=\sum_lt_l[-a_l,a_l]$ has property \textup{(R)} in direction $u$;
\item[\textup{(i$'$)}] this holds for one $t\in(0,\infty)^m$ for which the heights $t_1b_1,\dots,t_mb_m$ are linearly independent over $\mathbb Q$;
\item[\textup{(ii)}] the polynomial $P_A$ is real stable.
\end{enumerate}
Consequently, a family $A$ without zero vectors belongs to the class $\mathcal C$ of the families $A$ for which $Z(A\cdot t)$ has property \textup{(R)} in every direction for all $t\in(0,\infty)^m$ if and only if $P_A$ is real stable for every $u$ with all $\ip{a_l}u\ne0$ \textup{(}after replacing $a_l$ by $-a_l$ where $\ip{a_l}u<0$\textup{)}.
\end{theorem}
\begin{proof}
(ii)$\Rightarrow$(i) is Theorem~\ref{thm:stabframe} for $A\cdot t$, and (i)$\Rightarrow$(i$'$) is trivial. For (i$'$)$\Rightarrow$(ii) let $t$ be as in (i$'$). Then $K((t_lb_l)_l)=0$, $V_K=\mathbb T_K=\R^m$, and by Theorem~\ref{thm:relations} the function $N$ has no zeros with $\Imag\tau_l>0$ for all $l$. Since $\tau\mapsto b\cot\tau$ maps the upper half-plane onto $\{\Imag y<0\}\setminus\{-ib\}$, the polynomial $P_A$ has no zeros with $\Imag y_l<0$, $y_l\ne-ib_l$ for all $l$, by \eqref{eq:Ntau}. But the zero set of $P_A$ in $\{\Imag y_l<0\ \forall l\}$, if not empty, is an analytic hypersurface which is not contained in $\bigcup_l\{y_l=-ib_l\}$: otherwise $y_l+ib_l$, and since $P_A$ is real also $y_l-ib_l$, would divide the multi-affine polynomial $P_A$. Hence it is empty, and $P_A$, being real, is real stable.

The last statement follows from the equivalence and Hurwitz's theorem (the directions $u$ with all $\ip{a_l}u\ne0$ are dense, and zero lengths are limits of positive ones).
\end{proof}

\medskip\noindent\textbf{The Rayleigh form.} Real stability of the multi-affine polynomial $P_A$ can be tested by inequalities on $\R^m$.

For a multi-affine polynomial $P$ in $x_1,\dots,x_m$ and $k\ne l$ put
\[
\Delta_{kl}P=\partial_kP\cdot\partial_lP-P\cdot\partial_k\partial_lP ,
\]
the \emph{Rayleigh difference}. It does not depend on $x_k$ and $x_l$.

\begin{proposition}[Rayleigh form of the stability criterion]\label{ray:form}
Let $A$ and $u$ be as in Theorem~\ref{thm:stabcrit}. The polynomial $P_A$ is real stable if and only if
\[
\Delta_{kl}P_A(x)\ge0\qquad\text{for all }k\ne l\text{ and all }x\in\R^m .
\]
In particular one real point $x$ with $\Delta_{kl}P_A(x)<0$ shows that $P_A$ is not real stable, and hence, by Theorem~\ref{thm:stabcrit}, that property \textup{(R)} in the direction $u$ fails for some lengths of the generators.
\end{proposition}
\begin{proof}
$P_A$ is real and multi-affine. A real multi-affine polynomial is real stable if and only if all its Rayleigh differences are non-negative on $\R^m$ \cite[Theorem~5.6]{Bra07}.
\end{proof}

\noindent So the condition on the zeros of the Fourier transform is equivalent to finitely many polynomial inequalities on $\R^m$. For the cographic configurations these inequalities hold because each Rayleigh difference is the square of an absolute value (Proposition~\ref{ray:flow}).

\section{Projections and a zero-free tube}\label{sec:proj}The same circle of ideas gives a second heredity property at fixed lengths, dual to that of Proposition~\ref{prop:faces}: property (R) passes from a zonotope to its projections along its generators. In Proposition~\ref{prop:faces} the direction $u$ is tilted towards the normal of a facet; here it is tilted towards a direction $u_0$ orthogonal to a generator $a_e$, and at the same time the frequency is taken so large that the phase of $a_e$ stays away from the multiples of $\pi$. For a family $A$ and $e$ we write $A/e=(Pa_l)_{l\ne e}$, where $P$ is the orthogonal projection onto $a_e^\perp$; thus $Z((A/e)\cdot t)=P\,Z(A\cdot t)$.

\begin{theorem}[Projections along generators]\label{thm:projection}
Let $Z=Z(A\cdot t)$, $t\in(0,\infty)^m$, be a zonotope with property \textup{(R)} in every direction. Then for every generator $a_e$ the projection $PZ=Z((A/e)\cdot t)$ of $Z$ onto $a_e^\perp$ has property \textup{(R)} in every direction. Consequently the class of zonotopes with property \textup{(R)} is closed under passing to faces and to projections along generators; in matroid terms, under restriction to flats and under contraction, with the induced lengths \textup{(}the lengths of generators which become parallel are added\textup{)}.
\end{theorem}
\begin{proof}
Merging parallel generators we may assume that no $a_l$, $l\ne e$, is parallel to $a_e$. Let $K_t=\{k\in\mathbb Z^m:\sum_lk_lt_la_l=0\}$. Choose $u_0\perp a_e$ such that $\kappa(u_0)\ne0$ for all $\kappa=\sum_lk_lt_la_l$, $k\in\mathbb Z^m$, which are not multiples of $a_e$, in particular $\ip{a_l}{u_0}\ne0$ for $l\ne e$; choose $\nu$ with $\ip{a_e}\nu>0$, put $u_\epsilon=u_0+\epsilon\nu$, and orient the generators so that $\ip{a_l}{u_\epsilon}>0$ for all $l$ and all small $\epsilon>0$. For all but countably many $\epsilon$ the lattice of integer relations between the heights $t_l\ip{a_l}{u_\epsilon}$ is $K_t$. For $\varphi\in\C^n$ let $\tau(\varphi)=(t_l\ip{a_l}{\varphi})_l$, and let $\mathcal K=\{w\in\R^n:\ip{a_l}w>0\text{ for all }l\}$. For real $\vartheta$ and $w\in\mathcal K$ we have $\tau(\vartheta)\in V_{K_t}$ and $\tau(w)\in V_{K_t}\cap(0,\infty)^m$, so by Theorem~\ref{thm:relations}, applied to the direction $u_\epsilon$ with its function $N_\epsilon=N_{A,u_\epsilon}$,
\begin{equation}\label{eq:tube}
N_\epsilon(\tau(\varphi))\ne0\qquad\text{for all }\varphi\in\R^n+i\mathcal K .
\end{equation}
In $N_\epsilon(\tau)=\sum_S|\det A_S|\cos(\sum_{l\notin S}\varepsilon^S_l\tau_l)\prod_{l\in S}\sin\tau_l/\ip{a_l}{u_\epsilon}$ the terms with $e\in S$ contain the factor $1/\ip{a_e}{u_\epsilon}=1/(\epsilon\ip{a_e}\nu)$, and the others stay bounded. Hence, locally uniformly in $\tau\in\C^m$,
\begin{align*}
\epsilon\,\ip{a_e}\nu\,N_\epsilon(\tau)\ \longrightarrow\ {}&\sin\tau_e\sum_{S\ni e}|\det A_S|\cos\Bigl(\sum_{l\notin S}\varepsilon^S_l\tau_l\Bigr)\prod_{l\in S\setminus e}\frac{\sin\tau_l}{\ip{a_l}{u_0}}\\
={}&|a_e|\,\sin\tau_e\cdot N_{A/e,u_0}\bigl((\tau_l)_{l\ne e}\bigr)\qquad(\epsilon\to0).
\end{align*}
For the last equality note that the bases of $A/e$ are the sets $S\setminus e$, $S\ni e$, with $|\det A_S|=|a_e|\,|\det(A/e)_{S\setminus e}|$, that $\ip{Pa_l}{u_0}=\ip{a_l}{u_0}$, and that the signs $\varepsilon^S_l$ for $S\ni e$ are the signs of a tiling of the projected zonotope, (choose $w_0$ with $\ip{w_0}{a_e}=h_e$ and replace $h$ by $h_l-\ip{w_0}{a_l}$; the residuals $r^S_l$, $S\ni e$, are unchanged, and the new lift vanishes on $a_e$, so it is a generic lift of the projected configuration). By \eqref{eq:tube} and Hurwitz's theorem in several variables, the function $\varphi\mapsto\sin(t_e\ip{a_e}\varphi)\,N_{A/e,u_0}((t_l\ip{a_l}{\varphi})_{l\ne e})$, which is not identically zero, has no zeros in $\R^n+i\mathcal K$. Now take $\varphi=\zeta u_\epsilon$ with $\Imag\zeta>0$; then $\Imag\varphi\in\mathcal K$, so $\zeta\mapsto N_{A/e,u_0}(\zeta(t_l\ip{a_l}{u_\epsilon})_{l\ne e})$ has no zeros in the upper half-plane. As $\epsilon\to0$ these functions converge to $N_{A/e,u_0}(\zeta(t_l\ip{a_l}{u_0})_{l\ne e})$, which by \eqref{eq:Ntau}, applied to $A/e$ in $a_e^\perp$, is a non-zero multiple of $\zeta^{n-1}F_{PZ,u_0}(\zeta)$. By Hurwitz's theorem $F_{PZ,u_0}$ has no zeros in the upper half-plane, hence only real zeros. The directions $u_0$ used are dense in $a_e^\perp$, and Proposition~\ref{prop:closure} gives all directions.
\end{proof}

The proof shows where the non-real zeros of $Z$ come from when $PZ$ does not have property (R): for directions $u_\epsilon$ close to $a_e^\perp$ and frequencies $z$ of the order $1/\epsilon$, at which the phase $t_e\ip{a_e}{u_\epsilon}z$ of the generator $a_e$ is close to $\pi/2$ modulo $\pi$, the function $F_{Z,u_\epsilon}$ is close to a translate of $F_{PZ,u_0}$.

\begin{corollary}[Induced minors]\label{cor:inducedminor}
Let $G$ be a graph with edge weights $\lambda$ such that $Z_G(\lambda)$ has property \textup{(R)} in every direction. Then the same holds for every graph obtained from $G$ by deleting vertices and contracting edges, where the weights of edges which become parallel are added.
\end{corollary}
\begin{proof}
Deleting vertices is Proposition~\ref{prop:faces}(b), and the projection of $Z_G(\lambda)$ along the generator of an edge $e$ is $Z_{G/e}(\lambda)$.
\end{proof}

The zero-free tube \eqref{eq:tube} holds in every direction.

\begin{theorem}[A zero-free tube]\label{thm:localhyp}
Let $Z=Z(A\cdot t)$, $t\in(0,\infty)^m$, be a zonotope with property \textup{(R)} in every direction. Let $u\in\R^n$ with $\ip{a_l}u\ne0$ for all $l$, orient the generators so that $\ip{a_l}u>0$, let $\mathcal K_u=\{w\in\R^n:\ip{a_l}w>0\text{ for all }l\}$, and
\[
E_u(\varphi)=N_{A,u}\bigl(t_1\ip{a_1}\varphi,\dots,t_m\ip{a_m}\varphi\bigr),\qquad\varphi\in\C^n .
\]
Then $E_u(\varphi)\ne0$ for all $\varphi\in\R^n+i\mathcal K_u$.
Conversely, if this holds for all $u$ with $\ip{a_l}u\ne0$ for all $l$, then $Z$ has property \textup{(R)} in every direction.
\end{theorem}
\begin{proof}
For all $u$ outside countably many hyperplanes the lattice of integer relations between the heights $t_l\ip{a_l}u$ is $K_t=\{k\in\mathbb Z^m:\sum_lk_lt_la_l=0\}$, and for these $u$ the assertion follows from Theorem~\ref{thm:relations} as in the proof of Theorem~\ref{thm:projection}. If $u_j\to u$, then $N_{A,u_j}\to N_{A,u}$ locally uniformly and $\mathcal K_{u_j}=\mathcal K_u$ for large $j$; since $E_u(\zeta u)$ is a non-zero multiple of $\zeta^nF_{Z,u}(\zeta)$ by \eqref{eq:Ntau}, $E_u\not\equiv0$, and Hurwitz's theorem gives the assertion for all $u$. The converse is clear from $E_u(\zeta u)=c\,\zeta^nF_{Z,u}(\zeta)$ and Proposition~\ref{prop:closure}.
\end{proof}

\partheading{Part B. The cographic side and the obstructions}
\section{Flow zonotopes and zonotopal lattices}\label{sec:flow}\label{subsec:flow}We now come to the largest class of zonotopes for which we can prove property (R), the cographic ones. Here the polynomial which the tile formula produces is a classical object: the determinant of the Laplacian of a directed graph, expanded by Tutte's matrix-tree theorem.

Let $H$ be a connected graph with vertex set $V$ and edge set $E$ (loops and multiple edges allowed), with oriented edges $p_e\to q_e$. Let $\mathcal Z=\mathcal Z(H)\subset\R^E$ be the space of circulations, of dimension $n=|E|-|V|+1$, with the lattice $\mathcal Z\cap\mathbb Z^E$, let $a_e\in\mathcal Z^*$ be the $e$-th coordinate, and for $t\in(0,\infty)^E$
\[
Z^*_H(t)=\sum_{e\in E}t_e[-a_e,a_e]\subset\mathcal Z^*,
\]
the \emph{flow zonotope} (cographic zonotope) of $H$; a direction is a circulation $f\in\mathcal Z$, and $\ip{a_e}{f}=f_e$. The bases of the family $(a_e)$ are the complements of the spanning trees $T$ of $H$, with $|\det|=1$ in a basis of the lattice, so that $2^{-n}\vol(Z^*_H(t))=\sum_T\prod_{e\notin T}t_e$ for the volume normalized by the dual lattice. Fix $v_0\in V$. On the functions $\psi$ on $V$ with $\psi(v_0)=0$ let
\[
\ell_y(\psi)=\sum_{e}y_e\bigl(\psi(p_e)-\psi(q_e)\bigr)^2,\qquad
\Lambda_f(\psi,\chi)=\sum_{e}f_e\bigl(\psi(p_e)\chi(q_e)-\psi(q_e)\chi(p_e)\bigr),
\]
with matrices $L_y$ (the Laplacian of $H$ with edge weights $y_e$, without the row and column of $v_0$) and $\Lambda_f$ (the antisymmetric matrix of the flows between adjacent vertices). For a spanning tree $T$ and $e\in T$ let $\sigma^T_e=+1$ if the orientation $p_e\to q_e$ points towards $v_0$ along $T$, and $\sigma^T_e=-1$ otherwise.

\begin{lemma}[A tiling by rooted trees]\label{lem:roottiling}
Let $H$ be connected and $\phi\colon V\to\R$ a solution of $(\Delta\phi)(v)=1$ for $v\ne v_0$, $(\Delta\phi)(v_0)=1-|V|$, where $\Delta$ is the graph Laplacian, and $h_e=\phi(p_e)-\phi(q_e)$. Then $h$ is a generic lift for the family $(a_e)_{e\in E}$ in the sense of Lemma~\ref{lem:tiling}, and for every spanning tree $T$ and $e\in T$ the sign attached to the basis $E\setminus T$ and the generator $e$ is $\varepsilon^{E\setminus T}_e=-\sigma^T_e$.
\end{lemma}
\begin{proof}
For $x\in\R^E$ let $(\operatorname{div}x)(v)=\sum_{p_e=v}x_e-\sum_{q_e=v}x_e$; then $\mathcal Z=\ker\operatorname{div}$ and $\operatorname{div}h=\Delta\phi$. Let $T$ be a spanning tree and $S=E\setminus T$. The vector $w_S$ of Lemma~\ref{lem:tiling} is the circulation with $(w_S)_e=h_e$ for $e\in S$, and the residual $r=h-w_S\in\R^E$ vanishes on $S$ and satisfies $\operatorname{div}r=\Delta\phi$. So $r$ is the unique flow on the tree $T$ which transports one unit from every vertex $v\ne v_0$ to $v_0$: on $e\in T$ it is directed towards $v_0$, and its value is the number $k_e\ge1$ of vertices separated from $v_0$ by $e$ in $T$. Thus $r_e=\sigma^T_ek_e\ne0$ and $\varepsilon_e=-\sgn r_e=-\sigma^T_e$.
\end{proof}

\begin{theorem}[Flow zonotopes]\label{thm:flow}
Let $H$ be a connected graph without bridges, $t\in(0,\infty)^E$, and $f\in\mathcal Z(H)$ with $f_e\ne0$ for all $e$. Put $b_e=t_e|f_e|$ and $y_e(z)=|f_e|\cot(b_ez)$. Then
\[
2^{-n}\vol(Z^*_H(t))\,F_{Z^*_H(t),f}(z)=z^{|V|-1}\prod_{e\in E}t_e\,\sinc(b_ez)\cdot\det\bigl(L_{y(z)}+i\,\Lambda_f\bigr)
\]
for all $z$ with $\sin(b_ez)\ne0$ for all $e$. Moreover, for every generic lift,
\[P^*_H(y;f):=\frac12\sum_T\Bigl(\prod_{e\in T}(y_e+i\varepsilon^{E\setminus T}_ef_e)+\prod_{e\in T}(y_e-i\varepsilon^{E\setminus T}_ef_e)\Bigr)\]
equals $\det(L_y+i\Lambda_f)$ for all $y\in\C^E$ and all $f\in\mathcal Z(H)$.
\end{theorem}
\begin{proof}
For the generators $t_ea_e$ the lift $(t_eh_e)$ has the same signs as $h$, and \eqref{eq:tileformula} gives the left-hand side as $\sum_T\prod_{e\notin T}t_e\cos(z\sum_{e\in T}\varepsilon_et_ef_e)\prod_{e\notin T}\sinc(t_ef_ez)$, where $\varepsilon_e=\varepsilon^{E\setminus T}_e$. With $\tau_e=t_ef_ez$ and $\cos(\sum_T\varepsilon_e\tau_e)=\prod_T\sin\tau_e\cdot\frac12(\prod_T(\cot\tau_e+i\varepsilon_e)+\prod_T(\cot\tau_e-i\varepsilon_e))$ this is $z^{|V|-1}\prod_et_e\sinc(t_ef_ez)\cdot P^*_H(y;f)$ with $y_e=f_e\cot(t_ef_ez)=|f_e|\cot(b_ez)$. The left-hand side does not depend on the lift. For fixed $f$ and real $z\ne0$ the vectors $y$ obtained from $t\in(0,\infty)^E$ fill $\R^E$ up to a discrete set in each coordinate, and the circulations with all $f_e\ne0$ are dense in $\mathcal Z$ because $H$ has no bridges; hence the polynomial $P^*_H$ does not depend on the lift either. So we may take the lift of Lemma~\ref{lem:roottiling}, for which $P^*_H(y;f)=\Real\sum_T\prod_{e\in T}(y_e-i\sigma^T_ef_e)$ for real $y$.

On the other hand, the matrix $M=L_y+i\Lambda_f$ has the entries $M_{ab}=-\sum_{e:a\to b}(y_e-if_e)-\sum_{e:b\to a}(y_e+if_e)$ for $a\ne b$ and $M_{aa}=\sum_{e\ni a}y_e$ (loops excluded). Its row sums are $i(\operatorname{div}f)(a)=0$. Hence $M$, with the row and column of $v_0$ restored, is the Laplacian $D-C$ of the directed graph in which each edge $e$ is replaced by two arcs, the arc in the direction of $e$ with weight $y_e-if_e$ and the opposite arc with weight $y_e+if_e$, where $D$ is the diagonal matrix of the row sums of $C$. By Tutte's matrix-tree theorem \cite{Tut48}, the determinant of the matrix without the row and column of $v_0$ is the sum, over the spanning trees $T$ with all edges directed towards $v_0$, of the products of the arc weights:
\[
\det(L_y+i\Lambda_f)=\sum_T\prod_{e\in T}\bigl(y_e-i\sigma^T_ef_e\bigr).
\]
For real $y$ the matrix is Hermitian, so the left-hand side is real, and equals $P^*_H(y;f)$. Both sides being polynomials in $y$, the identity holds for all $y\in\C^E$.
\end{proof}

Thus the tiling of Lemma~\ref{lem:roottiling} turns the tile formula into Tutte's expansion: each tile is a spanning tree rooted at $v_0$, and the phase of the tile is read off from the flow $f$ along the oriented tree. The top-degree part is Kirchhoff's theorem $\sum_T\prod_{e\in T}y_e=\det L_y$.

\begin{corollary}\label{cor:flowD}
For every graph $H$ and all $t\in[0,\infty)^E$, the flow zonotope $Z^*_H(t)$ has property \textup{(R)} in every direction. Equivalently, every cographic configuration belongs to the class $\mathcal C$ of Theorem~\ref{thm:stabcrit}.
\end{corollary}
\begin{proof}
Bridges give zero generators and components give products, so let $H$ be connected and bridgeless, and by Proposition~\ref{prop:closure} and Hurwitz's theorem $t\in(0,\infty)^E$ and $f_e\ne0$ for all $e$. The polynomial $\det(L_y+i\Lambda_f)=\det(\sum_ey_eq_e+i\Lambda_f)$, with $q_e$ the positive semidefinite matrix of $(\psi(p_e)-\psi(q_e))^2$ and $i\Lambda_f$ Hermitian, is real stable \cite[Proposition~2.4]{BB08}. By Lemma~\ref{lem:cot} and Theorem~\ref{thm:flow}, $F_{Z^*_H(t),f}$ has no zeros off the real axis.
\end{proof}

\subsection{Zonotopal lattices}\label{subsec:zonlat}Let $\Lambda$ be a lattice in a Euclidean space $(W,Q)$. Its \emph{Voronoi polytope} is $\operatorname{Vor}(\Lambda,Q)=\{x\in W:\ Q(x)\le Q(x-\lambda)\text{ for all }\lambda\in\Lambda\}$, an origin-symmetric polytope whose translates by $\Lambda$ tile $W$. By Poisson summation its Fourier transform vanishes on $2\pi\Lambda^\vee\setminus\{0\}$, where $\Lambda^\vee$ is the dual lattice; so $F_{\operatorname{Vor},u}$ always has the real zeros $2\pi|\mu|$ for the dual lattice vectors $\mu$ on the ray of $u$, and the question is whether its other zeros are real as well.

Let $a_e\in(\mathbb Z^g)^*$, $e\in E$, be a \emph{unimodular system}: the $a_e$ span $(\R^g)^*$ and all $g\times g$ minors of the matrix $(a_e)$ are $0$ or $\pm1$. Its matroid $M$ is regular, and every regular matroid arises in this way. For $\lambda\in(0,\infty)^E$ consider the positive definite form
\[
Q_\lambda(x)=\sum_{e\in E}\lambda_e\,a_e(x)^2\qquad(x\in\R^g).
\]
The lattices $(\mathbb Z^g,Q_\lambda)$ are the \emph{zonotopal lattices} (lattices with a dicing, in the terminology of Erdahl and Ryshkov \cite{ER94}): the map $x\mapsto(a_e(x))_e$ embeds $(\mathbb Z^g,Q_\lambda)$ isometrically onto the lattice $L\cap\mathbb Z^E$ of a regular subspace $L\subset\R^E$ with the inner product $\sum_e\lambda_ex_ey_e$, and the Voronoi polytope of such a lattice is the orthogonal projection of the cube $[-\frac12,\frac12]^E$ onto $L$ \cite[Theorem~2.3]{MPSV21}.

\begin{lemma}\label{lem:vorzon}
The isomorphism $\R^g\to(\R^g)^*$, $x\mapsto Q_\lambda(x,\cdot)$, maps $\operatorname{Vor}(\mathbb Z^g,Q_\lambda)$ onto the zonotope $\sum_{e}\frac{\lambda_e}2[-a_e,a_e]=Z(A\cdot\frac\lambda2)$, $A=(a_e)$. In particular $\operatorname{Vor}(\mathbb Z^g,Q_\lambda)$ has property \textup{(R)} if and only if $Z(A\cdot\lambda)$ has it.
\end{lemma}
\begin{proof}
Let $\pi$ be the orthogonal projection of $\R^E$ onto $L$ for the inner product $\ip xy_\lambda=\sum_e\lambda_ex_ey_e$. For $s\in[-\frac12,\frac12]^E$ and $y\in L$ we have $\ip{\pi s}{y}_\lambda=\ip sy_\lambda=\sum_e\lambda_es_e\,y_e$, and $y_e=a_e(x)$ for the point $x$ corresponding to $y$. So the functional $Q_\lambda(\pi s,\cdot)$ is $\sum_e\lambda_es_ea_e$. Property (R) is invariant under linear isomorphisms and dilations.
\end{proof}

Two families are of special interest. Let $\Gamma$ be a connected graph with edge lengths $\ell\in(0,\infty)^E$. The lattice of integer flows $H_1(\Gamma,\mathbb Z)=\mathcal Z(\Gamma)\cap\mathbb Z^E$ with the form $Q_\Gamma(x)=\sum_e\ell_ex_e^2$ is the zonotopal lattice of the coordinate functionals on $\mathcal Z(\Gamma)$, whose matroid is cographic; the lattice of integer cuts with a form $\sum_e\lambda_ex_e^2$ is that of the edge vectors $e_p-e_q$, whose matroid is graphic \cite{BHN97}. For the complete graph $K_{n+1}$ with unit weights the lattice of cuts is the dual root lattice $A_n^*$, up to scaling, and its Voronoi polytope is the permutohedron of order $n+1$.

\begin{corollary}[Jacobians]\label{cor:lattices}
For every graph $\Gamma$ and all edge lengths, the Voronoi polytope of the lattice of integer flows $(H_1(\Gamma,\mathbb Z),Q_\Gamma)$ has property \textup{(R)}. For $f\in H_1(\Gamma,\R)$ the zeros of its Fourier transform along $f$ are, up to the factor $z^{|V|-1}\prod_e\sinc(\frac12\ell_ef_ez)$, the zeros of the secular determinant $\det(L_{y(z)}+i\Lambda_f)$ of the transport network on $\Gamma$, with $y_e(z)=|f_e|\cot(\frac12\ell_e|f_e|z)$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:vorzon} this Voronoi polytope is the flow zonotope $Z^*_\Gamma(\ell/2)$ up to a linear isomorphism. So the statement is Theorem~\ref{thm:flow} and Corollary~\ref{cor:flowD}.
\end{proof}

\medskip\noindent\textbf{Rayleigh differences of the transport determinant.} We return to the determinant of Theorem~\ref{thm:flow} and give the Rayleigh form \textup{(}Proposition~\ref{ray:form}\textup{)} of Corollary~\ref{cor:flowD}.

\begin{proposition}[Rayleigh differences of flow zonotopes]\label{ray:flow}
Let $H$ be a connected graph, $f\in\mathcal Z(H)$, and $M=L_y+i\Lambda_f$. For an edge $e$ let $\beta_e$ be the linear form $\psi\mapsto\psi(p_e)-\psi(q_e)$ on the functions with $\psi(v_0)=0$, written as a column vector, so that $L_y=\sum_ey_e\beta_e\beta_e^{\mathsf T}$. For edges $e\ne e'$ and all $y\in\C^E$,
\[
\Delta_{ee'}\det(L_y+i\Lambda_f)=\bigl(\beta_e^{\mathsf T}\operatorname{adj}(M)\,\beta_{e'}\bigr)\bigl(\beta_{e'}^{\mathsf T}\operatorname{adj}(M)\,\beta_e\bigr),
\]
and for real $y$ this is $\bigl|\beta_e^{\mathsf T}\operatorname{adj}(L_y+i\Lambda_f)\,\beta_{e'}\bigr|^2$. Hence $P^*_H(\,\cdot\,;f)$ satisfies the inequalities of Proposition~\ref{ray:form}; with \cite[Theorem~5.6]{Bra07} and Theorem~\ref{thm:flow} this is another proof of Corollary~\ref{cor:flowD}.
\end{proposition}
\begin{proof}
For an invertible matrix $M$ and vectors $a,b$,
\[
\det(M+s\,aa^{\mathsf T}+t\,bb^{\mathsf T})=\det M\Bigl[(1+s\,a^{\mathsf T}M^{-1}a)(1+t\,b^{\mathsf T}M^{-1}b)-st\,(a^{\mathsf T}M^{-1}b)(b^{\mathsf T}M^{-1}a)\Bigr].
\]
With $a=\beta_e$, $b=\beta_{e'}$, the coefficients of $1$, $s$, $t$, $st$ give
\[\partial_eP\,\partial_{e'}P-P\,\partial_e\partial_{e'}P=(\det M)^2(a^{\mathsf T}M^{-1}b)(b^{\mathsf T}M^{-1}a)\]
for $P=\det M$, first where $\det M\ne0$ and then identically. For real $y$ the matrix $M$ is Hermitian, so $\operatorname{adj} M$ is Hermitian, and $\beta_e$, $\beta_{e'}$ are real.
\end{proof}

\section{Tropical Jacobians and the reduction to dimensions $4$ and $5$}\label{sec:red}This section translates the problem into the language of lattices and reduces the converse of the main theorem to finitely many unimodular systems of rank $4$ and $5$ (Theorem~\ref{thm:finite}), using Tutte's excluded minor theorem and the heredity results of Sections~\ref{sec:zon} and~\ref{sec:proj}.

A \emph{tropical principally polarized abelian variety} of dimension $g$ is a torus $\R^g/\mathbb Z^g$ with a positive definite quadratic form $Q$, up to $GL_g(\mathbb Z)$ \cite{MZ08,BMV11}; its combinatorial invariant is the Voronoi polytope $\operatorname{Vor}(\mathbb Z^g,Q)$. The \emph{tropical Jacobian} of a metric graph $(\Gamma,\ell)$ is $(H_1(\Gamma,\R)/H_1(\Gamma,\mathbb Z),Q_\Gamma)$. The forms $Q_\lambda$ above, for all unimodular systems, make up the \emph{matroidal locus} of the moduli space of tropical abelian varieties \cite{MV12}; it contains the image of the tropical Torelli map, which consists of the cones of the cographic matroids \cite{BMV11,Cha12}. The \emph{tropical Schottky problem} asks for a characterization of the Jacobians among all tropical principally polarized abelian varieties \cite{CKS19}.

\begin{theorem}[Real zeros force the matroidal locus]\label{thm:matroidalD}
Let $(\R^g/\mathbb Z^g,Q)$ be a tropical principally polarized abelian variety whose Voronoi polytope has property \textup{(R)}. Then the Voronoi polytope is a zonotope, and $Q$ belongs to the matroidal locus: $Q=Q_\lambda$ for a unimodular system $(a_e)$ and some $\lambda\in(0,\infty)^E$.
\end{theorem}
\begin{proof}
The Voronoi polytope is a zonotope by Theorem~\ref{thm:whyzonotope}, and the positive definite forms whose Voronoi polytopes are zonotopes are exactly the forms $Q_\lambda$ \cite{ER94}, \cite[Section~5]{Cha12}.
\end{proof}

\begin{theorem}[A Fourier-analytic Schottky criterion in the matroidal locus]\label{thm:schottky}
Let $(a_e)_{e\in E}$ be a unimodular system in $(\mathbb Z^g)^*$ without zero vectors, with matroid $M$.
If $M$ is cographic, i.e.\ if the $(\R^g/\mathbb Z^g,Q_\lambda)$ are tropical Jacobians, then $\operatorname{Vor}(\mathbb Z^g,Q_\lambda)$ has property \textup{(R)} for every $\lambda\in(0,\infty)^E$.
\end{theorem}
\begin{proof}
This is Corollary~\ref{cor:lattices}, since a cographic unimodular system is, up to a change of basis of the lattice and signs, the system of the coordinate functionals on the flows of a graph.
\end{proof}

For a finite set $V$ let $\mathbb Z^V_0$ be the lattice of the integer vectors with coordinate sum zero; the vectors $e_v-e_w$ for the edges $vw$ of a connected graph on $V$ form a unimodular system in it, the graphic system. For $V=\{a_1,a_2,a_3,b_1,b_2,b_3\}$ let
\[
a_0=e_{a_1}+e_{a_2}+e_{a_3}-e_{b_1}-e_{b_2}-e_{b_3}.
\]

\begin{lemma}[Unimodular systems which contain $K_5$ or $K_{3,3}$]\label{lem:ext}
Let $(a_e)$ be a unimodular system without zero vectors whose matroid has a restriction $N_0$ of the same rank which is isomorphic to $M(K_5)$ or to $M(K_{3,3})$. After a change of basis of the lattice and of the signs of the vectors, the lattice is $\mathbb Z^V_0$ for the vertex set $V$ of $K_5$ or $K_{3,3}$, the elements of $N_0$ are the vectors of the graphic system, and:
\begin{enumerate}
\item[\textup{(a)}] for $N_0=M(K_5)$ every $a_e$ is one of the vectors $e_v-e_w$;
\item[\textup{(b)}] for $N_0=M(K_{3,3})$, with the colour classes $\{a_i\}$ and $\{b_j\}$, either all $a_e$ are of the form $e_v-e_w$, $v\ne w$, so that the system is the graphic system of a graph $G$ with $K_{3,3}\subset G\subset K_6$ with repeated vectors, or all $a_e$ are of the form $e_{a_i}-e_{b_j}$ or equal to $a_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The vectors of a spanning tree form a basis of the lattice, in this basis the matrix of the system is totally unimodular, the positions of the non-zero entries in the columns of $N_0$ are given by the matroid, and a totally unimodular matrix is determined by these positions up to the signs of the rows and columns \cite{Oxl11}. Since the graphic system is unimodular, this gives the normal form for the elements of $N_0$. Let $c=a_e\in\mathbb Z^V_0$ be any vector of the system, and write $c(C)=\sum_{v\in C}c_v$. If $V=C\cup C'$ is a partition into two non-empty sets which are connected in the graph, then spanning trees of $C$ and of $C'$ together with $c$ form a set of vectors with the determinant $\pm c(C)$, because the indicator of $C$ is a primitive functional which vanishes on these trees. Hence $|c(C)|\le1$ for all such $C$.

(a) In $K_5$ all sets are connected, so $c$ has exactly one coordinate $1$ and one coordinate $-1$.

(b) In $K_{3,3}$ the sets $C$ in question are those for which neither $C$ nor $C'$ consists of at least two vertices of one colour class; among them are the single vertices, the pairs $\{a_i,b_j\}$ and the triples $\{a_i,b_j,b_k\}$, $\{a_i,a_k,b_j\}$. So all $c_v\in\{0,\pm1\}$. We may assume $c_{a_1}=1$. Then $c_{b_j}\in\{0,-1\}$ for all $j$. If all $c_{b_j}$ vanish, then $c=e_{a_1}-e_{a_i}$. Otherwise some $c_{b_j}=-1$, hence $c_{a_i}\in\{0,1\}$ for all $i$, and the number $k$ of the coordinates $1$ equals the number of the coordinates $-1$. For $k=1$, $c=e_{a_1}-e_{b_j}$; for $k=3$, $c=a_0$; and $k=2$ is impossible, since then $c(C)=2$ for the two vertices $a_i$ with $c_{a_i}=1$ and the vertex $b_j$ with $c_{b_j}=0$. Thus every vector of the system is $\pm(e_v-e_w)$ or $\pm a_0$. Finally $a_0$ and $e_{a_1}-e_{a_2}$ do not both occur: together with the edges $a_3b_1,a_3b_2,a_3b_3$ they have the determinant $\pm\det\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)=\pm2$, the entries being the values on the indicators of $\{a_1\}$ and $\{a_2\}$. The same holds for the other pairs of vertices of one colour class.
\end{proof}

The system of the nine vectors $e_{a_i}-e_{b_j}$ and $a_0$ is unimodular: for a forest of $K_{3,3}$ with two components $C,C'$ we have $a_0(C)\in\{0,\pm1\}$, the number of the $a_i$ in $C$ minus the number of the $b_j$ in $C$, because neither $C$ nor $C'$ consists of one vertex of one colour class and all three of the other. Its matroid is the regular matroid $R_{10}$; we denote the system by $R_{10}$ as well.

\begin{theorem}[Reduction to dimensions $4$ and $5$]\label{thm:finite}
Theorem~\ref{conj:schottky} below holds in all dimensions if it holds for $g=4$ and $g=5$. More precisely, if there is a non-cographic unimodular system $(a_e)$ and $\lambda\in(0,\infty)^E$ such that $\operatorname{Vor}(\mathbb Z^g,Q_\lambda)$ has property \textup{(R)}, then there are positive weights with this property on the graphic system of $K_5$, or on the graphic system of a graph $G$ with $K_{3,3}\subset G\subset K_6$, or on the system $R_{10}$.
\end{theorem}
\begin{proof}
By Tutte's theorem the matroid $M$ of $(a_e)$ has a minor $N_0=M/X\setminus Y$ isomorphic to $M(K_5)$ or $M(K_{3,3})$ \cite{Oxl11}. Let $F$ be the flat of $M/X$ spanned by the elements of $N_0$. By Lemma~\ref{lem:vorzon} and Theorem~\ref{thm:projection}, applied to the generators in $X$ one after the other and then to the face belonging to $F$, the zonotope of the unimodular system $(M/X)|F$ with the induced lengths has property (R). Its matroid has the rank of $N_0$ and contains $N_0$ as a restriction. Now apply Lemma~\ref{lem:ext}; elements which become zero vectors in the course of the contractions (loops of $M/X$) are discarded, and equal or opposite vectors are replaced by one vector, the lengths being added; neither changes the zonotope.
\end{proof}

The reduction uses Tutte's characterization of the cographic matroids among the regular ones by the excluded minors $M(K_5)$ and $M(K_{3,3})$; by Lemma~\ref{lem:ext} neither Seymour's decomposition theorem nor the bound for the number of elements of a regular matroid is needed to list the systems of rank $4$ and $5$. Those $G$ which contain a clique on five vertices reduce to $K_5$ by Proposition~\ref{prop:faces}. The question is thus reduced to finitely many unimodular systems in dimensions $4$ and $5$, with arbitrary positive weights. In dimension $4$ the question is whether the graphical zonotope of $K_5$ fails to have property (R) for all weights. This is true, for all positive real weights (Theorem~\ref{thm:K5all}), so that only rank $5$ remains. There the graphs with additional edges in both colour classes reduce to $K_5$ by a contraction, and $K_{3,3}$ with additional edges in one colour class and $R_{10}$ are settled by the same second order test, with three different families of limit nodes (Theorems~\ref{thm:K33all} and~\ref{thm:rank5}, Corollary~\ref{cor:rank5}).

By Corollary~\ref{cor:lattices}, on the Jacobian locus the zeros of the Fourier transform of the Voronoi polytope along a homology class $f$ are the eigenfrequencies of a self-adjoint first-order system on the metric graph itself, in which $f$ enters as a drift; among them are the points $2\pi\mu$ of the dual lattice. In the classical Schottky problem the Jacobians are characterized by properties of the theta function, a lattice sum; here the role of the theta function is played by the Fourier transform of the Voronoi polytope, whose lattice sum is the constant function.

\section{The second order test and $K_5$}\label{sec:K5}\label{subsec:K5}By Theorem~\ref{thm:finite} and Lemma~\ref{lem:vorzon}, Theorem~\ref{conj:schottky} for $g=4$ says that the graphical zonotope of $K_5$ has property (R) for no positive weights. We prove this for all positive real weights. The tool is a second order test at the origin of the phase space: the lowest homogeneous part of $E_u$ at $0$ is a spanning tree polynomial, at its double zeros the next part decides whether the double zero splits into real or into non-real zeros, and the test becomes explicit for directions $u$ in which four of the five coordinates cluster.

\begin{proposition}[Second order test at the origin]\label{prop:node}
Let $Z=Z(A\cdot t)$ be a zonotope of dimension $n$ with property \textup{(R)} in every direction. For $x\in\R^m$ let $T(x)=\sum_S|\det A_S|\prod_{l\in S}x_l$, and for $u$ with $b_l=\ip{a_l}u>0$ for all $l$ let
\[
\mathcal Q(x,u)=-\sum_S|\det A_S|\prod_{l\in S}x_l\cdot\Bigl[\frac12\Bigl(\sum_{l\notin S}\varepsilon^S_lb_lx_l\Bigr)^2+\frac16\sum_{l\in S}b_l^2x_l^2\Bigr],
\]
so that $T(x)+\mathcal Q(x,u)$ is the part of degree at most $n+2$ of $N_{A,u}(\tau)$ at $\tau_l=b_lx_l$, and $E_u=H_n+H_{n+2}+\dots$ with $H_n(\psi)=T(x)$, $H_{n+2}(\psi)=\mathcal Q(x,u)$ for $x_l=t_l\ip{a_l}\psi/\ip{a_l}u$.
\begin{enumerate}
\item[\textup{(a)}] If $\psi_0\in\R^n$, $w\in\mathcal K_u$ and $\zeta\mapsto H_n(\psi_0+\zeta w)$ has a double zero at $\zeta=0$, then $H_{n+2}(\psi_0)\cdot\partial_w^2H_n(\psi_0)\le0$.
\item[\textup{(b)}] Let $u_k$ be directions with $\ip{a_l}{u_k}>0$ for all $l$ which converge to some $u^0\in\R^n$, and let $\psi_k\in\R^n$ be such that $x^{(k)}_l=t_l\ip{a_l}{\psi_k}/\ip{a_l}{u_k}$ converges to $x^0_l$ for every $l$. If $T(x^0+\zeta t)=c\,\zeta^2+O(\zeta^3)$ with $c\ne0$, then $c\cdot \mathcal Q(x^0,u^0)\le0$. Here $\ip{a_l}{u^0}=0$ is allowed.
\end{enumerate}
\end{proposition}
\begin{proof}
(b) Let
\[\Phi(X,b)=\sum_S|\det A_S|\cos\Bigl(\sum_{l\notin S}\varepsilon^S_lb_lX_l\Bigr)\prod_{l\in S}X_l\operatorname{sinc}(b_lX_l)\]
with $\operatorname{sinc}s=\sin s/s$, an entire function of $(X,b)\in\C^m\times\C^m$ with $\Phi(X,b)=T(X)+\mathcal Q(X,b)+O(|X|^{n+4})$ uniformly for bounded $b$; here $\mathcal Q(X,b)$ is the polynomial above with $b$ as a variable. For $u$ with $b_l=\ip{a_l}u>0$ we have $E_u(\varphi)=\Phi(X,b)$ with $X_l=t_l\ip{a_l}\varphi/b_l$, and for $\varphi=r\psi_k+r^2\zeta u_k$ this is $X=r(x^{(k)}+r\zeta t)$. Hence
\[
r^{-n-2}E_{u_k}(r\psi_k+r^2\zeta u_k)=r^{-2}T(x^{(k)})+r^{-1}\zeta\,\partial_tT(x^{(k)})+\tfrac12\zeta^2\,\partial_t^2T(x^{(k)})+\mathcal Q(x^{(k)},b^{(k)})+O(r),
\]
locally uniformly in $\zeta$ and uniformly in $k$. Since $T(x^0)=\partial_tT(x^0)=0$, for every $r$ there is $k=k(r)$ with $|T(x^{(k)})|\le r^3$ and $|\partial_tT(x^{(k)})|\le r^2$, and with $x^{(k)}\to x^0$, $b^{(k)}\to b^0$ as $r\to0$. Along this sequence the left hand side converges to $c\,\zeta^2+\mathcal Q(x^0,u^0)$. If $\mathcal Q(x^0,u^0)/c>0$, the limit has a zero with $\Imag\zeta>0$, and by Hurwitz's theorem $E_{u_k}$ has a zero $r\psi_k+r^2\zeta u_k$ with $\Imag\zeta>0$, which lies in $\R^n+i\mathcal K_{u_k}$, in contradiction to Theorem~\ref{thm:localhyp}. (a) is proved in the same way with $u_k=u$, $\psi_k=\psi_0$ and $w$ in place of $u_k$ in the second term.
\end{proof}

For a graph, $T$ is the spanning tree polynomial in the conductances $x_{ij}=\lambda_{ij}(\psi_i-\psi_j)/(u_i-u_j)$, the weights multiplied by the slopes of the lines through the points $(u_i,\psi_i)$ of the plane, and $\zeta\mapsto T(x+\zeta\lambda)$ has a double zero at $0$ exactly when the reduced Laplacian with the conductances $x$ (one row and the corresponding column removed) has corank two, that is, when the Laplacian itself has rank $|V|-3$. We call such an $x$ a \emph{node}. The second order term is also a sum over subgraphs: at a node it is, up to the sign, the generating function of the spanning subgraphs with two independent cycles which form a theta graph, each weighted with the square of the difference of $u$ at its two branch vertices.

\begin{proposition}[The second order term of a graph]\label{prop:theta}
Let $G$ be a connected graph with the vertex set $V$, possibly with multiple edges, $a_e=e_i-e_j$ for the edges $e=ij$, and $u\in\R^V$, $b_e=u_i-u_j$. Let $\mathcal W$ be the set of the connected spanning subgraphs $W$ of $G$ with $|V|+1$ edges whose core, obtained by removing vertices of degree one as long as there are any, is a theta graph: two vertices $p_W$, $q_W$ joined by three internally disjoint paths. Then, with $x^W=\prod_{e\in W}x_e$,
\begin{equation}\label{eq:theta}
\mathcal Q(x,u)=-\frac12\sum_eb_e^2x_e^2\;T(x)+\frac13\sum_eb_e^2x_e^3\,\frac{\partial T}{\partial x_e}(x)-\sum_{W\in\mathcal W}x^W\,(u_{p_W}-u_{q_W})^2 .
\end{equation}
In particular $\mathcal Q$ is a polynomial in $x$ and $u$ which does not depend on the tiling, and at a node
\begin{equation}\label{eq:thetanode}
\mathcal Q(x,u)=-\sum_{W\in\mathcal W}x^W\,(u_{p_W}-u_{q_W})^2 .
\end{equation}
\end{proposition}
\begin{proof}
Let the signs $\varepsilon^S_l$ belong to a generic lift $h$ as in Lemma~\ref{lem:tiling}. The expression for $\mathcal Q$ in Proposition~\ref{prop:node} does not change if $a_l$, $h_l$ are replaced by $-a_l$, $-h_l$ for some $l$, since then $b_l$ and the signs $\varepsilon^S_l$ change their sign; so the orientations of the edges are arbitrary, and $b_e$ need not be positive. The bases are the spanning trees $S$, with $|\det A_S|=1$. Expanding the square,
\[
-\mathcal Q(x,u)=\frac16\sum_S x^S\sum_{e\in S}b_e^2x_e^2+\frac12\sum_Sx^S\sum_{e\notin S}b_e^2x_e^2+\sum_Sx^S\sum_{\{e,e'\}\cap S=\emptyset,\,e\ne e'}\varepsilon^S_e\varepsilon^S_{e'}\,b_eb_{e'}\,x_ex_{e'},
\]
the last sum being over unordered pairs. Since $\sum_{S\ni e}x^S=x_e\partial T/\partial x_e$, the first two sums give the first two terms of \eqref{eq:theta}. In the third sum we collect the terms with $S\cup\{e,e'\}=W$; $W$ is a connected spanning subgraph with $|V|+1$ edges, and the coefficient of $x^W$ is $\sum\varepsilon^S_e\varepsilon^S_{e'}b_eb_{e'}$ over the pairs $\{e,e'\}\subset W$ for which $S=W\setminus\{e,e'\}$ is a tree. By the definition of the signs, $-\varepsilon^S_e$ is the sign of $h_e-\sum_{f\in S}c_fh_f$ if $a_e=\sum_{f\in S}c_fa_f$. The core of $W$ has two independent cycles, so it is a theta graph, or it consists of two cycles $C_1,C_2$ with at most one common vertex, joined by a path if they are disjoint.

In the second case $e\in C_1$ and $e'\in C_2$, or conversely. Orient the edges of $C_1$ and of $C_2$ cyclically. Then $a_e=-\sum_{f\in C_1\setminus e}a_f$, so that $-\varepsilon^S_e$ is the sign of $\sum_{f\in C_1}h_f$ for all $e\in C_1$, and likewise for $C_2$. Hence the coefficient is $\pm\sum_{e\in C_1}b_e\sum_{e'\in C_2}b_{e'}=0$.

In the first case let $P_1,P_2,P_3$ be the three paths, oriented from $p=p_W$ to $q=q_W$, and $H_i=\sum_{f\in P_i}h_f$; then $\sum_{f\in P_i}b_f=u_p-u_q$ and $\sum_{f\in P_i}a_f=e_p-e_q$ for each $i$. The pairs in question are the pairs $e\in P_i$, $e'\in P_j$ with $i\ne j$. If $k$ is the third index, the tree $S$ contains $P_k$, so $a_e=\sum_{f\in P_k}a_f-\sum_{f\in P_i\setminus e}a_f$, and $-\varepsilon^S_e$ is the sign of $H_i-H_k$; likewise $-\varepsilon^S_{e'}$ is the sign of $H_j-H_k$. Therefore the coefficient is
\[
(u_p-u_q)^2\sum_{i<j}\sgn(H_i-H_k)\,\sgn(H_j-H_k)=(u_p-u_q)^2,
\]
because the product of the signs is $-1$ if $H_k$ is the middle one of the three numbers and $+1$ otherwise. (For a generic lift the three numbers $H_i$ are distinct; the left hand side of \eqref{eq:theta} does not depend on the lift, since $T+\mathcal Q$ is a Taylor polynomial of $N_{A,u}$.) This proves \eqref{eq:theta}. At a node all minors of order $|V|-2$ of the Laplacian vanish, hence $T$ and all derivatives $\partial T/\partial x_e$ vanish, which gives \eqref{eq:thetanode}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,v/.style={circle,fill,inner sep=1.4pt},b/.style={circle,draw,fill=white,inner sep=2.2pt,thick},t/.style={gray,thick},c/.style={very thick}]
\node[b,label=left:{$p_W$}] (p) at (0,0) {};
\node[b,label=right:{$q_W$}] (q) at (5,0) {};
\node[v] (a1) at (1.4,1.2) {}; \node[v] (a2) at (3.6,1.2) {};
\node[v] (m1) at (2.5,0) {};
\node[v] (c1) at (1.7,-1.2) {}; \node[v] (c2) at (3.3,-1.2) {};
\draw[c] (p) -- (a1) -- (a2) -- (q);
\draw[c] (p) -- (m1) -- (q);
\draw[c] (p) -- (c1) -- (c2) -- (q);
\node[v,gray] (s1) at (1.0,2.1) {}; \node[v,gray] (s2) at (2.2,2.3) {};
\node[v,gray] (s3) at (2.5,0.75) {};
\node[v,gray] (s4) at (4.6,-1.7) {}; \node[v,gray] (s5) at (5.6,-1.4) {};
\draw[t] (a1) -- (s1); \draw[t] (a1) -- (s2);
\draw[t] (m1) -- (s3);
\draw[t] (c2) -- (s4) -- (s5);
\end{tikzpicture}
\caption{A subgraph $W\in\mathcal W$: its core (black) is a theta graph, three internally disjoint paths between the branch vertices $p_W$ and $q_W$; the other edges of $W$ (grey) form trees attached to the core. At a node, $W$ contributes $-x^W(u_{p_W}-u_{q_W})^2$ to the second order term \eqref{eq:thetanode}.}
\label{fig:theta}
\end{figure}

\begin{remark}[Why theta graphs]\label{rem:whytheta}
The first order part of the test, the spanning tree polynomial $T$, is real stable for every graph, so it does not see planarity. The second order part is a sum over spanning subgraphs with two independent cycles, and by the proof of Proposition~\ref{prop:theta} only those whose two cycles share a path, the theta graphs, contribute; two cycles with at most one common vertex cancel. So the test measures how the cycles of $G$ overlap, which is also what MacLane's criterion of planarity is about (a graph is planar if and only if its cycle space has a basis in which every edge lies in at most two cycles \cite{Mac37}). The sign of the sum in Proposition~\ref{prop:theta} cannot be read off from the signs of its terms. For planar graphs Proposition~\ref{prop:planarsquare} identifies what remains of it in the dual graph, minus a square, and so proves directly that the sign condition of Proposition~\ref{prop:node} holds at every node. Conversely, for every non-planar graph and all positive weights the condition fails at some node which is a limit of conductances (Theorem~\ref{thm:signtest}). That proof uses the three families of nodes of Sections~\ref{sec:K5} and~\ref{sec:K33} and Wagner's theorem.
\end{remark}

Since $\mathcal Q$ is a polynomial in $u$, \eqref{eq:thetanode} also holds for the limit directions $u^0$ of Proposition~\ref{prop:node}(b). For positive conductances the right hand side of \eqref{eq:thetanode} is negative; the nodes used below have conductances of both signs.

\subsubsection*{Realizable nodes}
At a node $x$ and for $\lambda\in(0,\infty)^E$ we write $T(x+\zeta\lambda)=c_\lambda(x)\,\zeta^2+O(\zeta^3)$. As in the proof of Lemma~\ref{lem:star}(a) below, $c_\lambda(x)\ne0$, and its sign is $(-1)^k$, where $k$ is the number of negative eigenvalues of the Laplacian with the conductances $x$.

The nodes to which the test will be applied are limits of conductances. Let $G$ be a graph and $\lambda\in(0,\infty)^E$. We call a pair $(x,u^0)$, $x\in\R^E$, $u^0\in\R^V$, \emph{$\lambda$-realizable} if there are $u^{(n)}\to u^0$ with $u^{(n)}_i\ne u^{(n)}_j$ for all edges $ij$, and $\psi^{(n)}\in\R^V$, such that $\lambda_{ij}(\psi^{(n)}_i-\psi^{(n)}_j)/(u^{(n)}_i-u^{(n)}_j)\to x_{ij}$ for all edges; the limit $u^0$ may have equal values at adjacent vertices. Passing to a subsequence along which the order of the values of $u^{(n)}$ at the ends of each edge is constant, Proposition~\ref{prop:node}(b) applies to every $\lambda$-realizable pair $(x,u^0)$ with a node $x$: if $Z_G(\lambda)$ has property \textup{(R)}, then $c_\lambda(x)\,\mathcal Q(x,u^0)\le0$. In the constructions below some coordinates of $u^{(n)}$ cluster, and inside a cluster the conductances are the weights times the slopes of the lines through points of the plane (Figure~\ref{fig:K5}). For three points all slopes can be prescribed:

\begin{lemma}[Three slopes]\label{lem:slopes}
For real numbers $c_{12},c_{13},c_{23}$ there are points $(v^{(n)}_i,d^{(n)}_i)$ of the plane, $i=1,2,3$, with pairwise distinct abscissae in $[0,2]$ whose order does not depend on $n$, such that the slope of the line through the points $i$ and $k$ converges to $c_{ik}$ for the three pairs.
\end{lemma}
\begin{proof}
If the three numbers are pairwise distinct, let $c_{pq}$ be the middle one and $m$ the third index; then $w=(c_{pq}-c_{mq})/(c_{pm}-c_{mq})\in(0,1)$, and the points $(v_p,d_p)=(0,0)$, $(v_m,d_m)=(w,wc_{pm})$, $(v_q,d_q)=(1,c_{pq})$ have exactly these slopes. If they are equal, take three points on a line of this slope. If exactly two of them are equal, say $c_{mp}=c_{mq}\ne c_{pq}$, take $(v_m,d_m)=(0,0)$, $(v_p,d_p)=(1,c_{mp})$ and $(v_q,d_q)=(1+\eta'',c_{mp}+\eta''c_{pq})$ with $\eta''\to0$; the slopes are $c_{mp}$, $c_{pq}$ and $(c_{mp}+\eta''c_{pq})/(1+\eta'')\to c_{mq}$.
\end{proof}

\subsubsection*{All weights}
Let $G=K_5$. For $a\in(0,\infty)^4$, indexed by $j=2,\dots,5$, with $\sigma=\sum_ja_j$, for $t\in\R^4$ with $\sum_jt_j=0$ and $\theta\in\{1,-1\}$ let $x=x(a,t,\theta)\in\R^E$ be given by
\begin{equation}\label{eq:starx}
x_{1j}=a_j,\qquad x_{jk}=-\Bigl(\frac{a_ja_k}\sigma+\theta\,t_jt_k\Bigr)\quad(2\le j<k\le5).
\end{equation}

\begin{lemma}\label{lem:star}
Let $x=x(a,t,\theta)$ with $t\ne0$, and $\rho_j=\sqrt \sigma\,t_j/a_j$.
\begin{enumerate}
\item[\textup{(a)}] The Laplacian of $K_5$ with the conductances $x$, without the row and the column of the vertex $1$, is $aa^T/\sigma+\theta\,tt^T$. Hence it has rank $2$, and for every $\lambda\in(0,\infty)^E$ one has $T(x+\zeta\lambda)=c\,\zeta^2+O(\zeta^3)$ with $\theta c>0$.
\item[\textup{(b)}] For $u^0=e_1$ \textup{(}so that $b_{1j}=1$ and $b_{jk}=0$\textup{)}
\[
\mathcal Q(x,e_1)=-e_3(a)\,T_4(x)-a_2a_3a_4a_5\sum_{m=2}^5T_{3,m}(x),
\]
where $e_3$ is the elementary symmetric polynomial, $T_4$ is the spanning tree polynomial of the complete graph on $\{2,3,4,5\}$ and $T_{3,m}$ that of the triangle on $\{2,3,4,5\}\setminus\{m\}$, in the variables $x_{jk}$. Moreover $T_4(x)=-\frac{a_2a_3a_4a_5}{\sigma}\bigl(1-\frac\theta\sigma\sum_ja_j\rho_j^2\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The entry $(j,k)$, $j\ne k$, of this matrix is $-x_{jk}$, and the entry $(j,j)$ is $a_j+\sum_{k\ne j}x_{jk}=a_j-a_j(\sigma-a_j)/\sigma+\theta t_j^2$, because $\sum_{k\ne j}t_k=-t_j$. The vectors $a$ and $t$ are linearly independent, since $\sum_jt_j=0<\sum_ja_j$, so $M=aa^T/\sigma+\theta tt^T$ has rank $2$, with one positive eigenvalue and one of the sign of $\theta$. By the matrix-tree theorem $T(x+\zeta\lambda)=\det(M+\zeta L)$ with the reduced Laplacian $L$ of the weights $\lambda$, which is positive definite; the terms of degree $0$ and $1$ in $\zeta$ vanish because all minors of order $3$ of $M$ vanish, and $c=\det L$ times the product of the two non-zero eigenvalues of $L^{-1/2}ML^{-1/2}$, which has the sign of $\theta$ by the law of inertia.
(b) By (a), $x$ is a node, and we use \eqref{eq:thetanode} with $u=e_1$: $(u_p-u_q)^2$ is $1$ if exactly one of the branch vertices is the vertex $1$, and $0$ otherwise. Let $W\in\mathcal W$ have the branch vertex $1$. If $1$ has degree $3$ in $W$, then $W$ without the vertex $1$ is a spanning tree of the complete graph on $\{2,3,4,5\}$. If it has degree $4$, one of the four edges $1m$ is not in the core, so $m$ has degree one, and $W$ without $1$ and $m$ is a spanning tree of the triangle on the other three vertices. Conversely every subgraph of one of these two kinds belongs to $\mathcal W$ and has the branch vertex $1$. This gives the first formula. By the matrix-tree theorem $T_4$ is the determinant of the Laplacian of the conductances $x_{jk}$ on $\{2,3,4,5\}$ without the row and the column of some $m$; by (a) this is the matrix $-D+a'a'^{\mathsf T}/\sigma+\theta\,t't'^{\mathsf T}$, where $D=\operatorname{diag}(a_j,a_k,a_l)$ and $a'$, $t'$ are the restrictions of $a$, $t$. Since $\sum_{i\ne m}a_i=\sigma-a_m$ and $\sum_{i\ne m}t_i=-t_m$,
\[
T_4=\det(-D)\,\det\begin{pmatrix}1-\dfrac{\sigma-a_m}\sigma&\dfrac{t_m}\sigma\\[2mm]\theta\,t_m&1-\theta\sum_{i\ne m}\dfrac{t_i^2}{a_i}\end{pmatrix}=-\frac{a_2a_3a_4a_5}\sigma\Bigl(1-\frac\theta \sigma\sum_{i}a_i\rho_i^2\Bigr),
\]
because $t_i^2/a_i=a_i\rho_i^2/\sigma$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,v/.style={circle,fill,inner sep=1.5pt}]
% left: the coordinates of u on a line, at three scales
\draw[->] (-0.3,0) -- (6.3,0) node[right,font=\footnotesize] {$u$};
\node[v,label=below:{\footnotesize$u_1=1$}] at (6,0) {};
\node[v,label=below:{\footnotesize$u_5=\eta$}] at (1.6,0) {};
\draw[densely dotted] (0,0) circle (0.35);
\draw[densely dotted] (0.25,0.25) -- (0.9,1.55);
\begin{scope}[shift={(0.2,2.1)}]
\draw (-0.6,-0.55) rectangle (2.4,0.55);
\draw[->] (-0.5,0) -- (2.3,0);
\node[v,label=below:{\footnotesize$u_2$}] at (0.1,0) {};
\node[v,label=below:{\footnotesize$u_3$}] at (0.9,0) {};
\node[v,label=below:{\footnotesize$u_4$}] at (1.9,0) {};
\node[font=\scriptsize,anchor=west] at (2.45,0) {scale $\eta\eta'$};
\end{scope}
% right: the (u,psi)-plane: conductances are weights times slopes
\begin{scope}[shift={(8,-0.6)}]
\draw[->] (-0.2,0) -- (3.4,0) node[right,font=\footnotesize] {$v_j$};
\draw[->] (0,-0.2) -- (0,2.8) node[above,font=\footnotesize] {$d_j$};
\node[v,label=below right:{\footnotesize$p$}] (P) at (0.3,0.4) {};
\node[v,label=above:{\footnotesize$m$}] (M) at (1.4,2.2) {};
\node[v,label=right:{\footnotesize$q$}] (Q) at (2.9,1.0) {};
\draw (P) -- node[left,font=\scriptsize] {$c_{pm}$} (M);
\draw (M) -- node[above right,font=\scriptsize] {$c_{mq}$} (Q);
\draw (P) -- node[below,font=\scriptsize] {$c_{pq}$} (Q);
\end{scope}
\end{tikzpicture}
\caption{The directions in the proof of Theorem~\ref{thm:K5all}. Left: $u\to e_1$, with $u_5=\eta$ and the coordinates $u_2,u_3,u_4$ clustering at the smaller scale $\eta\eta'$. Right: inside the cluster the conductances $x_{jk}=\lambda_{jk}(d_j-d_k)/(v_j-v_k)$ are the weights times the slopes of the lines through the points $(v_j,d_j)$, so three prescribed values $c_{jk}=x^0_{jk}/\lambda_{jk}$ can be realized by three points of the plane.}
\label{fig:K5}
\end{figure}

\begin{theorem}[$K_5$ with arbitrary weights]\label{thm:K5all}
For every $\lambda\in(0,\infty)^E$ the graphical zonotope $Z_{K_5}(\lambda)$ does not have property \textup{(R)}.
\end{theorem}
\begin{proof}
Suppose that $Z_{K_5}(\lambda)$ has property (R). Let $a_j=\lambda_{1j}$, $\sigma=a_2+a_3+a_4+a_5$, $\Sigma_5=\lambda_{25}+\lambda_{35}+\lambda_{45}$, and for $\kappa<0$
\[
\nu_j=\kappa\lambda_{j5}+\frac{a_ja_5}\sigma\quad(j=2,3,4),\qquad \nu=\nu_2+\nu_3+\nu_4=\kappa\Sigma_5+\frac{a_5(\sigma-a_5)}\sigma .
\]
Let $\kappa<-a_5/\Sigma_5$, so that $\nu<0$, and put $\theta=-1$, $t_5=\sqrt{-\nu}$, $t_j=\nu_j/t_5$ for $j=2,3,4$. Then $\sum_jt_j=(\nu+t_5^2)/t_5=0$, $t_jt_5=\nu_j$ and $t_jt_k=-\nu_j\nu_k/\nu$, so that the vector $x^0=x(a,t,-1)$ of \eqref{eq:starx} is
\[
x^0_{1j}=\lambda_{1j},\qquad x^0_{j5}=\kappa\,\lambda_{j5}\quad(j=2,3,4),\qquad x^0_{jk}=-\Bigl(\frac{a_ja_k}\sigma+\frac{\nu_j\nu_k}\nu\Bigr)\quad(2\le j<k\le4).
\]

\emph{Step 1: the pair $(x^0,e_1)$ is $\lambda$-realizable.} We construct directions $u$ with distinct coordinates in a fixed order, converging to $e_1$ (Figure~\ref{fig:K5}), and points $\psi$ such that $x_e=\lambda_e(\psi_i-\psi_j)/(u_i-u_j)\to x^0_e$ for all edges $e=ij$. Let $c_{jk}=x^0_{jk}/\lambda_{jk}$ for the three pairs in $\{2,3,4\}$, and let $\eta,\eta'\to0$. Put
\[
u=(1,\ \eta\eta'v_2,\ \eta\eta'v_3,\ \eta\eta'v_4,\ \eta),\qquad\psi=(1,\ \eta\eta'd_2,\ \eta\eta'd_3,\ \eta\eta'd_4,\ \eta\kappa)
\]
with $v_j\in[0,2]$ pairwise distinct. Then $x_{1j}\to\lambda_{1j}$, $x_{j5}=\lambda_{j5}(\eta'd_j-\kappa)/(\eta'v_j-1)\to\kappa\lambda_{j5}$, and $x_{jk}=\lambda_{jk}(d_j-d_k)/(v_j-v_k)$ for $2\le j<k\le4$. By Lemma~\ref{lem:slopes} the three points $(v_j,d_j)$ can be chosen so that these slopes are, or converge to, the numbers $c_{jk}$.

\emph{Step 2.} By Lemma~\ref{lem:star}(a), $T(x^0+\zeta\lambda)=c\,\zeta^2+O(\zeta^3)$ with $c<0$, and Proposition~\ref{prop:node}(b), applied to the pair of Step~1, gives $\mathcal Q(x^0,e_1)\ge0$.

\emph{Step 3: $\mathcal Q(x^0,e_1)<0$ for large $|\kappa|$.} Put $R=-\kappa$. Then $t_j=O(\sqrt R)$ for all $j$, because $t_5^2=-\nu$ and $t_j^2=-\nu_j^2/\nu$, and $x^0_{jk}=t_jt_k-a_ja_k/\sigma$ by \eqref{eq:starx}. By Lemma~\ref{lem:star}(b), $T_4(x^0)=O(R)$, since $\rho_j^2=O(R)$. In a triangle $\{j,k,l\}=\{2,3,4,5\}\setminus\{m\}$ the leading term of $T_{3,m}(x^0)=x^0_{jk}x^0_{kl}+x^0_{jk}x^0_{jl}+x^0_{jl}x^0_{kl}$ is $t_jt_kt_l(t_j+t_k+t_l)=-t_2t_3t_4t_5$, with an error $O(R)$; it is the same for all four $m$. Finally $t_2t_3t_4t_5=\nu_2\nu_3\nu_4/t_5^2=-\nu_2\nu_3\nu_4/\nu=-R^2\lambda_{25}\lambda_{35}\lambda_{45}/\Sigma_5+O(R)$. Hence, by Lemma~\ref{lem:star}(b),
\[
\mathcal Q(x^0,e_1)=4a_2a_3a_4a_5\,t_2t_3t_4t_5+O(R)=-\frac{4\,a_2a_3a_4a_5\,\lambda_{25}\lambda_{35}\lambda_{45}}{\lambda_{25}+\lambda_{35}+\lambda_{45}}\,R^2+O(R),
\]
which is negative for large $R$, in contradiction to Step~2.
\end{proof}

The proof uses all ten edges: the coefficient of $R^2$ contains the weights of the four edges at the vertex $1$ and of the three edges at the vertex $5$, and the three numbers $c_{jk}$ can be prescribed only if the weights $\lambda_{23},\lambda_{24},\lambda_{34}$ are positive; if one of the ten weights is zero, the graph is planar and has property (R). The directions used are degenerate: four coordinates of $u$ cluster, three of them at a second, smaller scale. The limit node has one positive and one negative eigenvalue, the conductances $\kappa\lambda_{j5}$ of the edges at the vertex $5$ are negative and large, and those inside the cluster are positive and large.

\section{The graph $K_{3,3}$ and rank $5$}\label{sec:K33}\label{subsec:K33}The second order test also settles the second Kuratowski graph, by a different mechanism: one edge is hidden inside a cluster of two vertices, its conductance $s$ is a free parameter, for $s=0$ the graph is planar and the second order term vanishes at the nodes used, and its derivative with respect to $s$ is positive.

Let $G=K_{3,3}$ with the colour classes $\{a_1,a_2,a_3\}$, $\{b_1,b_2,b_3\}$ and $\lambda\in(0,\infty)^E$. Put $\alpha_j=\lambda_{a_1b_j}$, $\beta_i=\lambda_{a_ib_1}$ for $i,j\in\{2,3\}$, $A=\alpha_2+\alpha_3$, $B=\beta_2+\beta_3$. For real $s$ with $|s|$ small and $\xi\ne0$ let
\[
D=s(A+B)+AB,\qquad p=-\frac{\beta_2\beta_3(s+A)}D,\qquad r=-\frac{\alpha_2\alpha_3(s+B)}D,
\]
let $\zeta$ be a root of $\zeta^2+(\xi+p/\xi)\zeta+r=0$, which is real and simple because $r<0$, and $(w_{a_2},w_{a_3},w_{b_2},w_{b_3})=(\xi,\,p/\xi,\,\zeta,\,r/\zeta)$, so that $\sum w=0$. Define $x=x(s,\xi)\in\R^E$ by
\begin{equation}\label{eq:K33x}
x_{a_1b_1}=s,\qquad x_{a_1b_j}=\alpha_j,\qquad x_{a_ib_1}=\beta_i,\qquad x_{a_ib_j}=-w_{a_i}w_{b_j}-\frac{\beta_i\alpha_j\,s}D\qquad(i,j\in\{2,3\}).
\end{equation}

\begin{lemma}\label{lem:K33}
\textup{(a)} The Laplacian of $K_{3,3}$ with the conductances $x(s,\xi)$ has rank $3$, and its three non-zero eigenvalues are positive; hence $T(x+\zeta\lambda)=c\,\zeta^2+O(\zeta^3)$ with $c>0$.
\textup{(b)} Let $u^0$ be the indicator of $\{a_1,b_1\}$. Then, for fixed $\xi$,
\[
\mathcal Q(x(s,\xi),u^0)=\frac{4\,\alpha_2^2\alpha_3^2\beta_2^2\beta_3^2}{(\alpha_2+\alpha_3)(\beta_2+\beta_3)}\;s+O(s^2)\qquad(s\to0).
\]
\end{lemma}
\begin{proof}
(a) The block of the Laplacian belonging to $a_1,b_1$ is $\bigl(\begin{smallmatrix}s+A&-s\\-s&s+B\end{smallmatrix}\bigr)$, with determinant $D>0$ and positive trace. Its Schur complement is the Laplacian on $a_2,a_3,b_2,b_3$ with the conductances $\beta_2\beta_3(s+A)/D$ for $a_2a_3$, $\alpha_2\alpha_3(s+B)/D$ for $b_2b_3$ and $x_{a_ib_j}+\beta_i\alpha_js/D$ for $a_ib_j$; by the choice of $w$ these are the numbers $-w_vw_{v'}$, and since $\sum_vw_v=0$ the Schur complement is $ww^T$, of rank one and positive semidefinite. The statement on $T$ follows as in Lemma~\ref{lem:star}(a).

(b) Let $u=h\,e_{a_1}+k\,e_{b_1}$. By \eqref{eq:thetanode}, $\mathcal Q(x,u)=A_sh^2+2B_shk+C_sk^2$, where $A_s=-\sum x^W$ over the $W\in\mathcal W$ with the branch vertex $a_1$, $C_s$ is defined in the same way with $b_1$, and $B_s=\sum x^W$ over the $W$ with the branch vertices $a_1$ and $b_1$. If $a_1$ is a branch vertex of $W$, its three edges lie in $W$, and $W$ without $a_1$ is a spanning tree of $K_{3,3}-a_1$; conversely every such tree, completed by the three edges at $a_1$, lies in $\mathcal W$. Hence $A_s=-s\,\alpha_2\alpha_3\,T_{K_{3,3}-a_1}(x(s))$. At $s=0$ the vertex $a_1$ has only two edges with non-zero conductance. Eliminating it adds to $K_{3,3}-a_1$ an edge between $b_2$ and $b_3$, of conductance $\alpha_2\alpha_3/A$, and by (a) the reduced Laplacian of the resulting graph has corank $2$. Removing this edge changes the rank by at most one, so $T_{K_{3,3}-a_1}(x(0))=0$. Since $x(s)$ is differentiable, $A_s=O(s^2)$, and likewise $C_s=O(s^2)$. If $a_1$ and $b_1$ are both branch vertices, $W$ contains the five edges at $a_1$ and $b_1$ and a perfect matching of the four edges $a_ib_j$, $i,j\in\{2,3\}$. So, with $d_{ij}=x_{a_ib_j}$,
\[
B_s=s\,\alpha_2\alpha_3\beta_2\beta_3\,(d_{22}d_{33}+d_{23}d_{32}).
\]
At $s=0$ we have $d_{ij}=-\mu_i\nu_j$ with $\mu_i=w_{a_i}$, $\nu_j=w_{b_j}$, and $\mu_2\mu_3=p=-\beta_2\beta_3/B$, $\nu_2\nu_3=r=-\alpha_2\alpha_3/A$ (the values at $s=0$). So the bracket is $2\mu_2\mu_3\nu_2\nu_3=2\alpha_2\alpha_3\beta_2\beta_3/(AB)$, and $h=k=1$ gives the assertion. The diagonal terms are of second order, and the mixed term decides the sign.
\end{proof}

\begin{theorem}[$K_{3,3}$ with arbitrary weights]\label{thm:K33all}
For every $\lambda\in(0,\infty)^E$ the graphical zonotope $Z_{K_{3,3}}(\lambda)$ does not have property \textup{(R)}. The same holds for every graph obtained from $K_{3,3}$ by adding one edge, with arbitrary positive weights. It also holds for the zonotopes generated by the unimodular system $R_{10}$, with arbitrary positive lengths of the ten generators.
\end{theorem}
\begin{proof}
Suppose that $Z_{K_{3,3}}(\lambda)$ has property (R), fix $\xi\ne0$ and a small $s>0$, and let $x^0=x(s,\xi)$. We construct directions $u$ with distinct coordinates in a fixed order, converging to $u^0$, and points $\psi$ such that $x_e=\lambda_e(\psi_i-\psi_j)/(u_i-u_j)\to x^0_e$ for all edges. For $\eta,\eta'\to0$ let
\begin{align*}
u_{a_1}&=1,&u_{b_1}&=1+\eta',&u_v&=\eta v_v,\\
\psi_{a_1}&=1,&\psi_{b_1}&=1+\eta's/\lambda_{a_1b_1},&\psi_v&=\eta d_v\qquad(v\in\{a_2,a_3,b_2,b_3\}).
\end{align*}
Then $x_{a_1b_1}=s$, the conductances of the four other edges at $a_1$ or $b_1$ converge to their weights, and $x_{a_ib_j}=\lambda_{a_ib_j}(d_{a_i}-d_{b_j})/(v_{a_i}-v_{b_j})$. So we need four points $(v_v,d_v)$ of the plane such that the slopes of the four lines $a_ib_j$ are prescribed numbers $c_{ij}$, or converge to them. Take $(v_{a_2},d_{a_2})=(0,0)$, $(v_{a_3},d_{a_3})=(1,\tau)$, and for $b_j$ the intersection of the line through $a_2$ with the slope $c_{2j}$ and the line through $a_3$ with the slope $c_{3j}$, that is, $v_{b_j}=(c_{3j}-\tau)/(c_{3j}-c_{2j})$. For $c$ in a dense open set and suitable $\tau$ the four abscissae are distinct; for the other $c$ we approximate $c$ by such points and pass to a subsequence along which the order of the abscissae is constant.

By Lemma~\ref{lem:K33}(a) and Proposition~\ref{prop:node}(b), $\mathcal Q(x(s,\xi),u^0)\le0$ for all small $s>0$, in contradiction to Lemma~\ref{lem:K33}(b).

Now let $G$ be $K_{3,3}$ with one more edge; we may assume that it is $a_2a_3$, with the weight $\mu>0$. By Proposition~\ref{prop:theta} the polynomials $T$ and $\mathcal Q$ of $G$ reduce to those of $K_{3,3}$ when the variable of the edge $a_2a_3$ is zero, and the Laplacians coincide. In the construction above take $\tau=0$; then $\psi_{a_2}=\psi_{a_3}$, so that the conductance of the new edge is $0$, and for $c$ in a dense open set the abscissae $0$, $1$, $c_{3j}/(c_{3j}-c_{2j})$ are distinct. The rest of the proof is unchanged.

Finally consider the system $R_{10}$ of Section~\ref{sec:red}, the nine vectors $e_{a_i}-e_{b_j}$ together with $a_0$. Let $t_0>0$ be the length of the generator $a_0$. Since the system is unimodular, $T(x)=\det(\sum_lx_la_la_l^T)$, and for $x_0=0$ this matrix is the Laplacian of $K_{3,3}$; moreover the polynomials $T$ and $\mathcal Q$ of $R_{10}$ reduce to those of $K_{3,3}$ when $x_0=0$, since the terms of the bases which contain the generator $a_0$ have the factor $x_0$ and the signs $\varepsilon^S_l$ of the other bases are those of a tiling for $K_{3,3}$. So it suffices to arrange in the construction above that $x_0=t_0\ip{a_0}\psi/\ip{a_0}u\to0$. Take $\eta'=\eta^2$. Then $\ip{a_0}\psi=\eta\,\Delta_d-\eta^2s/\lambda_{a_1b_1}$ and $\ip{a_0}u=\eta\,\Delta_v-\eta^2$ with $\Delta_d=d_{a_2}+d_{a_3}-d_{b_2}-d_{b_3}$ and $\Delta_v$ defined in the same way. For the four points chosen above, $\Delta_d$ is a polynomial of degree one in $\tau$, with the leading coefficient $c_{32}/(c_{32}-c_{22})+c_{23}/(c_{33}-c_{23})$; for $c$ in a dense open set it vanishes for one $\tau$, for which the abscissae are distinct and $\Delta_v\ne0$, and then $x_0=O(\eta)$. The sign of $\ip{a_0}u$ is constant for small $\eta$, and the rest of the proof is unchanged.
\end{proof}

\subsubsection*{Additional edges inside one colour class}
Two graphs remain: $K_{3,3}$ with two and with three additional edges inside one colour class. For them we use a third family of limit nodes, in which the three vertices of this class form the cluster, at the origin, and the other three vertices lie on three lines through the origin.

Let $G$ be $K_{3,3}$ together with a set $E_A$ of edges inside $\{a_1,a_2,a_3\}$, let $\lambda_{ij}>0$ be the weight of the edge $a_ib_j$, $\mu_{ik}>0$ the weight of $a_ia_k\in E_A$, and $\Gamma_j=\lambda_{1j}+\lambda_{2j}+\lambda_{3j}$. For $m\in\R^3$ with $m_1m_2m_3\ne0$ let
\begin{equation}\label{eq:clusterx}
x_{a_ib_j}=m_j\lambda_{ij},\qquad y_{ik}=-\sum_{j=1}^3\frac{m_j\lambda_{ij}\lambda_{kj}}{\Gamma_j}\quad(1\le i<k\le3),
\end{equation}
and let $x=x(m)\in\R^E$ consist of the numbers $x_{a_ib_j}$ and of $x_{a_ia_k}=y_{ik}$ for $a_ia_k\in E_A$.

\begin{lemma}\label{lem:cluster}
Let $y_{ik}=0$ for all pairs $i<k$ with $a_ia_k\notin E_A$.
\begin{enumerate}
\item[\textup{(a)}] The Laplacian of $G$ with the conductances $x(m)$ has rank $3$, and its non-zero eigenvalues have the signs of $m_1,m_2,m_3$. Hence $T(x+\zeta\nu)=c\,\zeta^2+O(\zeta^3)$ for every vector $\nu$ of positive weights on the edges of $G$, with $c\ne0$ of the sign of $m_1m_2m_3$.
\item[\textup{(b)}] For $\beta\in\R^3$ and the vector $u^0$ with $u^0_{a_i}=0$, $u^0_{b_j}=\beta_j$,
\[
\mathcal Q(x(m),u^0)=\Gamma_1\Gamma_2\Gamma_3\;m_1m_2m_3\,\Bigl[(\omega_1+\omega_2+\omega_3)^2-2(\omega_1^2+\omega_2^2+\omega_3^2)\Bigr],\qquad \omega_j=\frac{m_j^2\beta_j\,\lambda_{1j}\lambda_{2j}\lambda_{3j}}{\Gamma_j}.
\]
\item[\textup{(c)}] More generally, let $G'$ consist of three terminals $a_1,a_2,a_3$, possibly joined by edges, and $r$ further vertices $b_1,\dots,b_r$, each joined to the three terminals and to nothing else. Let $x$ be real conductances with $d_j=\sum_ix_{a_ib_j}\ne0$, put $k_j=x_{a_1b_j}x_{a_2b_j}x_{a_3b_j}/d_j$, and suppose that the Laplacian on the terminals obtained by eliminating all $b_j$ vanishes. Then $x$ is a node, $c$ has the sign of $\prod_jd_j$, and for $u^0_{a_i}=0$, $u^0_{b_j}=\beta_j$ and $\omega_j=k_j\beta_j$
\[
\mathcal Q(x,u^0)=\Bigl(\prod_{j=1}^rd_j\Bigr)\Bigl[\Bigl(\sum_{j=1}^r\omega_j\Bigr)^2-2\sum_{j=1}^r\omega_j^2\Bigr].
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The block of the Laplacian belonging to $b_1,b_2,b_3$ is the diagonal matrix with the entries $m_j\Gamma_j\ne0$. Its Schur complement is a matrix on $a_1,a_2,a_3$ with the entry $-y_{ik}-\sum_jm_j\lambda_{ij}\lambda_{kj}/\Gamma_j=0$ at $(i,k)$, $i\ne k$ (for $a_ia_k\notin E_A$ by the hypothesis), and with the entry
\[
\sum_jm_j\lambda_{ij}+\sum_{k\ne i}y_{ik}-\sum_j\frac{m_j\lambda_{ij}^2}{\Gamma_j}=\sum_jm_j\lambda_{ij}\Bigl(1-\frac{\lambda_{1j}+\lambda_{2j}+\lambda_{3j}}{\Gamma_j}\Bigr)=0
\]
at $(i,i)$. So the Laplacian is congruent to $\operatorname{diag}(m_1\Gamma_1,m_2\Gamma_2,m_3\Gamma_3,0,0,0)$. The statement on $T$ follows as in Lemma~\ref{lem:star}(a): the Laplacian without the row and the column of one vertex has the same rank and the same signs, and $c$ is a positive multiple of the product of its three non-zero eigenvalues relative to the positive definite reduced Laplacian of $\nu$.

(c) Eliminating the $b_j$ shows that the Laplacian is congruent to $\operatorname{diag}(d_1,\dots,d_r)\oplus0$, so $x$ is a node and $c$ has the sign of $\prod_jd_j$, as in Lemma~\ref{lem:star}(a). By \eqref{eq:thetanode}, $\mathcal Q(x,u^0)$ is a quadratic form in $\beta$. \emph{Mixed terms.} The product $\beta_j\beta_k$, $j\ne k$, occurs only for the branch vertices $b_j,b_k$, with the coefficient $2\sum x^W$. The six edges at $b_j$ and $b_k$ form a theta graph through $a_1,a_2,a_3$, so every other $b_l$ has degree one in $W$ and is joined to one terminal, and $W$ contains no terminal edge. The coefficient is therefore $2\bigl(\prod_{l\ne j,k}d_l\bigr)\prod_ix_{a_ib_j}\prod_ix_{a_ib_k}=2\bigl(\prod_ld_l\bigr)k_jk_k$. \emph{Square terms.} $\beta_j^2$ occurs for every branch pair containing $b_j$, with the coefficient $-\sum x^W$ over the $W$ in which $b_j$ is a branch vertex. These are the $W$ which contain the three edges at $b_j$ and for which $W-b_j$ is a spanning tree of $G'-b_j$. So the coefficient is $-\prod_ix_{a_ib_j}\cdot T_{G'-b_j}(x)$. Eliminating the $b_l$, $l\ne j$, gives $T_{G'-b_j}=\bigl(\prod_{l\ne j}d_l\bigr)\det S_j$, where $S_j$ is the reduced Laplacian on the terminals of $G'-b_j$. By hypothesis $S_j$ is minus the reduced terminal Laplacian of the star at $b_j$ alone, which has the conductances $x_{a_ib_j}x_{a_kb_j}/d_j$. For a $2\times2$ matrix the sign does not matter, and the determinant for a triangle with the conductances $g_{12},g_{13},g_{23}$ is $g_{12}g_{13}+g_{12}g_{23}+g_{13}g_{23}$, here $\prod_ix_{a_ib_j}\sum_ix_{a_ib_j}/d_j^2=k_j$. So the coefficient is $-\bigl(\prod_ld_l\bigr)k_j^2$, and collecting the terms gives the formula.

(b) is the case $r=3$ of (c), with $d_j=m_j\Gamma_j$ and $k_j=m_j^2\lambda_{1j}\lambda_{2j}\lambda_{3j}/\Gamma_j$.
\end{proof}

In the coordinates $\omega$ the bracket in (c) is the form with the matrix $\mathbf 1\mathbf 1^{\mathsf T}-2I_r$. Its eigenvalues are $r-2$ on the constants and $-2$ on their orthogonal complement. For $r=2$ the form is $-(\omega_1-\omega_2)^2$, a negative square, in accordance with Proposition~\ref{prop:planarsquare}: the graph $G'$ is then contained in $K_5$ minus an edge, which is planar. A positive direction appears first for $r=3$. There the bracket is the form of Heron's formula, which equals $3\omega_1^2$ for $\omega_1=\omega_2=\omega_3\ne0$. Since $c$ has the sign of $\prod_jd_j$, for such $\beta$ the product $c\cdot\mathcal Q(x(m),u^0)$ is positive whatever the signs of the $m_j$ are, and only the realizability of the node has to be arranged.

\begin{theorem}[$K_{3,3}$ with additional edges in one colour class]\label{thm:rank5}
Let $G$ be the graph $K_{3,3}$ together with two or three edges inside one colour class. For every $\lambda\in(0,\infty)^E$ the graphical zonotope $Z_G(\lambda)$ does not have property \textup{(R)}.
\end{theorem}
\begin{proof}
Let the additional edges lie in $\{a_1,a_2,a_3\}$, and suppose that $Z_G(\lambda)$ has property (R). If $E_A$ consists of all three edges, let $m=(1,1,1)$. Otherwise we may assume $E_A=\{a_1a_2,a_1a_3\}$; then let $k_j=\lambda_{2j}\lambda_{3j}/\Gamma_j>0$ and $m=(1,1,-(k_1+k_2)/k_3)$, so that $y_{23}=-\sum_jm_jk_j=0$. In both cases the hypothesis of Lemma~\ref{lem:cluster} holds. Let $\beta_j=\Gamma_j/(m_j^2\lambda_{1j}\lambda_{2j}\lambda_{3j})>0$, so that $\omega_1=\omega_2=\omega_3=1$, and let $x^0=x(m)$, $u^0=(0,0,0,\beta_1,\beta_2,\beta_3)$.

We construct directions $u$ with $u_v\ne u_{v'}$ for all edges $vv'$ of $G$, the order of each such pair being fixed, which converge to $u^0$, and points $\psi$ such that $x_e=\lambda_e(\psi_v-\psi_{v'})/(u_v-u_{v'})\to x^0_e$. For $\eta\to0$ let
\[
u_{a_i}=\eta v_i,\quad \psi_{a_i}=\eta d_i,\qquad u_{b_j}=\beta_j,\quad\psi_{b_j}=m_j\beta_j .
\]
Then $x_{a_ib_j}=\lambda_{ij}(\eta d_i-m_j\beta_j)/(\eta v_i-\beta_j)\to m_j\lambda_{ij}$, and $x_{a_ia_k}=\mu_{ik}(d_i-d_k)/(v_i-v_k)$ for $a_ia_k\in E_A$. If $E_A=\{a_1a_2,a_1a_3\}$, the points $(v_1,d_1)=(0,0)$, $(v_2,d_2)=(1,y_{12}/\mu_{12})$, $(v_3,d_3)=(2,2y_{13}/\mu_{13})$ give $x_{a_1a_2}=y_{12}$ and $x_{a_1a_3}=y_{13}$. If $E_A$ consists of three edges, we need three points $(v_i,d_i)$ with distinct abscissae such that the slopes of the three lines through them are the numbers $y_{ik}/\mu_{ik}$, or converge to them; these exist by Lemma~\ref{lem:slopes}. The vertices $b_j$ are pairwise non-adjacent, so nothing is required of the differences $\beta_j-\beta_k$.

By Lemma~\ref{lem:cluster}(a), $T(x^0+\zeta\lambda)=c\,\zeta^2+O(\zeta^3)$ with $c$ of the sign of $m_1m_2m_3$, and Proposition~\ref{prop:node}(b) gives $c\cdot\mathcal Q(x^0,u^0)\le0$. But by Lemma~\ref{lem:cluster}(b), $\mathcal Q(x^0,u^0)=3\,\Gamma_1\Gamma_2\Gamma_3\,m_1m_2m_3$, so that $c\cdot\mathcal Q(x^0,u^0)>0$.
\end{proof}

For $E_A$ with three edges the node is positive semidefinite; for two edges one of the three lines through the origin has a negative slope, and the node is indefinite. The same family with a single edge in $E_A$ gives another proof of the second statement of Theorem~\ref{thm:K33all}, whenever the two linear conditions $y_{ik}=0$ have a solution $m$ without zero coordinates.

\begin{corollary}[Rank $5$]\label{cor:rank5}
Let $G$ be a graph with $K_{3,3}\subset G\subset K_6$ and $\lambda\in(0,\infty)^E$. Then $Z_G(\lambda)$ does not have property \textup{(R)}. Together with the statement on $R_{10}$ in Theorem~\ref{thm:K33all}: none of the systems of rank $5$ in Theorem~\ref{thm:finite} has property \textup{(R)} for any positive weights.
\end{corollary}
\begin{proof}
If all edges of $G$ outside $K_{3,3}$ lie in one colour class, this is Theorem~\ref{thm:K33all} (at most one such edge) or Theorem~\ref{thm:rank5}. Otherwise let $a_ia_k$ and $b_jb_l$ be edges of $G$, and let $a$, $b$ be the remaining vertices of the two classes. Contracting the edge $ab$ gives $K_5$ with positive weights, the weights of parallel edges being added, and Corollary~\ref{cor:inducedminor} and Theorem~\ref{thm:K5all} apply.
\end{proof}

\begin{corollary}[Fixed lengths]\label{cor:fixed}
\leavevmode\begin{enumerate}
\item[\textup{(a)}] Let $A$ be a family of non-zero vectors whose matroid is regular, and $t\in(0,\infty)^m$. Then the zonotope $Z(A\cdot t)$ has property \textup{(R)} if and only if the matroid of $A$ is cographic. Thus for such families property \textup{(R)} for one vector of positive lengths implies property \textup{(R)} for all lengths.
\item[\textup{(b)}] Let $G$ be a graph and $\lambda\in(0,\infty)^E$. Then the graphical zonotope $Z_G(\lambda)$ has property \textup{(R)} if and only if $G$ is planar. In particular a graph is planar if and only if the Fourier transform of its graphical zonotope with unit weights has only real zeros along every line.
\item[\textup{(c)}] For a graph $G$ and any positive weights, the Voronoi polytope of the lattice of integer cuts of $G$ has property \textup{(R)} if and only if $G$ is planar.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) A regular matroid has a unique real representation up to linear maps and rescaling of the vectors \cite{Oxl11}, so $A$ is the image of a unimodular system $B$ under a rescaling of the vectors and an injective linear map, so $Z(A\cdot t)$ is a linear image of $Z(B\cdot t')$ with $t'\in(0,\infty)^m$, which by Lemma~\ref{lem:vorzon} is a linear image of $\operatorname{Vor}(\mathbb Z^g,Q_{2t'})$. If the matroid is cographic, Theorem~\ref{thm:schottky} applies; if not, Theorem~\ref{thm:finite}, Theorem~\ref{thm:K5all} and Corollary~\ref{cor:rank5}. (b) and (c) follow, since the matroid of the graphic system of $G$ is cographic if and only if $G$ is planar (Whitney), loops and isolated vertices being irrelevant.
\end{proof}

The proof rests on Tutte's excluded minor theorem for the reduction (Theorem~\ref{thm:finite}), on the second order test of Proposition~\ref{prop:node}, and on the evaluation of the form $\mathcal Q$ at three families of nodes by means of Proposition~\ref{prop:theta} (Lemmas~\ref{lem:star}, \ref{lem:K33} and~\ref{lem:cluster}). It does not use a computer. As an independent check, the ancillary script \texttt{check\_nodes.py} compares formula \eqref{eq:theta}, in exact rational arithmetic at random points, with the definition of $\mathcal Q$ from a tiling for $K_4$, $K_5$, $K_{3,3}$ and $K_{3,3}$ with a triangle, and re-derives the three evaluations by enumerating the subgraphs in $\mathcal W$.

\section{Proof of the main theorems}\label{sec:proof}
We now put the pieces together, following Figure~\ref{fig:road}.

\begin{theorem}[A Fourier-analytic solution of the tropical Schottky problem]\label{conj:schottky}
A tropical principally polarized abelian variety whose Voronoi polytope has property \textup{(R)} is the tropical Jacobian of a metric graph. Equivalently, among all lattices, the Fourier transform of the Voronoi polytope has only real zeros along every line exactly for the lattices of integer flows of metric graphs.
\end{theorem}
\begin{proof}
If the variety is the Jacobian of a metric graph, its Voronoi polytope has property (R) by Theorem~\ref{thm:schottky}. Conversely, suppose that $\operatorname{Vor}(\mathbb Z^g,Q)$ has property (R). By Theorem~\ref{thm:matroidalD}, $Q=Q_\lambda$ for a unimodular system $(a_e)$ without zero vectors and some $\lambda\in(0,\infty)^E$. If the matroid of $(a_e)$ were not cographic, Theorem~\ref{thm:finite} would give positive weights for which the graphic system of $K_5$, or the graphic system of a graph $G$ with $K_{3,3}\subset G\subset K_6$, or the system $R_{10}$, has property (R). The first is excluded by Theorem~\ref{thm:K5all}, the others by Corollary~\ref{cor:rank5}. So the matroid is cographic, and a cographic unimodular system is, up to a change of basis of the lattice and signs, the system of the coordinate functionals on the flows of a graph $\Gamma$; then $Q_\lambda$ is the length form of the metric graph $(\Gamma,\ell)$ with $\ell=\lambda$, i.e.\ the variety is the Jacobian of $(\Gamma,\ell)$.
\end{proof}
Theorem~\ref{thm:intro} is Theorem~\ref{conj:schottky}, and Theorem~\ref{thm:intrograph} is Corollary~\ref{cor:fixed}(a),(b).

\begin{remark}[Where the non-real zeros are]\label{rem:where}
The proof is indirect, but it locates the failure more precisely than its form suggests. What Proposition~\ref{prop:node} produces is a zero $\varphi=\theta+i\sigma u$, $\theta\in\R^n$, $\sigma>0$, of $E_u$, whose imaginary part is a multiple of the direction $u$ itself. If the heights $t_l\ip{a_l}u$ satisfy no integer relations other than those of the lengths, i.e.\ $K((t_l\ip{a_l}u)_l)=K_t$, which holds for all $u$ outside countably many hyperplanes, then $\tau(\theta)\in V_{K_t}$, and the implication (i)$\Rightarrow$(ii) of Theorem~\ref{thm:relations}, read backwards, shows that $F_{Z,u}$ itself has non-real zeros, in this direction $u$. The zero of $E_u$ persists under small changes of $u$, but on the exceptional hyperplanes the orbit closure is smaller, and the real parts of the non-real zeros of $F_{Z,u}$ may escape to infinity as $u$ tends to such a hyperplane; so we make no claim there. So for $K_5$ with any positive weights, every direction $u$ of the form used in Step~1 of the proof of Theorem~\ref{thm:K5all}, with $\eta,\eta'$ sufficiently small and $K((t_l\ip{a_l}u)_l)=K_t$, is a direction in which property (R) fails; similarly for $K_{3,3}$ and rank $5$, and, through the limits in Proposition~\ref{prop:faces} and Theorem~\ref{thm:projection}, for every non-Jacobian. What is not explicit is how small the parameters have to be, and where the non-real zeros are: they come from the approximation of $\tau(\theta)$ by the orbit $z\beta$ modulo $2\pi$ (Kronecker's theorem), so their real parts may be large. Appendix~\ref{sec:eff} makes this explicit: the zero can be moved onto a line through the origin by a periodicity argument, and a finite certificate determines a direction and a disc containing a non-real zero.
\end{remark}

\partheading{Part C. Beyond the main theorems}
\section{Planar nodes and the sign test}\label{sec:signtest}
The proofs of the main theorems use the second order test of Proposition~\ref{prop:node} only at three explicit families of nodes. This section, which is not used in those proofs, describes the test at all nodes. For planar graphs the second order term is minus a square at every node (Proposition~\ref{prop:planarsquare}). A local identity shows how the square can break (Proposition~\ref{prop:forest}). For fixed weights the sign of the test at the realizable nodes characterizes planarity (Theorem~\ref{thm:signtest}). We use the notation $c_\lambda(x)$ and the $\lambda$-realizable pairs of Section~\ref{sec:K5}.

\begin{proposition}[Planar nodes]\label{prop:planarsquare}
Let $G$ be a connected planar graph, possibly with multiple edges, $\lambda\in(0,\infty)^E$, and $x\in\R^E$ a node; zero conductances are allowed. Then there is a linear form $\ell_x$ on $\R^V$ such that
\[
\mathcal Q(x,u)=-c_\lambda(x)\,\ell_x(u)^2\qquad\text{for all }u\in\R^V .
\]
In particular $c_\lambda(x)\,\mathcal Q(x,u)\le0$ for all nodes $x$, all $\lambda$ and all $u$, and the quadratic form $\mathcal Q(x,\cdot)$ has rank at most one.
\end{proposition}
\begin{proof}
\emph{Bridges.} Let $e=ij$ be a bridge, separating $G$ into $G_1\ni i$ and $G_2\ni j$. Every spanning tree and every $W\in\mathcal W$ contains $e$, and the core of $W$ lies in $G_1$ or in $G_2$. So $T=x_eT_1T_2$, and the theta sum $\Theta=-\sum_{W\in\mathcal W}x^W(u_{p_W}-u_{q_W})^2$, which equals $\mathcal Q$ at nodes, is $\Theta=x_e(\Theta_1T_2+T_1\Theta_2)$, with the obvious notation. If $x_e\ne0$, the coranks of the reduced Laplacians of $G_1$ and $G_2$ add up to two. If they are $1$ and $1$, then $T_1=T_2=0$ and $\Theta=0$. If they are $2$ and $0$, then $x|_{G_1}$ is a node, $c_\lambda(x)=x_eT_2\,c_\lambda(x|_{G_1})$ and $\mathcal Q(x,u)=x_eT_2\,\mathcal Q_1(x|_{G_1},u|_{G_1})$. If $x_e=0$, then $\Theta=0$. By induction on the number of edges we may therefore assume that $G$ has no bridges.

\emph{The dual graph.} Let $H$ be the dual graph of a plane embedding of $G$, and $h=|V(H)|-1$. Since $G$ is connected, without loops and without bridges, $H$ is connected, without bridges and without loops. The cut space of $G$ is the cycle space $\mathcal Z(H)\subset\R^E$. With suitable orientations, $u\mapsto f(u)$, $f(u)_e=u_i-u_j$ for $e=ij$, identifies $\R^V/\R\mathbf 1$ with $\mathcal Z(H)$. Under this identification $e_i-e_j$ becomes the coordinate $a_e\in\mathcal Z(H)^*$ of Section~\ref{sec:flow}. So $Z_G(t)$ is the flow zonotope $Z^*_H(t)$, and $u$ corresponds to the circulation $f=f(u)$. Let $C$ be the incidence matrix of $H$ without the row of $v_0$, so that $L_y=C\operatorname{diag}(y)C^{\mathsf T}$, and for small $r\in\C$ put
\[
K(r,x)=\begin{pmatrix}\Delta_r(x)&C^{\mathsf T}\\ C&-ir\Lambda_f\end{pmatrix},\qquad \Delta_r(x)=\operatorname{diag}\Bigl(\frac{\tan(rf_ex_e)}{rf_e}\Bigr)_e ,
\]
where the entry is read as $x_e$ if $f_e=0$.

\emph{The expansion.} We claim that
\begin{equation}\label{eq:Kexp}
(-1)^h\prod_e\cos(rf_ex_e)\,\det K(r,x)=T(x)+r^2\mathcal Q(x,u)+O(r^4).
\end{equation}
Let first $x_e\ne0$ and $f_e\ne0$ for all $e$. Eliminating the upper left block gives $\det K=\det\Delta_r\cdot(-1)^h\det(L_y+ir\Lambda_f)$ with $y_e=rf_e\cot(rf_ex_e)$. Theorem~\ref{thm:flow} at $z=1$, with the lengths $t_e=rx_e$ (by analytic continuation from positive lengths) and $\det(L_{y/r}+i\Lambda_f)=r^{-h}\det(L_y+ir\Lambda_f)$, shows that $r^{|E|-h}\prod_ex_e\operatorname{sinc}(rf_ex_e)\det(L_y+ir\Lambda_f)$ is the function $\Phi(rx,f)$ of the proof of Proposition~\ref{prop:node}. Since $|E|-h=n$ and $\prod_e\cos(rf_ex_e)\det\Delta_r=\prod_ex_e\operatorname{sinc}(rf_ex_e)$, the left side of \eqref{eq:Kexp} is $r^{-n}\Phi(rx,f)=T(x)+r^2\mathcal Q(x,u)+O(r^4)$. Both sides are analytic in $x$ near $\R^E$ and continuous in $f$, which gives \eqref{eq:Kexp} in general.

\emph{The kernel.} $K(0,x)=\bigl(\begin{smallmatrix}\operatorname{diag}(x)&C^{\mathsf T}\\C&0\end{smallmatrix}\bigr)$ is real symmetric. Its kernel consists of the $(v,q)$ with $Cv=0$ and $x_ev_e=-(C^{\mathsf T}q)_e$. The first condition says $v=f(\varphi)$ for a potential $\varphi$ on $V$. The second then says that the currents $x_e(\varphi_i-\varphi_j)$ form a circulation of $G$, i.e.\ that $\varphi$ lies in the kernel of the Laplacian of $G$ with the conductances $x$. If $v=0$, then $C^{\mathsf T}q=0$, hence $q=0$. So the kernel $N$ has dimension two at a node. Let $(v_1,q_1)$, $(v_2,q_2)$ be a real basis. Eliminating a complement of $N$, $\det K(r,x+\zeta\lambda)=\kappa(r,\zeta)\det R(r,\zeta)$ with $\kappa(0,0)\ne0$ and a $2\times2$ matrix
\[
R(r,\zeta)=\zeta\mathcal D+r\mathcal M+O(|r|^2+|\zeta|^2),\qquad \mathcal D_{ab}=v_a^{\mathsf T}\operatorname{diag}(\lambda)v_b,\quad \mathcal M_{ab}=-i\,q_a^{\mathsf T}\Lambda_fq_b ;
\]
these are the restrictions to $N$ of $\partial_\zeta K$ and $\partial_rK$ at $0$, the tangent having no term of first order. $\mathcal D$ is positive definite because $v_1,v_2$ are independent, and $\mathcal M$ is antisymmetric with $\det\mathcal M=-(q_1^{\mathsf T}\Lambda_fq_2)^2$. In $\det R$ the coefficient of $\zeta^2$ is $\det\mathcal D$ and the coefficient of $r^2$ at $\zeta=0$ is $\det\mathcal M$. Comparing with \eqref{eq:Kexp} at $x+\zeta\lambda$, where $T(x)=0$, gives $c_\lambda(x)=(-1)^h\kappa(0,0)\det\mathcal D$ and $\mathcal Q(x,u)=(-1)^h\kappa(0,0)\det\mathcal M$. Hence
\[
\frac{\mathcal Q(x,u)}{c_\lambda(x)}=-\frac{\bigl(q_1^{\mathsf T}\Lambda_{f(u)}q_2\bigr)^2}{\det\mathcal D},
\]
and $q_1^{\mathsf T}\Lambda_{f(u)}q_2$ is linear in $u$, because $q_1,q_2$ depend on $x$ only.
\end{proof}

In terms of the plane, $q_a$ is the stream function, a potential on the faces, of the current $x_e(\varphi_i-\varphi_j)$ belonging to the kernel vector $\varphi_a$. So $\ell_x(u)$ is the antisymmetric pairing of the two stream functions, weighted with the flow $f(u)$ across the dual edges. The proposition does not use excluded minors.

The planar identity gives more than a sign. On a two-dimensional kernel the antisymmetric form has a single independent entry, and its square accounts for the whole second order test. The following identity shows how this constraint can fail. It holds at every node of every graph, before any specific node is constructed.

\begin{proposition}[Two adjacent trivalent vertices]\label{prop:forest}
Let $p,q$ be adjacent vertices of degree three of $G$. Suppose that the other neighbours $a,b$ of $p$ and $c,d$ of $q$ are four distinct vertices, and that $G_0=G-\{p,q\}$ is connected. Let $s,\alpha,\alpha',\gamma,\gamma'$ be the conductances of $pq,pa,pb,qc,qd$, and $J=\alpha\alpha'\gamma\gamma'$. Let $\mathcal F_+$ \textup{(}resp.\ $\mathcal F_-$\textup{)} be the sum of $x^F$ over the spanning forests $F$ of $G_0$ with two trees, one of which contains $a$ and $c$ \textup{(}resp.\ $a$ and $d$\textup{)} and the other $b$ and $d$ \textup{(}resp.\ $b$ and $c$\textup{)}. At a node $x$ write $\mathcal Q(x,h\,e_p+k\,e_q)=B_{11}h^2+2B_{12}hk+B_{22}k^2$. Then
\[
\det\begin{pmatrix}B_{11}&B_{12}\\B_{12}&B_{22}\end{pmatrix}=-4\,s^2J^2\,\mathcal F_+\mathcal F_- .
\]
If $sJ\ne0$ and $\mathcal F_+\mathcal F_->0$, this form is indefinite, and for either sign of $c_\lambda(x)$ some $u=h\,e_p+k\,e_q$ gives $c_\lambda(x)\,\mathcal Q(x,u)>0$. For positive conductances on $G_0$, $\mathcal F_+\mathcal F_->0$ means that $G_0$ contains disjoint paths from $a$ to $c$ and from $b$ to $d$, and also disjoint paths from $a$ to $d$ and from $b$ to $c$.
\end{proposition}
\begin{proof}
By \eqref{eq:thetanode}, $B_{11}=-\sum x^W$ over the $W$ with the branch vertex $p$. As in the proof of Lemma~\ref{lem:K33}(b), these are the spanning trees of $G-p$ completed by the three edges at $p$, so $B_{11}=-s\alpha\alpha'\,T_{G-p}$; likewise $B_{22}=-s\gamma\gamma'\,T_{G-q}$. If $p$ and $q$ are both branch vertices, $W$ contains the five edges at $p$ and $q$, and the rest of $W$ is a spanning forest of $G_0$ of one of the two kinds. Both kinds complete the same three-path core and enter with the same sign, so $B_{12}=sJ(\mathcal F_++\mathcal F_-)$. We claim that
\begin{equation}\label{eq:forestT}
T_{G-p}\,T_{G-q}=T_{G_0}\,T_{G\setminus pq}+J\,(\mathcal F_+-\mathcal F_-)^2 ,
\end{equation}
where $G\setminus pq$ is $G$ without the edge $pq$. Both sides are polynomials, so we may assume all conductances positive. Let $L$ be the reduced Laplacian of $G_0$, $v=e_a-e_b$, $w=e_c-e_d$, $r_v=v^{\mathsf T}L^{-1}v$, $r_w=w^{\mathsf T}L^{-1}w$ and $R=v^{\mathsf T}L^{-1}w$. By the all minors matrix-tree theorem \cite{Cha82}, $T_{G_0}R=v^{\mathsf T}\operatorname{adj}(L)\,w=\mathcal F_+-\mathcal F_-$: a two-tree forest separating $\{a,c\}$ from $\{b,d\}$ contributes $+1$, one separating $\{a,d\}$ from $\{b,c\}$ contributes $-1$, wherever the grounded vertex lies. Eliminating $p$, a vertex of degree two in $G-q$, gives the edge $ab$ with the conductance $g=\alpha\alpha'/(\alpha+\alpha')$. So $T_{G-q}=(\alpha+\alpha')\det(L+g\,vv^{\mathsf T})=(\alpha+\alpha')T_{G_0}(1+g\,r_v)$, and likewise $T_{G-p}=(\gamma+\gamma')T_{G_0}(1+j\,r_w)$ with $j=\gamma\gamma'/(\gamma+\gamma')$. Eliminating both vertices from $G\setminus pq$,
\[
T_{G\setminus pq}=(\alpha+\alpha')(\gamma+\gamma')\det(L+g\,vv^{\mathsf T}+j\,ww^{\mathsf T})=(\alpha+\alpha')(\gamma+\gamma')\,T_{G_0}\bigl[(1+g\,r_v)(1+j\,r_w)-gj\,R^2\bigr].
\]
Since $(\alpha+\alpha')(\gamma+\gamma')gj=J$, this gives \eqref{eq:forestT}. At a node $T_G=\partial_sT_G=0$, and $T_G$ is affine in $s$, so $T_{G\setminus pq}=0$. Hence $\det B=s^2J\,T_{G-p}T_{G-q}-s^2J^2(\mathcal F_++\mathcal F_-)^2=s^2J^2\bigl[(\mathcal F_+-\mathcal F_-)^2-(\mathcal F_++\mathcal F_-)^2\bigr]$. The statement on paths holds because a forest of the first kind exists if and only if there are disjoint $a$--$c$ and $b$--$d$ paths.
\end{proof}

In the electrical response the two pairings have opposite signs, $T_{G_0}R=\mathcal F_+-\mathcal F_-$. In the second order term they have the same sign. This is the whole mechanism of Proposition~\ref{prop:forest}. For a planar graph Proposition~\ref{prop:planarsquare} gives $\det B=0$, so $sJ\,\mathcal F_+\mathcal F_-=0$ at every node. For the nodes of Lemma~\ref{lem:K33}, with $p=a_1$ and $q=b_1$, the graph $G_0$ is $K_{2,2}$, and $\mathcal F_\pm$ are the two perfect matchings of the inner edges. At $s=0$ the inner matrix has rank one, so both products equal $\mu_2\mu_3\nu_2\nu_3\ne0$, and $\mathcal F_+\mathcal F_->0$ for small $s$. This is the sign found in Lemma~\ref{lem:K33}(b), where the diagonal entries are $O(s^2)$. The identity explains the sign once such a node is available. For prescribed weights one must also produce the node as a limit of slopes in a compatible direction, and the constructions of Sections~\ref{sec:K5} and~\ref{sec:K33} together with Lemma~\ref{lem:lift} below address that issue. Vertices of higher degree are not covered by Proposition~\ref{prop:forest}. For three terminals shared by several stars the analogous local formula is Lemma~\ref{lem:cluster}(c).

\subsection*{The sign test at all realizable nodes}
Fix $\lambda\in(0,\infty)^E$, and recall the $\lambda$-realizable pairs of Section~\ref{sec:K5}: for such a pair $(x,u^0)$ with a node $x$, property \textup{(R)} of $Z_G(\lambda)$ implies $c_\lambda(x)\,\mathcal Q(x,u^0)\le0$. The proofs of Theorems~\ref{thm:K5all}, \ref{thm:K33all} and~\ref{thm:rank5} construct such pairs with $c_\lambda(x)\mathcal Q(x,u^0)>0$. The next two lemmas transport them to every non-planar graph, with the given weights.

\begin{lemma}[Lifting]\label{lem:lift}
Let $G$ be connected, $\lambda\in(0,\infty)^E$, and $V=B_1\sqcup\dots\sqcup B_k$ a partition into sets which induce connected subgraphs. Let $H$ be the quotient graph, with one edge $ij$ if $G$ has edges between $B_i$ and $B_j$, and the weights $\Lambda_{ij}=\sum\lambda_e$ over these edges. Let $y(a)$, $a\in U\subset\R^p$ open, be a smooth family of conductances on $H$, let $\bar u\in\R^{V(H)}$ and $a_0\in U$, and suppose:
\begin{enumerate}
\item[\textup{(i)}] $(y(a),\bar u)$ is $\Lambda$-realizable for every $a\in U$;
\item[\textup{(ii)}] $y(a_0)$ is a node of $H$, and $c_\Lambda(y(a_0))\,\mathcal Q_H(y(a_0),\bar u)>0$;
\item[\textup{(iii)}] the derivatives at $a_0$ of the quadratic form $\varphi\mapsto\varphi^{\mathsf T}L_H(y(a))\varphi$, restricted to the two-dimensional kernel $N$ of the reduced Laplacian $L_H(y(a_0))$, span the space of quadratic forms on $N$.
\end{enumerate}
Then there is a $\lambda$-realizable pair $(x,u^0)$ for $G$ with a node $x$ and $c_\lambda(x)\,\mathcal Q_G(x,u^0)>0$; here $u^0$ takes the value $\bar u_i$ on $B_i$.
\end{lemma}
\begin{proof}
For $M>0$ and $a\in U$ let $X=X(M,a)$ be the conductances $X_e=M\lambda_e$ for the edges inside the $B_i$, and $X_e=(\lambda_e/\Lambda_{ij})\,y_{ij}(a)$ for the edges between $B_i$ and $B_j$.

\emph{Realizability.} Let $(u_i,\psi_i)$ be points for $H$ which realize $y(a)$ approximately. Give the vertex $v\in B_i$ the point $(u_i+\delta\xi_v,\ \psi_i+M\delta\xi_v)$ with pairwise distinct $\xi_v$. The slopes inside $B_i$ are then exactly $M$. For $\delta\to0$ the slope of an edge between $B_i$ and $B_j$ tends to that of the quotient edge, so its conductance tends to $(\lambda_e/\Lambda_{ij})y_{ij}$. Choosing $\delta$ small at each step of the approximation for $H$, $(X(M,a),u^0)$ is $\lambda$-realizable for all $M$ and $a\in U$.

\emph{Node at finite $M$.} Write the potentials as values at representatives and differences inside the parts. The block of the differences is $M\mathcal D+O(1)$ with $\mathcal D$ positive definite, and eliminating it leaves $L_H(y(a))+O(M^{-1})$, which extends smoothly to $M^{-1}=0$. Eliminating further a complement of $N$, the condition that $X(M,a)$ is a node becomes the vanishing of a symmetric $2\times2$ matrix, three equations, whose derivatives in $a$ at $(a_0,M^{-1}=0)$ are onto by (iii). By the implicit function theorem there is $a(M)=a_0+O(M^{-1})$ such that $X(M,a(M))$ is a node for all large $M$. Its non-zero eigenvalues have the same signs as those of $L_H(y(a_0))$, together with positive ones from the internal block, so $c_\lambda(X(M,a(M)))$ has the sign of $c_\Lambda(y(a_0))$.

\emph{The second order term.} Let $d=|V(G)|-|V(H)|$ and $\mathcal K=\prod_iT_{G[B_i]}(\lambda)>0$. We claim that
\[
M^{-d}\,\mathcal Q_G\bigl(X(M,a(M)),u^0\bigr)\to\mathcal K\,\mathcal Q_H\bigl(y(a_0),\bar u\bigr)\qquad(M\to\infty).
\]
By \eqref{eq:thetanode}, $\mathcal Q_G=-\sum_Wx^W(u^0_{p_W}-u^0_{q_W})^2$, and a non-zero term has $p_W$, $q_W$ in different parts. Every cycle of $W$ passes through $p_W$ and $q_W$, so the edges of $W$ inside a part form a forest, at most $d$ edges in all. The terms of order $M^d$ are those with a spanning tree in every part. Contracting these trees gives a subgraph of the quotient multigraph (parallel edges kept) whose core is a theta graph between two different parts; the branch vertices may move inside a tree, where $u^0$ is constant. Conversely every such subgraph of the multigraph, with arbitrary spanning trees in the parts, arises. Summing over the trees gives $\mathcal K$ times the second order term of the multigraph with the conductances $(\lambda_e/\Lambda_{ij})y_{ij}$. For positive lengths, parallel segments add up to one segment, so the multigraph and $H$ have the same zonotope, and by polynomiality the same polynomials $T$ and $\mathcal Q$ in all real conductances, the parallel ones being added. This proves the claim, and with (ii) and the signs above, $c_\lambda\mathcal Q_G>0$ at $X(M,a(M))$ for one large $M$. Fix this $M$ and use the realization above.
\end{proof}

\begin{lemma}[Transversal families]\label{lem:transversal}
Let $K$ be $K_5$, or $K_{3,3}$ with at most one additional edge, or $K_{3,3}$ with two or three additional edges in one colour class, and let $\Lambda$ be arbitrary positive weights on $K$. Then there is a family $y(a)$ with \textup{(i)--(iii)} of Lemma~\ref{lem:lift} for $H=K$.
\end{lemma}
\begin{proof}
\emph{$K_5$.} Fix $\kappa$ as in the proof of Theorem~\ref{thm:K5all} with $\mathcal Q(x^0,e_1)<0$, and let $a$ be the three conductances of the triangle $234$, the others being those of $x^0$. By Step~1 of that proof, any three conductances of this triangle are realizable, with the limit direction $e_1$. Condition (ii) holds at $a_0=(x^0_{23},x^0_{24},x^0_{34})$, since $c<0$ by Lemma~\ref{lem:star}(a) and $\mathcal Q(x^0,e_1)<0$ by Step~3. Grounding the vertex $1$, the kernel is $\{z:\ a\cdot z=t\cdot z=0\}$ by Lemma~\ref{lem:star}(a). The differences $X=z_2-z_4$, $Y=z_3-z_4$ are coordinates on it: if $z_2=z_3=z_4$, then $t\cdot z=t_5(z_5-z_2)$ forces $z_5=z_2$, and $a\cdot z=0$ forces $z=0$. The three edges contribute $X^2$, $Y^2$, $(X-Y)^2$, which span the quadratic forms in $(X,Y)$.

\emph{$K_{3,3}$ and one more edge.} Let $a$ be the four conductances $x_{a_ib_j}$, $i,j\in\{2,3\}$, at the node $x(s,\xi)$ of Lemma~\ref{lem:K33} with small $s>0$. The construction in the proof of Theorem~\ref{thm:K33all} realizes them in a dense set, and as limits for all values, with the limit direction $\mathbf 1_{\{a_1,b_1\}}$. An additional edge, say $a_2a_3$, is given the conductance $0$, as there. Condition (ii) holds by Lemma~\ref{lem:K33}. After eliminating $a_1$ and $b_1$ the Laplacian is $ww^{\mathsf T}$, so the kernel is $w^\perp$ modulo the constants. If the forms of two adjacent edges $a_ib_j$, $a_ib_{j'}$ were proportional on the kernel, a non-trivial combination of $e_{a_i}-e_{b_j}$ and $e_{a_i}-e_{b_{j'}}$, with support of at most three points, would be a multiple of $w$, whose four components do not vanish. If both pairs of opposite edges gave proportional forms, $w$ would lie in the span of the incidence vectors of both perfect matchings, so $w_{a_2}=w_{a_3}=-w_{b_2}=-w_{b_3}$, contrary to $w_{a_2}w_{a_3}=p<0$. So at least three of the four forms are pairwise non-proportional squares of linear forms, and they span the quadratic forms on the two-dimensional kernel.

\emph{Two or three edges in one colour class.} In the notation of Lemma~\ref{lem:cluster} and Theorem~\ref{thm:rank5}, eliminating the $b_j$ leaves the triangle on $a_1,a_2,a_3$ with the conductances $g_{ik}=y_{ik}+\sum_jm_j\lambda_{ij}\lambda_{kj}/\Gamma_j$, and the node condition is $g_{12}=g_{13}=g_{23}=0$. The kernel is the space of potentials on $a_1,a_2,a_3$ modulo constants, and the three edges of the triangle contribute independent forms, as for $K_5$. With three additional edges let $a$ be the three conductances $y_{ik}$, realizable by Step~1 of the proof of Theorem~\ref{thm:K5all}. With two, say $a_1a_2$ and $a_1a_3$, let $a=(y_{12},y_{13},m_3)$. The heights $\beta_j$ stay fixed and $\psi_{b_j}=m_j\beta_j$, so $m_3$ can be varied freely, and $\partial g_{23}/\partial m_3=\lambda_{23}\lambda_{33}/\Gamma_3>0$. In both cases (i)--(iii) hold at the node of Theorem~\ref{thm:rank5}.
\end{proof}

\begin{theorem}[The sign test characterizes planarity]\label{thm:signtest}
Let $G$ be a connected graph and $\lambda\in(0,\infty)^E$. Then $G$ is planar if and only if $c_\lambda(x)\,\mathcal Q(x,u^0)\le0$ for every $\lambda$-realizable pair $(x,u^0)$ with a node $x$. For planar $G$ the inequality holds at all nodes and for all $u$.
\end{theorem}
\begin{proof}
For planar $G$ this is Proposition~\ref{prop:planarsquare}. Let $G$ be non-planar. By Wagner's theorem \cite{Wag37} $G$ has a minor $K_5$ or $K_{3,3}$, i.e.\ disjoint connected sets of vertices, one for each vertex of $K_5$ or $K_{3,3}$, with an edge of $G$ between any two sets which correspond to adjacent vertices. Adding the remaining vertices one by one to adjacent sets gives a partition of $V$ into connected sets, whose quotient is $K_5$, or a graph between $K_{3,3}$ and $K_6$. If the latter has additional edges in both colour classes, merging the parts of two adjacent vertices outside these edges gives the quotient $K_5$, as in the proof of Corollary~\ref{cor:rank5}. In all cases Lemma~\ref{lem:transversal} gives a family for the quotient with its weights $\Lambda$, and Lemma~\ref{lem:lift} gives the required pair for $G$.
\end{proof}

On the planar side the dual determinant makes $c_\lambda(x)\mathcal Q(x,u)$ minus a square at every node (Proposition~\ref{prop:planarsquare}). On the non-planar side the proof constructs, in the local models of Sections~\ref{sec:K5} and~\ref{sec:K33}, a node with positive product which is realizable for the prescribed weights, and Lemma~\ref{lem:lift} transports it to the original graph. By Proposition~\ref{prop:node}(b), Theorem~\ref{thm:signtest} thus shows directly that $Z_G(\lambda)$ does not have property (R) if $G$ is not planar, for every $\lambda$, with Wagner's theorem in place of the reduction of Theorem~\ref{thm:finite}; the converse is Corollary~\ref{cor:flowD}.

\section{Consequences: permutohedra, a single line, and connectivity}\label{sec:cons}

\subsection{Permutohedra}
For $n\ge2$ the graphical zonotope $Z_{K_n}(\mathbf 1)=\sum_{i<j}[-(e_i-e_j),e_i-e_j]$ of the complete graph with unit weights is, up to a translation and the factor $2$, the permutohedron $\Pi_n=\operatorname{conv}\{(\sigma(1),\dots,\sigma(n)):\sigma\in S_n\}$; with arbitrary positive weights one obtains the weighted permutohedra.

\begin{corollary}[Permutohedra]\label{cor:permcore}
The permutohedron $\Pi_n$ has property \textup{(R)} if and only if $n\le4$. More generally, a weighted permutohedron of order $n$ with positive weights has property \textup{(R)} if and only if $n\le4$.
\end{corollary}
\begin{proof}
$K_n$ is planar if and only if $n\le4$; apply Corollary~\ref{cor:fixed}(b).
\end{proof}

\noindent For $\Pi_5$ the failure is not confined to special directions: the Fourier transform has non-real zeros along every line outside countably many hyperplanes of directions (Theorem~\ref{thm:K5unit}).

\subsection{The apex direction}
In a coordinate direction $u=e_v$ the Fourier transform of a graphical zonotope has an explicit closed form, and for cones a single such line detects planarity.

Let $H$ be a finite graph on the vertex set $\{1,\dots,n\}$, possibly with parallel edges, with edge weights $\lambda_e>0$, and let $G$ be the \emph{cone} over $H$: a new vertex $v$ joined to every $j$ by a spoke of weight $a_j>0$. For a set $C$ of vertices of $H$ put $a(C)=\sum_{j\in C}a_j$. We measure volumes in the hyperplane $W=\{x\in\R^{V(G)}:\sum_ix_i=0\}$, which contains $Z_G(\lambda)$, with the Lebesgue measure normalized so that the lattice $\mathbb Z^{V(G)}\cap W$ has covolume $1$, and write
\[
I_G(z)=\int_{Z_G(\lambda)}e^{izx_v}\,dx ,
\]
so that $F_{Z_G(\lambda),e_v}=I_G/I_G(0)$.

\begin{lemma}[A segment of height zero]\label{lem:heightzero}
Let $K\subset W$ be a convex body, $a\in W$ a primitive lattice vector, $t>0$, and $\pi:W\to W/\R a$ the projection, where $W/\R a$ carries the measure for which the image lattice has covolume $1$. If $f$ is a bounded measurable function on $W$ which is constant along $a$, then
\[
\int_{K+t[-a,a]}f\,dx=\int_Kf\,dx+2t\int_{\pi K}f\,dy .
\]
\end{lemma}
\begin{proof}
With the normalizations chosen, $dx$ is the product of $dy$ on $W/\R a$ and the length element along the fibres measured in units of $a$. Every fibre of $K$ over $y\in\pi K$ is an interval, and the fibre of $K+t[-a,a]$ over $y$ is that interval prolonged by $t$ at both ends; over $y\notin\pi K$ both fibres are empty. Since $f$ is constant on the fibres, the claim follows by integrating over the fibres.
\end{proof}

\begin{proposition}[Forest formula]\label{prop:forestcore}
\[
I_G(z)=\Bigl(\frac2z\Bigr)^nh_G(z),\qquad h_G(z)=\sum_F\ \prod_{e\in F}\lambda_e\cdot z^{|F|}\prod_C\sin\bigl(a(C)z\bigr),
\]
where $F$ runs through the forests of $H$ \textup{(}sets of edges without cycles, including the empty set\textup{)} and $C$ through the connected components of $(V(H),F)$.
\end{proposition}
\begin{proof}
By induction on the number of edges of $H$. If $H$ has no edges, $G$ is a star, the vectors $e_j-e_v$ form a basis of the lattice $\mathbb Z^{V(G)}\cap W$, and in the coordinates $x=\sum_ja_jt_j(e_j-e_v)$, $t\in[-1,1]^n$, we have $dx=\prod_ja_j\,dt_j$ and $x_v=-\sum_ja_jt_j$; hence $I_G(z)=\prod_j2\sin(a_jz)/z$, which is the claim. Let $e=pq$ be an edge of $H$ and $a=e_p-e_q$, a primitive lattice vector with $\ip{a}{e_v}=0$. Then $Z_G(\lambda)=Z_{G\setminus e}(\lambda)+\lambda_e[-a,a]$, and Lemma~\ref{lem:heightzero} with $f(x)=e^{izx_v}$ gives
\[
I_G=I_{G\setminus e}+2\lambda_e\int_{\pi Z_{G\setminus e}(\lambda)}e^{izy_v}\,dy .
\]
The map which adds the coordinates $p$ and $q$ identifies $W/\R a$ with the hyperplane of $\R^{V(G/e)}$, and the lattices, and maps $\pi Z_{G\setminus e}(\lambda)$ onto the graphical zonotope of $G/e$, in which the two spokes at $p$ and $q$ become parallel and are merged into one spoke of weight $a_p+a_q$, an edge parallel to $e$ becomes a loop and gives the zero vector, and the coordinate $x_v$ is preserved. So the last integral is $I_{G/e}$, where $G/e$ is the cone over $H/e$. By induction, since $H/e$ has $n-1$ vertices,
\[
I_G=\Bigl(\frac2z\Bigr)^n\bigl(h_{G\setminus e}+\lambda_ez\,h_{G/e}\bigr).
\]
The forests of $H$ not containing $e$ are the forests of $H\setminus e$, with the same components; and $F\mapsto F\setminus e$ is a bijection from the forests of $H$ containing $e$ onto the forests of $H/e$ \textup{(}loops never occur in forests\textup{)}, under which the components correspond and $a(C)$ is preserved. Hence $h_{G\setminus e}+\lambda_ez\,h_{G/e}=h_G$.
\end{proof}

\begin{lemma}[Minors in a fixed direction]\label{lem:dirminor}
Let $G$ be a graph, $u\in\R^{V(G)}$, and suppose that $F_{Z_G(\lambda),u}$ has only real zeros for all $\lambda\in(0,\infty)^{E(G)}$. Let $e=pq$ be an edge.
\begin{enumerate}
\item[\textup{(a)}] $F_{Z_{G\setminus e}(\lambda),u}$ has only real zeros for all weights $\lambda$.
\item[\textup{(b)}] If $u_p=u_q$, and $u'$ is the function induced by $u$ on the vertices of $G/e$, then $F_{Z_{G/e}(\lambda),u'}$ has only real zeros for all weights $\lambda$.
\end{enumerate}
Consequently, if $U$ assigns to every graph a set of directions $U(G)\subset\R^{V(G)}$ such that $U(G\setminus e)\subset U(G)$ and every $u'\in U(G/e)$ is induced by some $u\in U(G)$ with $u_p=u_q$, then the class of graphs $G$ for which $Z_G(\lambda)$ has property \textup{(R)} in all directions $u\in U(G)$, for all weights, is closed under taking minors.
\end{lemma}
\begin{proof}
(a) This is the last statement of Proposition~\ref{prop:closure}, applied in the direction $u$ with $\lambda_e\to0$. (b) Let $a=e_p-e_q$, so that $\ip ua=0$, and $K=Z_{G\setminus e}(\lambda)$. The image of the uniform measure on $K+t[-a,a]$ under the projection $\pi$ along $a$ has a density proportional to the length of the fibres, which lies between $2t|a|$ and $2t|a|+\operatorname{diam}K$; as $t\to\infty$ it converges to the uniform measure on $\pi(K)$, which is $Z_{G/e}(\lambda)$ up to a linear map. Since $\ip ua=0$, the marginal along $u$ factors through $\pi$, and $F_{K+t[-a,a],u}\to F_{Z_{G/e}(\lambda),u'}$ locally uniformly. Again Hurwitz's theorem applies. The last statement follows, since isolated vertices do not change $Z_G$.
\end{proof}

The zeros of the function $h_G$ of Proposition~\ref{prop:forestcore} can be located by hand when $H$ has light edges. Let $L$ be the Laplacian of $H$, and give the spokes the weight $1$ and the edges of $H$ the weights $\mu\lambda_e$, $\mu>0$. Since $\sin(b(k\pi+\epsilon))=(-1)^{kb}\sin b\epsilon$ for integers $b$,
\begin{equation}\label{eq:Seq}
h_G(k\pi+\epsilon)=(-1)^{kn}\,S\bigl(\epsilon,\mu(k\pi+\epsilon)\bigr),\qquad
S(\epsilon,q)=\sum_F\prod_{e\in F}\lambda_e\cdot q^{|F|}\prod_C\sin(|C|\epsilon).
\end{equation}
A forest with $|F|$ edges has $n-|F|$ components, and the sine is odd, so only the degrees $n,n+2,\dots$ occur in the expansion of $S$ at the origin: $S=S_n+S_{n+2}+O\bigl((|\epsilon|+|q|)^{n+4}\bigr)$. By the matrix-tree theorem for rooted forests $S_n(\epsilon,q)=\det(\epsilon+qL)$, so its zeros in $\epsilon$ for $q=1$ are the negatives of the eigenvalues of $L$ (in the cases below this is also checked directly).

\begin{proposition}[Splitting of a multiple zero]\label{prop:splitting}
Let $\ell>0$ be an eigenvalue of $L$ of multiplicity $m\in\{2,3\}$, so that $S_n(\epsilon,q)=(\epsilon+\ell q)^mT(\epsilon,q)$ with $A=T(-\ell,1)\ne0$, and let $c=S_{n+2}(-\ell,1)$. Fix $k\ge1$ and put $t=\mu k\pi$. As $\mu\to0$, $F_{Z_G,e_v}$ has zeros
\begin{align*}
z&=k\pi-\ell t+w\,t^{5/3}+o(t^{5/3}),\qquad w^3=-c/A,&&\text{if }m=3,\\
z&=k\pi-\ell t+\Bigl(\frac{\ell^2}{k\pi}+w\Bigr)t^2+o(t^2),\qquad w^2=-c/A,&&\text{if }m=2,
\end{align*}
one for each solution $w$, counted with multiplicity. In particular there are non-real zeros for all sufficiently small $\mu$ if $m=3$ and $c\ne0$, and if $m=2$ and $c/A>0$.
\end{proposition}
\begin{proof}
Let $\gamma=\frac53$ for $m=3$ and $\gamma=2$ for $m=2$, so that $m\gamma=m+2$. For $w$ in a compact subset of $\C$ put $\epsilon=-\ell t+t^\gamma w$ and $q=\mu(k\pi+\epsilon)=t(1+\epsilon/k\pi)$. Then $\epsilon+\ell q=t^\gamma w-\ell^2t^2/k\pi+O(t^{1+\gamma})$, hence
\[
S_n(\epsilon,q)=(\epsilon+\ell q)^mT(\epsilon,q)=t^{n+2}\bigl(A\,(w-w_0)^m+o(1)\bigr),
\]
with $w_0=0$ for $m=3$ and $w_0=\ell^2/k\pi$ for $m=2$, because $T$ is homogeneous of degree $n-m$. Further $S_{n+2}(\epsilon,q)=t^{n+2}(c+o(1))$, and the remainder is $O(t^{n+4})$. So $t^{-n-2}S(\epsilon,q)\to A(w-w_0)^m+c$ locally uniformly in $w$, and by \eqref{eq:Seq} and Hurwitz's theorem $h_G$ has zeros $z=k\pi-\ell t+t^\gamma w$ with $w$ close to the solutions of $A(w-w_0)^m+c=0$. A non-real $w$ gives a non-real $z$.
\end{proof}

\begin{theorem}[$K_5$ and $K_{1,2,3}$ in the apex direction]\label{thm:byhand}
\leavevmode\begin{enumerate}
\item[\textup{(a)}] Let $Z$ be the graphical zonotope of $K_5$ with weight $1$ on the four edges at a vertex $v$ and weight $\mu$ on the other six. For every $k\ge1$ and all sufficiently small $\mu>0$, $F_{Z,e_v}$ has the non-real zeros
\[
k\pi-4t+\sqrt[3]{256}\,e^{\pm2\pi i/3}\,t^{5/3}(1+o(1)),\qquad t=\mu k\pi .
\]
\item[\textup{(b)}] Let $Z$ be the graphical zonotope of the cone over $K_{2,3}$ with weight $1$ on the five spokes, weight $3\mu$ on the three edges at one of the two vertices of degree three of $K_{2,3}$ and weight $\mu$ on the three edges at the other. For every $k\ge1$ and all sufficiently small $\mu>0$, $F_{Z,e_v}$ has the non-real zeros
\[
k\pi-4t+\Bigl(\frac{16}{k\pi}\pm i\sqrt{\tfrac{2816}3}\Bigr)t^2+o(t^2),\qquad t=\mu k\pi .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Here $H=K_4$, $L$ has the eigenvalue $4$ with multiplicity $3$, and with $s_b=\sin b\epsilon$
\[
S=s_1^4+6q\,s_2s_1^2+3q^2s_2^2+12q^2s_3s_1+16q^3s_4,
\]
the coefficients being the numbers of forests of $K_4$ with components of the given sizes, weighted by the numbers of spanning trees of the components ($1,1,3,16$ for sizes $1,2,3,4$). Inserting $s_b=b\epsilon-\frac16b^3\epsilon^3+\dots$ we get
\begin{align*}
S_4&=\epsilon^4+12q\epsilon^3+48q^2\epsilon^2+64q^3\epsilon=\epsilon\,(\epsilon+4q)^3,\\
S_6&=-\tfrac23\epsilon^6-12q\,\epsilon^5-76q^2\epsilon^4-\tfrac{512}3q^3\epsilon^3,
\end{align*}
so $A=-4$ and $c=S_6(-4,1)=-\frac{8192}3+12288-19456+\frac{32768}3=1024$, and $w^3=256$.

(b) Let $1,2$ be the vertices of degree three of $H=K_{2,3}$, with the weights $3$ and $1$ on their edges. The forests of $H$, weighted and grouped by the sizes of their components, give
\[
S=s_1^5+12q\,s_2s_1^3+18q^2s_2^2s_1+39q^2s_3s_1^2+36q^3s_3s_2+100q^3s_4s_1+144q^4s_5 :
\]
the six edges have the total weight $12$; the pairs of disjoint edges $18$; the paths with two edges $27+3+9=39$; a path with two edges and a disjoint edge $27+9=36$; the stars with three edges and the three quadrilaterals $27+1+3\cdot24=100$; and the spanning trees $144$. Hence
\begin{align*}
S_5&=\epsilon^5+24q\epsilon^4+189q^2\epsilon^3+616q^3\epsilon^2+720q^4\epsilon=\epsilon\,(\epsilon+4q)^2(\epsilon^2+16q\epsilon+45q^2),\\
S_7&=-\tfrac56\epsilon^7-28q\,\epsilon^6-\tfrac{645}2q^2\epsilon^5-\tfrac{4804}3q^3\epsilon^4-3000q^4\epsilon^3,
\end{align*}
so $\ell=4$, $m=2$, $A=(-4)(16-64+45)=12$ and $c=S_7(-4,1)=\frac{40960}3-114688+330240-\frac{1229824}3+192000=11264$. Thus $c/A=\frac{2816}3>0$ and $w=\pm i\sqrt{2816/3}$.

In both cases Proposition~\ref{prop:splitting} applies.
\end{proof}

\begin{theorem}[The apex direction]\label{thm:apexcore}
For a graph $H$ the following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $H$ is outerplanar;
\item[\textup{(ii)}] the cone $G$ over $H$ is planar, i.e.\ $Z_G(\lambda)$ has property \textup{(R)} for all positive weights;
\item[\textup{(iii)}] for all positive weights on the cone $G$ over $H$, $F_{Z_G(\lambda),e_v}$ has only real zeros, where $v$ is the apex.
\end{enumerate}
Thus $H$ is outerplanar exactly when the apex marginal of its cone is real-rooted for every choice of positive edge weights: the direction $e_v$ is fixed, and the weights vary.
\end{theorem}
\begin{proof}
A graph is outerplanar if and only if the cone over it is planar (add the apex in the outer face; conversely, the neighbours of a vertex of a plane graph which is adjacent to all others lie on one face of the rest), so (i)$\Leftrightarrow$(ii) by Corollary~\ref{cor:fixed}(b); and (ii)$\Rightarrow$(iii) is trivial. Let $\mathcal V$ be the class of graphs $H$ with (iii), where we admit weights $a_j\ge0$ on the spokes (by Lemma~\ref{lem:dirminor}(a), (iii) passes to limits of positive weights). By Lemma~\ref{lem:dirminor}, applied to the edges of $H$, on whose ends $e_v$ vanishes, $\mathcal V$ is closed under deletion and contraction of edges, and a vertex of $H$ may be deleted after its edges and its spoke have been deleted. So $\mathcal V$ is closed under minors. By Theorem~\ref{thm:byhand}, $K_4\notin\mathcal V$ and $K_{2,3}\notin\mathcal V$. Since $K_4$ and $K_{2,3}$ are the excluded minors of the outerplanar graphs \cite{CH67}, every graph in $\mathcal V$ is outerplanar.
\end{proof}

\subsection{One added segment}
The apex direction concerns one particular line. A second characterization of the outerplanar graphs concerns one additional generator in an arbitrary direction. For a graph $H$ on the vertex set $V$ let $A_H=(e_p-e_q)_{pq\in E(H)}$, a family in the hyperplane $W=\{x\in\R^V:\sum_px_p=0\}$, and recall the class $\mathcal C$ of Theorem~\ref{thm:stabcrit}.

The class $\mathcal C$ contains every family of rank two; this is not used below.

\begin{proposition}[rank two]\label{prop:ranktwo}
Let $A=(a_1,\dots,a_m)$ be a family of non-zero vectors spanning $\R^2$, $m\ge3$. For every direction $u$ with $\ip{a_l}u\ne0$ for all $l$ the polynomial $P_A$ is real stable. Hence $A\in\mathcal C$, and every origin-symmetric convex body in the plane has property \textup{(R)}.
\end{proposition}
\begin{proof}
Parallel generators may be merged into one, and a generator may be multiplied by a positive number, which changes only its length; since the polynomial of $A\cdot t$ is $\prod_lt_l\cdot P_A(x_1/t_1,\dots,x_m/t_m)$ (Section~\ref{sec:stab}), this does not affect real stability. An invertible linear map $T$, together with the direction $T^{-\mathsf T}u$, keeps the heights and multiplies all $|\det A_S|$ by $|\det T|$. So we may assume $u=e_1$ and $a_l=(1,s_l)$ with $s_1<\dots<s_m$; then all $b_l=1$. For the lift $h_l=s_l^2$ and $S=\{i,j\}$, $i<j$, we get $r^S_l=(s_l-s_i)(s_l-s_j)$, so $\varepsilon^S_l=+1$ for $i<l<j$ and $\varepsilon^S_l=-1$ otherwise, and $|\det A_S|=s_j-s_i$. Put $\delta_r=s_{r+1}-s_r>0$ and
\[
L_r^\pm=\prod_{l\le r}(x_l\pm i),\qquad R_r^\pm=\prod_{l>r}(x_l\pm i)\qquad(1\le r\le m-1).
\]
Write $s_j-s_i=\sum_{i\le r<j}\delta_r$ in \eqref{eq:Ph} and use the telescoping identities
\[
L_r^+-L_r^-=2i\sum_{k\le r}\prod_{l<k}(x_l-i)\prod_{k<l\le r}(x_l+i),\qquad R_r^+-R_r^-=2i\sum_{k>r}\prod_{r<l<k}(x_l+i)\prod_{l>k}(x_l-i).
\]
The two products in \eqref{eq:Ph} give the same contribution, and
\[
P_A(x)=-\frac14\sum_{r=1}^{m-1}\delta_r\,(L_r^+-L_r^-)(R_r^+-R_r^-).
\]
Let all $\Imag x_l>0$. Then $|(x_l-i)/(x_l+i)|<1$, so $\alpha_r=L_r^-/L_r^+$ and $\beta_r=R_r^-/R_r^+$ lie in the unit disc, and $\alpha_r\beta_r=\gamma:=\prod_l\frac{x_l-i}{x_l+i}$ does not depend on $r$. Define $\xi_r,\eta_r$ in the upper half-plane by $\alpha_r=\frac{\xi_r-i}{\xi_r+i}$ and $\beta_r=\frac{\eta_r-i}{\eta_r+i}$. Then $1-\alpha_r=\frac{2i}{\xi_r+i}$, $1-\beta_r=\frac{2i}{\eta_r+i}$ and $1-\gamma=\frac{2i(\xi_r+\eta_r)}{(\xi_r+i)(\eta_r+i)}$, so $(1-\alpha_r)(1-\beta_r)=(1-\gamma)\frac{2i}{\xi_r+\eta_r}$ and
\[
P_A(x)=-\frac i2\,(1-\gamma)\prod_l(x_l+i)\sum_{r=1}^{m-1}\frac{\delta_r}{\xi_r+\eta_r}.
\]
Each $\xi_r+\eta_r$ lies in the upper half-plane, so every term of the sum has negative imaginary part, and the sum is non-zero; also $\gamma\ne1$ and $x_l\ne-i$. So $P_A(x)\ne0$, and $P_A$ is real stable. Theorem~\ref{thm:stabcrit} gives $A\in\mathcal C$. Every origin-symmetric convex body in the plane is a Hausdorff limit of such zonotopes, so the last statement follows from Proposition~\ref{prop:closure}.
\end{proof}

\noindent For planar bodies, property \textup{(R)} is close to classical results of P\'olya on the cosine transforms of concave functions \cite{Pol18}: the density of the projection to a line is even and concave on its support. The proposition gives in addition the real stability of $P_A$ in all variables.

\begin{lemma}[$K_4$ and $K_{2,3}$ with one added generator]\label{lem:K4K23}
\textup{(a)} Let $H=K_4$ on $\{1,2,3,4\}$, with the generators $a_1,\dots,a_6=e_1-e_2,\ e_1-e_3,\ e_1-e_4,\ e_2-e_3,\ e_2-e_4,\ e_3-e_4$, and $a_7=e_1-e_2-e_3+e_4$.

\textup{(b)} Let $H=K_{2,3}$ with the colour classes $\{1,2\}$ and $\{3,4,5\}$, the generators $a_1,\dots,a_6=e_1-e_3,\ e_1-e_4,\ e_1-e_5,\ e_2-e_3,\ e_2-e_4,\ e_2-e_5$, and $a_7=e_1+e_3-e_4-e_5$.

In both cases, for every direction $u$ with $\ip{a_l}u\ne0$ for all $l$, the polynomial $P_A$ of $A=A_H\cup\{a_7\}$ is not real stable. In particular $A\notin\mathcal C$, and in every such direction some lengths give a non-real zero.
\end{lemma}
\begin{proof}
Write $y_l$ for the variable of $a_l$ and $d=m-n$. Orient the generators so that all heights are positive. By \eqref{eq:Ph} the part of degree $d$ of $P_A$ is
\[
V(y)=\sum_{S\in\B(A)}|\det A_S|\prod_{l\notin S}y_l ,
\]
which does not depend on $u$ or on the lift. If $P_A$ were real stable, so would be $V=\lim_{s\to\infty}s^{-d}P_A(sy)$, by Hurwitz's theorem, since $V\ne0$. A real stable polynomial remains real stable, or vanishes, when variables are replaced by real numbers. An affine polynomial $p=\alpha+\beta y_1+\gamma y_2+\delta y_1y_2$ with real coefficients and $\alpha\delta-\beta\gamma>0$ is not real stable: $y_2=-(\alpha+\beta y_1)/(\gamma+\delta y_1)$ is a real M\"obius transformation of determinant $\alpha\delta-\beta\gamma>0$, so it maps the upper half-plane to itself, and $p$ vanishes at a point with both coordinates in the upper half-plane. So it suffices to find real values of $y_3,\dots,y_7$ for which $V$ becomes such a $p$. The coefficients $|\det A_S|$ are computed in a basis of the lattice $\mathbb Z^V\cap W$; they are $1$ or $2$.

(a) Here $d=4$ and
{\small
\begin{align*}
V={}&y_1y_2y_3y_4+y_1y_2y_3y_5+y_1y_2y_3y_6+y_1y_2y_4y_5+y_1y_2y_4y_6+y_1y_2y_4y_7+2y_1y_2y_5y_6+y_1y_2y_5y_7\\
&+y_1y_2y_6y_7+y_1y_3y_4y_5+y_1y_3y_4y_7+y_1y_3y_5y_6+y_1y_3y_5y_7+y_1y_3y_6y_7+y_1y_4y_5y_6+y_1y_4y_6y_7\\
&+y_1y_5y_6y_7+y_2y_3y_4y_6+y_2y_3y_4y_7+y_2y_3y_5y_6+y_2y_3y_5y_7+y_2y_3y_6y_7+y_2y_4y_5y_6+y_2y_4y_5y_7\\
&+y_2y_5y_6y_7+y_3y_4y_5y_6+y_3y_4y_5y_7+y_3y_4y_6y_7+y_4y_5y_6y_7.
\end{align*}}
For $(y_3,y_4,y_5,y_6,y_7)=(-1,-1,-1,1,2)$ this gives $p=1-y_1+5y_2-3y_1y_2$, with $\alpha\delta-\beta\gamma=-3+5=2>0$; indeed $p(i,-\frac4{17}+\frac1{17}i)=0$.

(b) Here $d=3$ and
{\small
\begin{align*}
V={}&y_1y_2y_3+y_1y_2y_4+y_1y_2y_5+y_1y_2y_7+y_1y_3y_4+y_1y_3y_6+y_1y_3y_7+y_1y_4y_5+y_1y_4y_6+y_1y_5y_6\\
&+y_1y_5y_7+y_1y_6y_7+2y_2y_3y_4+y_2y_3y_5+y_2y_3y_6+y_2y_3y_7+y_2y_4y_5+y_2y_4y_6+y_2y_4y_7+y_2y_5y_6\\
&+y_2y_6y_7+y_3y_4y_5+y_3y_4y_6+y_3y_4y_7+y_3y_5y_6+y_3y_5y_7+y_4y_5y_7+y_4y_6y_7+y_5y_6y_7.
\end{align*}}
For $(y_3,y_4,y_5,y_6,y_7)=(-1,-1,1,1,2)$ this gives $p=-1+y_1-3y_2+y_1y_2$, with $\alpha\delta-\beta\gamma=-1+3=2>0$; indeed $p(i,-\frac25+\frac15i)=0$. In both cases $P_A$ is not real stable, and Theorem~\ref{thm:stabcrit} gives the remaining statements.
\end{proof}

\begin{theorem}[One added segment]\label{thm:outercore}
Let $H$ be a finite graph without loops such that $A_H\cup\{v\}\in\mathcal C$ for every $v\in\operatorname{span}A_H$, i.e.\ $Z_H(\lambda)+s[-v,v]$ has property \textup{(R)} for all $\lambda\in(0,\infty)^{E(H)}$, $s\ge0$ and $v\in\operatorname{span}A_H$. Then $H$ is outerplanar.
\end{theorem}
\begin{proof}
Let $\mathcal O$ be the class of graphs with this property. It is closed under deleting edges, since $\mathcal C$ is closed under passing to subfamilies (let the length of the deleted generator tend to zero and use Proposition~\ref{prop:closure}), and under deleting isolated vertices. It is closed under contracting an edge $e$: the projection along $a_e$ maps $A_H\cup\{v\}$ onto $A_{H/e}\cup\{v'\}$, every $v'\in\operatorname{span}A_{H/e}$ arises in this way, and $\mathcal C$ is closed under projections along generators by Theorem~\ref{thm:projection}. So $\mathcal O$ is minor-closed, and by Lemma~\ref{lem:K4K23} it contains neither $K_4$ nor $K_{2,3}$, the excluded minors of the outerplanar graphs \cite{CH67}.
\end{proof}

The two excluded minors are handled by the evaluations of Lemma~\ref{lem:K4K23}, which can be checked by hand.

\begin{remark}[The converse]\label{rem:outerconverse}
The converse of Theorem~\ref{thm:outercore} also holds: $A_H\cup\{v\}\in\mathcal C$ for every outerplanar $H$ and every $v\in\operatorname{span}A_H$. It is not needed in this paper, and we do not prove it here. The argument embeds $H$ in a triangulated polygon $T$ on the same vertices. For each closed chamber of the arrangement of the hyperplanes spanned by $A_T$, the $v$ in it with $A_T\cup\{v\}\in\mathcal C$ form a convex cone, so it suffices to treat the extreme rays. For each extreme ray $r$ the family $A_T\cup\{r\}$ is the cographic family of a graph obtained from the dual of $T$ by splitting the vertex of the outer face.
\end{remark}

 Together with Theorem~\ref{thm:apexcore}: a graph $H$ is outerplanar if and only if the cone over $H$ is planar, if and only if real zeros persist along the apex line; and it is outerplanar if and only if one added segment can never destroy real zeros (Theorem~\ref{thm:outercore} and Remark~\ref{rem:outerconverse}).

\subsection{Positive weights: the covariance and $3$-connectivity}\label{subsec:cov}
At a node the theta sum \eqref{eq:thetanode} carries a sign which detects non-planarity. At positive weights the same sum consists of terms of one sign, and the vanishing of a coefficient proves that certain subgraphs do not exist. For $u\in\R^V$ we use $F_{Z,u}$ as in the introduction, also for $u$ which is not a unit vector; only the differences $u_i-u_j$ matter. Let $X$ be a random vector uniformly distributed on $Z_G(\lambda)$, and put
\[
S(u)=\sum_{F_{Z_G(\lambda),u}(\rho)=0}\rho^{-2},
\]
the sum being over all zeros, real or not, with multiplicity. For $\lambda\in(0,\infty)^E$ let $\pi_e=\lambda_e\,\partial_eT(\lambda)/T(\lambda)\in(0,1]$ be the probability that $e$ lies in a random spanning tree drawn with probability proportional to $\lambda^S$, and $\lambda^W=\prod_{e\in W}\lambda_e$.

\begin{proposition}[The covariance of a graphical zonotope]\label{prop:cov}
Let $G$ be a connected graph with the vertex set $V$, possibly with multiple edges, and $\lambda\in(0,\infty)^E$. For every $u\in\R^V$ the series $S(u)$ converges absolutely, and
\begin{equation}\label{eq:cov}
S(u)=\operatorname{Var}\ip uX=\sum_{e=ij}\lambda_e^2\Bigl(1-\frac23\pi_e\Bigr)(u_i-u_j)^2+\frac2{T(\lambda)}\sum_{W\in\mathcal W}\lambda^W\,(u_{p_W}-u_{q_W})^2 .
\end{equation}
Consequently the covariance matrix of $X$ is the Laplacian of the weights
\[
c_{pq}=\sum_{e\text{ joins }p,q}\lambda_e^2\Bigl(1-\frac23\pi_e\Bigr)+\frac2{T(\lambda)}\sum_{W\in\mathcal W,\ \{p_W,q_W\}=\{p,q\}}\lambda^W\qquad(p\ne q),
\]
and $c_{pq}=\frac12\bigl(S(e_p)+S(e_q)-S(e_p+e_q)\bigr)$. We have $c_{pq}>0$ if and only if $p$ and $q$ are adjacent or joined by three internally disjoint paths.
\end{proposition}
\begin{proof}
$F=F_{Z_G(\lambda),u}$ is an even entire function of exponential type with $F(0)=1$ (we may assume $u$ is not constant, otherwise both sides vanish). Hence $F(z)=G(z^2)$ with an entire function $G$ of order at most $\frac12$, $G(w)=\prod_k(1-w/w_k)$ with $\sum_k|w_k|^{-1}<\infty$, and the zeros of $F$ are the pairs $\pm\rho$ with $\rho^2=w_k$. So $S(u)=2\sum_kw_k^{-1}$ converges absolutely and equals $-(\log F)''(0)$. On the other hand $F(z)=\mathbb E\,e^{iz\ip uX}=1-\frac12z^2\operatorname{Var}\ip uX+O(z^4)$, since $\mathbb E\,X=0$ by central symmetry; so $S(u)=\operatorname{Var}\ip uX$.

Now let $u$ be such that $b_e=u_i-u_j\ne0$ for all edges $e=ij$ (after reorienting the edges, $b_e>0$). By \eqref{eq:Ntau} with $t=\lambda$ and by Proposition~\ref{prop:node}, $N(\lambda_1b_1z,\dots,\lambda_mb_mz)=z^nT(\lambda)+z^{n+2}\mathcal Q(\lambda,u)+O(z^{n+4})$, so $2^{-n}\vol(Z)\,F(z)=T(\lambda)+z^2\mathcal Q(\lambda,u)+O(z^4)$. Comparing with the expansion above gives $\operatorname{Var}\ip uX=-2\mathcal Q(\lambda,u)/T(\lambda)$, and \eqref{eq:theta} at $x=\lambda$ gives \eqref{eq:cov}. Both sides of \eqref{eq:cov} are quadratic forms in $u$, so \eqref{eq:cov} holds for all $u$.

Since $X$ lies in the hyperplane $\sum_iX_i=0$, the covariance matrix $C$ has zero row sums, and $\operatorname{Var}\ip uX=-\sum_{p<q}C_{pq}(u_p-u_q)^2$. A quadratic form $\sum_{p<q}c_{pq}(u_p-u_q)^2$ determines the $c_{pq}$, so $C_{pq}=-c_{pq}$, and evaluating at $u=e_p,e_q,e_p+e_q$ gives the formula for $c_{pq}$ in terms of $S$. Every term of $c_{pq}$ is non-negative, and an edge joining $p$ and $q$ contributes at least $\lambda_e^2/3$. If $p,q$ are joined by three internally disjoint paths, their union is a theta graph with branch vertices $p,q$; since $G$ is connected it can be extended, one edge and one new vertex at a time, to a connected spanning subgraph $W$ with $|V|+1$ edges whose core is this theta graph, so $W\in\mathcal W$ with $\{p_W,q_W\}=\{p,q\}$. Conversely the core of such a $W$ consists of three internally disjoint $p$--$q$ paths.
\end{proof}

\begin{corollary}[$3$-connectivity and $K_{2,3}$ from the zeros]\label{cor:3conn}
Let $G$ be a connected simple graph with $|V|\ge4$ and $\lambda\in(0,\infty)^E$, and let $c_{pq}=c_{pq}(G,\lambda)$ be as in Proposition~\ref{prop:cov}, computed from the zeros of $F_{Z_G(\lambda),u}$ for $u=e_p,e_q,e_p+e_q$.
\begin{enumerate}
\item[\textup{(a)}] $G$ is $3$-connected if and only if $c_{pq}>0$ for all $p\ne q$. For non-adjacent $p,q$,
\[
c_{pq}=\frac2{T(\lambda)}\sum_{W\in\mathcal W,\ \{p_W,q_W\}=\{p,q\}}\lambda^W .
\]
\item[\textup{(b)}] For $p\ne q$ let $G_{pq}$ be $G$ with the edge $pq$ removed if there is one. Then $G$ has a $K_{2,3}$ minor if and only if $c_{pq}(G_{pq},\lambda)>0$ for some $p\ne q$ \textup{(}with $c_{pq}=0$ if $G_{pq}$ is disconnected\textup{)}.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) The formula is Proposition~\ref{prop:cov} for non-adjacent $p,q$. By Menger's theorem a graph with at least $4$ vertices is $3$-connected if and only if any two non-adjacent vertices are joined by three internally disjoint paths: if $\{s,s'\}$ separates $G$ (or $G$ has a cut vertex), vertices $p,q$ in different components of the rest are non-adjacent, and every $p$--$q$ path meets the separating set. Proposition~\ref{prop:cov} translates this into the condition on $c_{pq}$.

(b) If $G_{pq}$ is disconnected, $pq$ is a bridge, $p$ and $q$ lie in different components, the corresponding coordinates of $X$ are independent, and no three $p$--$q$ paths exist. Otherwise $p,q$ are non-adjacent in $G_{pq}$, and $c_{pq}(G_{pq},\lambda)>0$ means that $G_{pq}$ has three internally disjoint $p$--$q$ paths, each with an inner vertex; their union is a subdivision of $K_{2,3}$. Conversely, since $K_{2,3}$ has maximum degree $3$, a $K_{2,3}$ minor yields a subdivision of $K_{2,3}$ in $G$. Its two branch vertices $p,q$ of degree $3$ are joined by three internally disjoint paths of length at least $2$, which do not use the edge $pq$.
\end{proof}

\begin{remark}\label{rem:covreal}
(a) The real zeros cannot be dispensed with in Corollary~\ref{cor:3conn}: $C_4$ and $K_4$ are planar, so by Theorem~\ref{thm:intrograph}(b) all zeros of $F_{Z_G(\lambda),u}$ are real for all $u$ and all $\lambda$ in both cases, but only $K_4$ is $3$-connected. The second order term of the Fourier expansion thus proves non-planarity at nodes with mixed signs (Theorem~\ref{thm:signtest}) and measures local connectivity at positive weights.

(b) The identity $S(u)=\operatorname{Var}\ip uX$ holds for any centrally symmetric convex body, and \eqref{eq:cov} is a direct consequence of Proposition~\ref{prop:theta}. We do not claim that \eqref{eq:cov} is new.
\end{remark}

\section{One direction suffices away from zonotopes}\label{subsec:onedir}
Theorem~\ref{thm:whyzonotope} uses all directions. For polytopes which are not zonotopes a set of directions of positive measure suffices, and outside an explicit null set every direction detects a non-real zero. For a full-dimensional convex polytope $P\subset\R^d$ and $u\in\R^d$ put $F_{P,u}(z)=\int_Pe^{iz\ip ux}dx$, and call $u$ \emph{good} if all zeros of $F_{P,u}$ are real.

\begin{theorem}[One direction away from zonotopes]\label{thm:onedir}
Let $P\subset\R^d$ be a full-dimensional convex polytope which is not a zonotope. Then the good unit vectors lie in the union of countably many great hyperspheres and of the zero set of a non-zero homogeneous polynomial. In particular they have spherical measure $0$. No rationality or symmetry of $P$ is assumed.
\end{theorem}

Write the continuous version of Brion's formula \cite[Section~10.2]{BR07} as
\[(iz)^dF_{P,u}(z)=\sum_{v}c_v(u)e^{iz\ip uv},\]
the sum over the vertices of $P$. The coefficients $c_v(u)$ are rational, homogeneous of degree $-d$, and computed by triangulating the tangent cones; we exclude their finitely many pole hyperplanes. For a polynomial $p$ on $\R^d$ put $L_{P,u}(p)=\sum_vc_v(u)p(v)$.

\begin{lemma}[Moments from one good line]\label{lem:goodline}
Outside countably many hyperplanes, every good $u$ satisfies $L_{P,u}(p)=0$ for all polynomials $p$ of degree $<d$.
\end{lemma}
\begin{proof}
Discard the $u$ orthogonal to a non-zero vector of the countable group $\sum_v\mathbb Zv$. Then the integer relations among the heights $\ip uv$ are exactly the integer relations among the vertices. Fix $w\in\R^d$ and $t\in\R$. The vector $(t\ip wv)_v$ satisfies all these relations, so by Kronecker's theorem the phases $(e^{it\ip wv})_v$ are limits of $(e^{is\ip uv})_v$, $s\in\R$. The real translates $N(z+s)$ of $N(z)=(iz)^dF_{P,u}(z)$ therefore converge locally uniformly, along a sequence of $s$ and after multiplication by unimodular constants, to
\[
H(z,t)=\sum_vc_v(u)e^{iz\ip uv+it\ip wv}.
\]
They have only real zeros, so by Hurwitz's theorem $H(\cdot,t)$ has only real zeros; it does not vanish identically, because the heights are distinct and the coefficients are not all zero. At $t=0$ the zero at $z=0$ has order exactly $d$, since $F_{P,u}(0)=\vol P>0$. By the Weierstrass preparation theorem in $z$ at $(0,0)$, $H=U\cdot(z^d+a_1(t)z^{d-1}+\dots+a_d(t))$ with $U(0,0)\ne0$, and the roots $r_j(t)$ are real for small real $t$. The power sum $\sum_jr_j(t)^2$ is holomorphic, non-negative on the real axis and zero at $0$, so it is $O(t^2)$. Hence $r_j(t)=O(|t|)$ and $H(0,t)=\sum_vc_v(u)e^{it\ip wv}=O(t^d)$. Differentiating at $t=0$ gives $L_{P,u}(\ip w\cdot^k)=0$ for $k<d$ and all $w$, and polarization gives the claim. No labelling of individual roots is needed.
\end{proof}

\begin{lemma}[The moment identities characterize zonotopes]\label{lem:momentzono}
The identities $L_{P,u}(p)\equiv0$, as rational functions of $u$, for all $p$ of degree $<d$, hold if and only if $P$ is a zonotope.
\end{lemma}
\begin{proof}
\emph{Zonotopes.} Tile the zonotope by parallelotopes (Lemma~\ref{lem:tiling}). For a parallelotope $x_0+\sum_j[0,1]a_j$ the two-variable numerator $\sum_vc_v(u)e^{i\ip yv}$ is a constant times $e^{i\ip y{x_0}}\prod_{j=1}^d(e^{i\ip y{a_j}}-1)/\prod_j\ip u{a_j}$, which vanishes to order $d$ at $y=0$. By additivity of the integral, and comparing the distinct frequencies of all tile vertices for generic $u$ after specializing $y=zu$, the numerator of the zonotope is the sum of those of the tiles, coefficient by coefficient. Taylor expansion at $y=0$ gives the identities.

\emph{Descent to facets.} The divergence theorem for the field $u\,e^{iz\ip ux}$ gives\[iz|u|^2F_{P,u}=\sum_A\ip u{n_A}\int_Ae^{iz\ip ux}d\sigma,\]the sum over the facets $A$ with outer unit normals $n_A$. Comparing vertex frequencies yields, as an identity of rational functions,
\[
L_{P,u}(p)=\sum_A\frac{\ip u{n_A}}{|u|^2}L_{A,u_A}(p|_A),
\]
with $u_A$ the orthogonal projection of $u$ to the direction space of $A$. Let $B$ be a facet with normal $n$. Put $u=n+\epsilon w$ with $w\perp n$ generic, multiply by $\epsilon^{d-1}$ and let $\epsilon\to0$. A facet parallel to $B$ has $u_A=\epsilon w$ and contributes $\pm L_{A,w}$, by homogeneity. For every other facet the projection of $n$ is non-zero; in a simplicial cone at a vertex of $A$ at most $d-2$ of the $d-1$ rays are orthogonal to it, so its contribution is $O(\epsilon^{-(d-2)})$ and disappears in the limit. Hence $L_{B,w}(p|_B)=\pm L_{B^-,w}(p|_{B^-})$ for $\deg p<d$, with $0$ on the right if there is no facet $B^-$ parallel to $B$. Given a polynomial $q$ of degree $<d-1$ on $B$, apply this to $p=\lambda q$, where $\lambda$ is an affine function vanishing on $B^-$ and equal to $1$ on $B$. This gives $L_{B,w}(q)=0$, so the identities descend to every facet, and by induction they hold in degree $<2$ on every $2$-face.

\emph{Polygons.} For an edge $B$ of a $2$-face, with unit tangent $e$, $w=e$ and $p=\ip ex$, the interval formula gives $L_{B,e}(p)=p(v_+)-p(v_-)=|B|$. So the last identity says that $B$ has a parallel opposite edge of the same length. A convex polygon with this property is centrally symmetric, and a polytope all of whose $2$-faces are centrally symmetric is a zonotope \cite[Section~3.5]{Sch14}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onedir}]
By Lemma~\ref{lem:momentzono} some monomial $p$ of degree $<d$ has $L_{P,u}(p)\not\equiv0$. Its numerator is a non-zero homogeneous polynomial in $u$, and by Lemma~\ref{lem:goodline} it vanishes at every good $u$ outside countably many hyperplanes.
\end{proof}

\begin{corollary}[Almost every direction]\label{cor:onedirvor}
Let $Q$ be a positive definite form on $\mathbb Z^g$. If the set of $u$ for which $F_{\operatorname{Vor}(\mathbb Z^g,Q),u}$ has only real zeros has positive measure, then $Q$ belongs to the matroidal locus. Equivalently, if the Voronoi polytope is not a zonotope, then for almost every $u$ its Fourier transform along $u$ has a non-real zero.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:onedir} and \cite{ER94}, \cite[Section~5]{Cha12}, as in the proof of Theorem~\ref{thm:matroidalD}.
\end{proof}

So the quantifier ``all directions'' in the first step of the proof of Theorem~\ref{thm:intro} can be replaced by ``a set of directions of positive measure''. Theorem~\ref{thm:onedir} also shows the limit of this method: on zonotopes all the moment identities of Lemma~\ref{lem:goodline} hold identically. The cographic zonotopes have property (R) (Theorem~\ref{thm:schottky}). In the remaining, non-cographic regular case, Theorem~\ref{thm:intro} provides some directions with non-real zeros, and the measure of the good directions reduces to integral lengths.

\begin{corollary}[Reduction to integral lengths]\label{cor:intweights}
Let $A=(a_l)$ span $\R^n$, $m>n$, and suppose that there is $T\in GL_n(\R)$ with $Ta_l\in\mathbb Q^n$ for all $l$; this holds for unimodular systems. Let $t\in(0,\infty)^m$, and let $G_t$ be the set of unit vectors $u$ for which $F_{Z(A\cdot t),u}$ has only real zeros. Then there is $s\in\N^m$, $s_l\ge1$, such that $G_t\setminus G_s$ has measure zero. In particular, if $G_t$ has positive measure, so has $G_s$.
\end{corollary}
\begin{proof}
Let $K_t=\{k\in\mathbb Z^m:\sum_lk_lt_la_l=0\}$, with an integral basis $k^1,\dots,k^r$, and
\[
B_t=\Bigl\{x\in\R^m:\sum_lk^h_lx_l\,Ta_l=0\ \ (1\le h\le r)\Bigr\}.
\]
The coefficients are rational, so $B_t$ has a basis of rational vectors, and it contains $t$, all of whose coordinates are positive. So it contains positive rational points arbitrarily close to $t$, and after clearing denominators some $s\in B_t\cap\N^m$; then $K_t\subseteq K_s$. Replacing $a_l$ by $-a_l$ where $\ip{a_l}u<0$ does not change the zonotope. Outside countably many hyperplanes of directions the integer relations among the heights $t_l|\ip{a_l}u|$ are exactly the vectors of $K_t$ after the corresponding sign changes, and likewise for $s$. By Theorem~\ref{thm:relations} every such good direction for $t$ is good for $s$.
\end{proof}

The rationality hypothesis is needed for this argument. For $A=(1,\sqrt2)$ in $\R^1$ and $t=(\sqrt2,1)$ one has $K_t=\mathbb Z(1,-1)$, and $B_t=\{x_1=\sqrt2x_2\}$ contains no positive rational point. Here the zonotope is an interval, so this is not a counterexample to the conclusion, only to the approximation step.

The open part of the one-direction question is therefore the following: for a non-cographic regular family and integral lengths, can the good directions contain a non-empty open set? For integral lengths goodness in a generic direction is semialgebraic within each chamber of directions, so excluding open sets would give ``almost every direction'' in general, by Corollary~\ref{cor:intweights}. A non-real zero in one direction does not settle this, since it does not exclude an open set of good directions in another chamber. For $K_5$ with unit lengths the answer is negative: the good directions lie in countably many hyperplanes (Theorem~\ref{thm:K5unit}). For other integral lengths on $K_5$ and for the other non-cographic regular families the question is open.

\section{Questions and related work}\label{sec:further}

\subsection{The question for smooth curves}\label{subsec:transportagain}
On the side of graphs the whole theory runs on one matrix. For a circulation $f$ on a metric graph, the Fourier transform of the Voronoi polytope in the direction of $f$ is, up to explicit factors,
\[
\det\bigl(L_{y(z)}+i\Lambda_f\bigr),
\]
the determinant of a weighted Laplacian with conductances $y_e(z)=|f_e|\cot(t_e|f_e|z)$ plus $i$ times the antisymmetric matrix of the flow (Theorem~\ref{thm:flow}); it is Hermitian for real $z$, and this is why the zeros are real. The symmetric part is familiar from electrical networks. The antisymmetric part has no such interpretation on the graph. Which problem on a smooth curve produces this matrix when the curve degenerates to the graph, and where does $i\Lambda_f$ come from? This is the question of Part~II \cite{Gauss}: the answer is an interpolation problem between ordinary and twisted differentials at the zeros of a differential, and the term $i\Lambda_f$ comes from the residues at the nodes.

\subsection{Related work}
\emph{Real zeros of Fourier transforms.} Which positive measures have Fourier transforms with only real zeros is a classical question, going back to P\'olya \cite{Pol18} and de Bruijn \cite{dBr50}, with Newman's characterization in connection with the Lee--Yang theorem and the Riemann hypothesis \cite{New76} and many later results (see e.g.\ \cite{Car05}). Here the measures are the one-dimensional marginals of the uniform measure on a convex body, and the question is posed for all marginals at once; the answer is governed by the combinatorics of the body.

\emph{Stable polynomials and graphs.} The basis generating polynomial of a regular matroid, in particular the spanning tree polynomial of any graph, is real stable (the half-plane property \cite{COSW04}; see also \cite{Bra07,Wag11}). It therefore cannot detect planarity, and indeed it is only the lowest order homogeneous part $T$ of the phase function $N_{A,u}(b_1x_1,\dots,b_mx_m)$ at the origin: planarity enters through the signs $\varepsilon^S_l$ of the tiling, which for flow zonotopes become the antisymmetric term $i\Lambda_f$ in $\det(L_y+i\Lambda_f)$ (Theorem~\ref{thm:flow}), and in the second order test through the spanning subgraphs with two independent cycles (Proposition~\ref{prop:theta}). Planarity has well-known spectral characterizations, notably by the Colin de Verdi\`ere number $\mu(G)\le3$ \cite{CdV90}; that criterion optimizes over all generalized Laplacians of the graph, whereas here the Fourier transform of the zonotope with the given weights decides. It is perhaps worth noting that the limit nodes in Sections~\ref{sec:K5} and~\ref{sec:K33} are generalized Laplacians of prescribed corank with conductances of both signs.

\emph{Quantum graphs and quasicrystals.} The secular polynomials of quantum graphs are stable, and their restrictions to lines produce crystalline measures and Fourier quasicrystals \cite{KS20}; Alon, Cohen and Vinzant showed that every real-rooted exponential polynomial is a restriction of a Lee--Yang polynomial \cite{ACV24}, and higher-dimensional quasicrystals arise from Lee--Yang varieties \cite{AKKV24}. Theorem~\ref{thm:flow} places the Fourier transforms of the Voronoi polytopes of tropical Jacobians in this setting: they are secular functions of transport networks on the graph, and the stability criterion is the corresponding instance of the theorem of Alon, Cohen and Vinzant.

\emph{Second moments.} De Jong and Shokrieh \cite{dJS18} compute the tropical moment of a tropical Jacobian, a real invariant of the polarized torus defined by the second moment of its Voronoi polytope, by potential theory on the metric graph. The second moments of a polytope are the coefficients of order two of its Fourier transform at the origin, and in a given direction they are the sum of the inverse squares of the zeros; for graphical zonotopes Proposition~\ref{prop:cov} computes this sum in every direction, that is, the whole covariance matrix, and uses the sign of its entries (Section~\ref{subsec:cov}). The tropical moment is a single number, an average of such quantities over the directions, for the zonotope of the flows of the graph, while Proposition~\ref{prop:cov} concerns the zonotope of its cuts, so the two formulas do not contain each other. The criterion of Theorem~\ref{thm:intro} uses all the zeros in each direction and not only this first symmetric function of them.

\subsection{Questions}\label{subsec:questions}
\begin{enumerate}
\item \emph{A direct proof.} Proposition~\ref{prop:planarsquare} proves the planar half of the sign condition directly. Theorem~\ref{thm:signtest} characterizes planarity, for fixed weights, by the sign at the realizable nodes. Its non-planar half still uses Wagner's theorem, or Tutte's contractible edge theorem \cite{Sch13,BM08}, and three explicit families of nodes. So Theorem~\ref{thm:signtest} follows from the planar square identity and from the lifting of a transverse witness, for the prescribed weights, under contraction. Can the construction of the witness be made intrinsic to the original graph, without first selecting one of the local weighted models? Proposition~\ref{prop:forest} and Lemma~\ref{lem:cluster}(c) describe locally how the square breaks down: two adjacent trivalent vertices with $\mathcal F_+\mathcal F_->0$, or a third star on three terminals.
\item\label{q:effective} \emph{Effective bounds.} Give closed-form bounds, in terms of the weights, for the parameters in Theorem~\ref{thm:effective} and hence for the size of a non-real zero of a non-Jacobian; and treat the limits in Proposition~\ref{prop:faces} and Theorem~\ref{thm:projection} explicitly. By Theorem~\ref{thm:escape} such a bound must depend on how far the weights are from degenerate, not only on the Jensen defect $\delta_A(u)$.
\item \emph{Degenerate forms.} The moduli space of tropical principally polarized abelian varieties is usually compactified by positive semidefinite forms \cite{BMV11}. Is there a Fourier-analytic description of the Jacobians of metric graphs with edges of length zero or infinity?
\item \emph{Three-term relations in higher genus.} Whether coprime three-term relations among products of packets characterize the Jacobians in higher genus is discussed in \cite{FayP}.
\item\label{q:onedir} \emph{One direction for regular matroids.} For a non-cographic unimodular system and integral lengths, can the directions with only real zeros contain a non-empty open set? By Corollary~\ref{cor:intweights} a negative answer would give a non-real zero in almost every direction for every non-Jacobian. For $K_5$ with unit lengths the answer is negative: the directions with only real zeros lie in countably many hyperplanes (Theorem~\ref{thm:K5unit}). The proof uses a point of the phase space at which the Laplacian has rank one; it exists for unit lengths because $(v_j-v_i)/(u_j-u_i)=v_iv_j$ for $v_i=(\varrho-u_i)^{-1}$. For other integral lengths on $K_5$, for $K_{3,3}\subset G\subset K_6$ and for $R_{10}$ the question is open.
\item \emph{Beyond regular matroids.} Which families of generators, not necessarily unimodular, give zonotopes with property (R) for all lengths? This class contains the cographic families and all families of rank two (Proposition~\ref{prop:ranktwo}), and is closed under passing to subfamilies and under projections along generators (Proposition~\ref{prop:closure}, Theorem~\ref{thm:projection}); so its excluded minors have rank at least three. Lemma~\ref{lem:K4K23} gives families of rank three and four, with seven generators, which fail in every direction; whether they are excluded minors is not known.
\end{enumerate}

\appendix
\section{The phase Hessian of $K_5$: a double zero that splits}\label{sec:K5phase}
\noindent Appendices~\ref{sec:K5phase} and~\ref{sec:eff} are not used in the proofs of the main theorems. They describe the non-real zeros of the graphic zonotope of $K_5$ in more detail, and two of the proofs use computer verifications: the polynomial identities of Lemmas~\ref{lem:K5equal} and~\ref{lem:K5hess} are checked by the exact certificate of Appendix~\ref{app:K5phase}, and the explicit zeros of Appendix~\ref{sec:eff} are certified in interval arithmetic.

Theorem~\ref{thm:K5all} excludes $K_5$ by a second order test at the origin, and Theorem~\ref{thm:byhand} exhibits non-real zeros in the apex direction. This section describes, for \emph{every} direction in a braid chamber, where the non-real zeros of the graphic zonotope of $K_5$ come from: there are lengths for which all zeros in this direction are real, with a double zero, and the double zero splits off the real axis under a perturbation of four lengths. The mechanism is a principal block of inertia $(2,2)$ in the Hessian of a phase function. The statements of Theorem~\ref{thm:K5phase} concern the lengths as parameters. For one integral metric, the unit lengths of the permutohedron, Appendix~\ref{subsec:K5unit} gives non-real zeros in almost every direction; there the zero which splits is triple.

\subsection{Statement}
Let $Z_t=\sum_{i<j}t_{ij}[-a_{ij},a_{ij}]$, $a_{ij}=e_j-e_i$, be the graphic zonotope of $K_5$ in $\{x\in\R^5:\sum x_i=0\}$ with lengths $t_{ij}>0$, and let $u\in\R^5$ have pairwise distinct coordinates. After relabelling, $u_1<\dots<u_5$. Put $b_{ij}=u_j-u_i>0$ and call
\[
h_{ij}=2t_{ij}b_{ij}\qquad(i<j)
\]
the \emph{projected lengths}; $h_{ij}$ is the length of the projection of the segment $t_{ij}[-a_{ij},a_{ij}]$ to the line $\R u$. Write $F_{t,u}=F_{Z_t,u}$.

\begin{theorem}[Three regimes in one direction]\label{thm:K5phase}
Let $u_1<\dots<u_5$.
\begin{enumerate}
\item[\textup{(1)}] If the ten projected lengths are equal, all zeros of $F_{t,u}$ are real. For $h_{ij}=1$ there is a zero of multiplicity exactly two at $z=\pi$.
\item[\textup{(2)}] There are arbitrarily small perturbations of the lengths with $h_{ij}=1$, changing only the four lengths $t_{1j}$ at the vertex $1$, for which the double zero at $\pi$ splits into a pair of non-real conjugate zeros.
\item[\textup{(3)}] If the ten projected lengths are linearly independent over $\mathbb Q$, then for every $\eta>0$ there is a closed interval $I\subset(0,\eta)$ of positive length such that the real parts of the zeros of $F_{t,u}$ with imaginary part in $I$ form a relatively dense subset of $\R$.
\end{enumerate}
\end{theorem}

For fixed lengths the hypothesis of (3) fails only for $u$ in countably many hyperplanes, provided $\sum_{i<j}m_{ij}t_{ij}a_{ij}\ne0$ for all non-zero integral $(m_{ij})$; this excludes a null set of lengths. So almost every metric on $K_5$ has non-real zeros arbitrarily close to the real axis in almost every direction, recurring along the real axis. Part (1) shows that the direction alone does not decide: in every direction of a braid chamber there is a metric with only real zeros. Compare Corollary~\ref{cor:fixed} and Remark~\ref{rem:where}, which give non-real zeros for all lengths but in directions depending on the lengths. For unit lengths the hypothesis of \textup{(3)} fails in every direction, since $h_{ik}=h_{ij}+h_{jk}$ for $i<j<k$; this case is Theorem~\ref{thm:K5unit}.

\subsection{Brion coefficients and the equal case}
For a permutation $p=(p_1,\dots,p_5)$ of the labels let $\sigma_e(p)=1$ if the two labels of the edge $e$ occur in increasing order in $p$, and $\sigma_e(p)=-1$ otherwise; let $\operatorname{inv}(p)$ be the number of inversions. The vertices of $Z_t$ are the points $v_p=\sum_e\sigma_e(p)t_ea_e$, and $\ip u{v_p}=\tfrac12\ip{\sigma(p)}h$. Put
\[
V=\prod_{i<j}(u_j-u_i),\qquad w_p=\frac{V}{\prod_{i=1}^4(u_{p_{i+1}}-u_{p_i})},\qquad G_u(\theta)=\sum_pw_p\,e^{\,i\ip{\sigma(p)}\theta/2}\quad(\theta\in\C^{10}).
\]
\begin{lemma}\label{lem:K5brion}
$z^4F_{t,u}(z)=c\,G_u(zh)$ with a constant $c=c(t,u)\ne0$. The coefficients $w_p$ do not depend on the lengths.
\end{lemma}
\begin{proof}
The tangent cone of $Z_t$ at $v_p$ is generated by the vectors $\pm(e_{p_i}-e_{p_{i+1}})$, $1\le i\le4$, with a common sign, and these form a basis of the lattice generated by the $a_{ij}$. Brion's formula, as in the proof of Theorem~\ref{thm:onedir}, therefore gives the coefficient $\prod_i\ip u{e_{p_i}-e_{p_{i+1}}}^{-1}$ at $v_p$ up to a factor independent of $p$; the common sign does not matter because $Z_t$ is centrally symmetric. Multiplying by $V$ gives $w_p$. These are the denominators of divided symmetrization on the permutohedron \cite{Pos09}.
\end{proof}

\begin{lemma}\label{lem:K5equal}
Write $u=(0,a,a+b,a+b+c,a+b+c+d)$ with $a,b,c,d>0$ and $P(q)=\sum_pw_pq^{\operatorname{inv}(p)}$. Then
\[
P(q)=(q-1)^4(q+1)^2\bigl(A(q^4+1)+B(q^3+q)+Cq^2\bigr)
\]
with polynomials $A,B,C\in\mathbb Z[a,b,c,d]$ such that $A$, $2A+C-2B$, $2A+C+2B$ and $2A-C$ have non-negative coefficients and are not zero. In particular all zeros of $P$ lie on the unit circle, and $q=-1$ is a zero of multiplicity exactly two.
\end{lemma}
\begin{proof}
Part of the factorization holds for structural reasons. Since $z^4F_{t,u}$ is entire and $F_{t,u}(0)\ne0$, Lemma~\ref{lem:K5brion} with $h=\mathbf 1$ shows that $P$ vanishes to order exactly four at $q=1$. Reversing a permutation maps $\operatorname{inv}(p)$ to $10-\operatorname{inv}(p)$ and leaves $w_p$ unchanged, because the product in $w_p$ has an even number of factors, so $P$ is palindromic of degree $10$. The factor $(q+1)^2$ and the signs are identities between integer polynomials in $a,b,c,d$, verified by the certificate of Appendix~\ref{app:K5phase}: with $T_k=\sum_{\operatorname{inv}(p)=k}w_p$ one has $A=T_0$, $B=T_1+2A$, $C=T_2+2B+A$, and the convolution of $(A,B,C,B,A)$ with the coefficients $(1,-2,-1,4,-1,-2,1)$ of $(q-1)^4(q+1)^2$ is $(T_0,\dots,T_{10})$; the four polynomials have $55,55,55,36$ monomials, with coefficients between $1$ and $24$, $2$ and $58$, $3$ and $114$, $1$ and $10$ respectively. Dividing the quartic factor by $q^2$ gives $Ay^2+By+C-2A$ in $y=q+q^{-1}$, which is positive at $y=\pm2$ and negative at $y=0$. Its two roots lie in $(-2,0)$ and $(0,2)$, so the four roots of the quartic are on the unit circle and different from $\pm1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:K5phase}\textup{(1)}]
For $h=\mathbf 1$ and $q=e^{-iz}$ we have $\ip{\sigma(p)}{\mathbf 1}=10-2\operatorname{inv}(p)$, so $G_u(z\mathbf 1)=e^{5iz}P(q)$, and the claim follows from Lemmas~\ref{lem:K5brion} and~\ref{lem:K5equal}; the zero $q=1$ of order four is cancelled by $z^4$ at $z=0$ and gives real zeros at the other multiples of $2\pi$. A common value of the $h_{ij}$ other than $1$ rescales $z$.
\end{proof}

\subsection{The Hessian at the double zero}
Define the real symmetric matrix $H=(H_{ee'})$ indexed by the ten edges by
\[
H_{ee'}=\sum_p(-1)^{\operatorname{inv}(p)}w_p\,\sigma_e(p)\sigma_{e'}(p).
\]
\begin{lemma}\label{lem:K5hess}
\textup{(a)} $G_u(\pi\mathbf 1+\vartheta)=\tfrac18\vartheta^{\mathsf T}H\vartheta+O(|\vartheta|^4)$.

\textup{(b)} $H_{ee}=0$, and $H_{ee'}=16\,b_eb_{e'}L_{ee'}^2$ for $e\ne e'$, where for two edges with a common vertex $L_{ee'}$ is the difference of the values of $u$ at their two other endpoints times the difference of the values of $u$ at the two labels on neither edge, and for disjoint edges $ij$, $kl$ with remaining label $m$,
\[
L_{ij,kl}=(u_m-u_i)(u_m-u_j)-(u_m-u_k)(u_m-u_l).
\]
In particular $h^{\mathsf T}Hh>0$ for every $h\in(0,\infty)^{10}$.

\textup{(c)} The principal block of $H$ on the four edges at one vertex has two positive and two negative eigenvalues.
\end{lemma}
\begin{proof}
(a) Since $e^{i\pi(10-2\operatorname{inv}(p))/2}=-(-1)^{\operatorname{inv}(p)}$, the value at $\pi\mathbf 1$ is $-P(-1)=0$, and the terms of odd order vanish because reversing a permutation changes the sign of $\sigma(p)$ and preserves $(-1)^{\operatorname{inv}(p)}w_p$ (there are ten edges and four consecutive differences). The term of order two is $\tfrac18\vartheta^{\mathsf T}H\vartheta$.

(b) These are again identities of integer polynomials in $a,b,c,d$, one for each of the $55$ entries; see Appendix~\ref{app:K5phase}. If $L_{ee'}=0$ for all pairs then, taking intersecting edges, two coordinates of $u$ coincide; so some off-diagonal entry is positive and all are non-negative.

(c) Take the vertex $1$. Dividing the rows and columns of the block by the $b_e$ and by the common factor $16$ leaves a matrix with zero diagonal and with entries $\alpha^2,\beta^2,\gamma^2$ on the three perfect matchings of the four edges, where $\alpha,\beta,\gamma>0$ are the three products of two complementary differences among $u_2<u_3<u_4<u_5$. In a suitable order $\beta=\alpha+\gamma$, the Pl\"ucker relation for four points on a line. The vector $(1,1,1,1)$ is an eigenvector with eigenvalue $\alpha^2+\beta^2+\gamma^2$, and the three sign vectors of the matchings are eigenvectors with eigenvalues $\beta^2-\alpha^2-\gamma^2=2\alpha\gamma>0$, $\alpha^2-\beta^2-\gamma^2<0$ and $\gamma^2-\alpha^2-\beta^2<0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:K5phase}\textup{(2)} and \textup{(3)}]
Let $h\in(0,\infty)^{10}$. By Lemma~\ref{lem:K5hess}(c) there is a vector $v\ne0$, supported on the four edges at the vertex $1$, in the positive plane of the block, with $v^{\mathsf T}Hh=0$; then $v^{\mathsf T}Hv>0$. By Lemma~\ref{lem:K5hess}(a), as $\delta\to0$,
\[
\delta^{-2}G_u(\pi\mathbf 1+\delta v+\delta wh)\longrightarrow\tfrac18\bigl(v^{\mathsf T}Hv+w^2h^{\mathsf T}Hh\bigr)
\]
uniformly for $w$ in compact subsets of $\C$. The limit has the simple zeros $w=\pm i\sqrt{v^{\mathsf T}Hv/h^{\mathsf T}Hh}$.

(2) Take $h=\mathbf 1$ and the projected lengths $\mathbf 1+\delta v/\pi$. At $z=\pi+\delta w$ the phase is $z(\mathbf 1+\delta v/\pi)=\pi\mathbf 1+\delta v+\delta w\mathbf 1+O(\delta^2)$, and the term $O(\delta^2)$ does not change the limit. Rouch\'e's theorem on two small discs about the zeros of the limit gives two non-real zeros of $F_{t,u}$ near $\pi$ for small $\delta$; they are conjugate since $F_{t,u}$ is real on the real axis.

(3) Fix $\delta>0$ so small that $\delta^{-2}G_u(\pi\mathbf 1+\delta v+\delta wh)$ has exactly one zero in a disc $D$ about the zero of the limit in the upper half plane, with $\overline D$ in the upper half plane and $\delta\sup_D\Imag w<\eta$, and does not vanish on $\partial D$. The flow $x\mapsto xh$ on $\R^{10}/4\pi\mathbb Z^{10}$ is minimal by the rational independence of the $h_e$, so the set of $x\in\R$ with $xh$ in a given neighbourhood of $\pi\mathbf 1+\delta v$ is relatively dense. If the neighbourhood is small enough, uniform continuity on $\partial D$ and Rouch\'e's theorem give a zero of $w\mapsto G_u(xh+\delta wh)$ in $D$ for each such $x$, that is, a zero of $F_{t,u}$ at $z=x+\delta w$, $w\in D$. The imaginary parts of these zeros lie in $I=\delta\,\Imag\overline D$ and their real parts differ from $x$ by a bounded amount.
\end{proof}

\begin{remark}[What the direction does not see]\label{rem:K5phaseGauss}
The coefficients $w_p$ and the Delaunay triangulation are the same for all lengths in the open cone of $K_5$; only the phases $zh$ depend on the lengths. The leading terms of the inverse Gauss differentials at the corresponding cusp are also independent of the lengths \cite{Gauss}. So the metrics of \textup{(1)} and \textup{(2)}, in the same direction, share all these data, and have respectively only real zeros and a non-real zero.
\end{remark}

\subsection{Unit lengths: a triple zero}\label{subsec:K5unit}
For unit lengths, $t_{ij}=1$, the zonotope $Z_t$ is the permutohedron $\Pi_5$ up to a translation and a factor (Section~\ref{sec:cons}), and Theorem~\ref{thm:K5phase}\textup{(3)} applies in no direction, because $h_{ik}=h_{ij}+h_{jk}$. The rational independence of the ten projected lengths can be replaced by that of the four differences $u_j-u_1$. The point of the phase space which is used is more degenerate than the nodes of Sections~\ref{sec:K5} and~\ref{sec:K33}: the Laplacian has rank one there, the lowest part of $E_u$ has a triple zero along the line, and the second order term of Proposition~\ref{prop:node} splits it.

We use the notation of Proposition~\ref{prop:node} for the generators $a_{ij}=e_j-e_i$ and the lengths $t=\mathbf 1$. Thus $E_u=H_4+H_6+\cdots$ with $H_4(\psi)=T(x)$ and $H_6(\psi)=\mathcal Q(x,u)$, where $x_{ij}=(\psi_j-\psi_i)/(u_j-u_i)$ and $T$ is the spanning tree polynomial of $K_5$. Write $e_k$ for the elementary symmetric polynomials in five variables.

\begin{lemma}[A point of rank one]\label{lem:K5triple}
Let $u_1<\dots<u_5$, let $\varrho\in(u_1,u_2)$ be a zero of $\sum_i(\varrho-u_i)^{-1}$, and put $v_i=(\varrho-u_i)^{-1}$. Then $\sum_iv_i=0$, no $v_i$ vanishes, and for $\psi=v+su$ the conductances are $x_{ij}=v_iv_j+s$. Moreover
\begin{enumerate}
\item[\textup{(a)}] $T\bigl((v_iv_j+s)_{i<j}\bigr)=25\,s^3\,\bigl(5s-|v|^2\bigr)$, where $|v|^2=\sum_iv_i^2$;
\item[\textup{(b)}] $\mathcal Q\bigl((v_iv_j)_{i<j},u\bigr)=100\,\prod_{i=1}^5v_i^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
On $(u_1,u_2)$ the function $\varrho\mapsto\sum_i(\varrho-u_i)^{-1}$ decreases from $+\infty$ to $-\infty$, so $\varrho$ exists, and $(v_j-v_i)/(u_j-u_i)=v_iv_j$.

(a) The Laplacian with the conductances $v_iv_j+s$ has the diagonal entries $\sum_{j\ne i}(v_iv_j+s)=4s-v_i^2$, because $\sum_jv_j=0$. So it is $5s\,I-vv^{\mathsf T}-s\,\mathbf 1\mathbf 1^{\mathsf T}$, which on $\mathbf 1^\perp\ni v$ has the eigenvalue $5s$ with multiplicity three and the eigenvalue $5s-|v|^2$. By the matrix-tree theorem $T$ is one fifth of the product of these four eigenvalues.

(b) For $s=0$ the Laplacian is $-vv^{\mathsf T}$, of rank one. As at a node, all its minors of order three vanish, so $T$ and all $\partial T/\partial x_e$ vanish at $x=(v_iv_j)$, and \eqref{eq:theta} gives
\[
\mathcal Q\bigl((v_iv_j),u\bigr)=-\sum_{W\in\mathcal W}\ \prod_{i=1}^5v_i^{\,d_W(i)}\cdot\frac{(v_{p_W}-v_{q_W})^2}{v_{p_W}^2v_{q_W}^2},
\]
where $d_W(i)$ is the degree of the vertex $i$ in $W$; we have used $u_p-u_q=(v_p-v_q)/(v_pv_q)$. Every vertex has $d_W(i)\ge1$, the two branch vertices have $d_W\ge3$, and $\sum_id_W(i)=12$. So each term is $e_5(v)$ times a polynomial in $v$, homogeneous of degree $5$, and since $\mathcal W$ is invariant under the permutations of the vertices, the right-hand side is $e_5(v)P(v)$ with a symmetric polynomial $P$, homogeneous of degree $5$. This is an identity of polynomials in $v$, with $u_i=\varrho-1/v_i$, and conversely every $v$ with $\sum_iv_i=0$ and no $v_i=0$ arises from some $u$ and $\varrho$. So it suffices to compute $\mathcal Q$ in the ring $R=\mathbb Z[v_1,\dots,v_5]/(e_1)$, a polynomial ring in $v_1,\dots,v_4$.

\emph{$\mathcal Q$ is divisible by $v_5^2$ in $R$.} Expand each term in powers of $v_5$, using $(v_p^{-1}-v_q^{-1})^2$. Since $d_W(5)\ge1$, and $d_W(5)\ge3$ if $5$ is a branch vertex, no term is constant in $v_5$. A term is linear in $v_5$ only in two cases. If $5$ is a leaf of $W$, joined to $k$, then $W'=W\setminus5$ is $K_4$ minus an edge, a theta graph with the same branch vertices, and the sum of these terms over $k$ is $v_5(v_1+\dots+v_4)$ times the sum over the six $W'$. If $5$ is a branch vertex of degree $3$, joined to the three vertices other than $m$, then $F=W\setminus5$ has three edges on $\{1,2,3,4\}$, and $W$ is connected only if $F$ is a spanning tree: otherwise $F$ is a triangle plus an isolated vertex, which is then a leaf of $W$, and $5$ is not a branch vertex. Conversely, for every spanning tree $F$ the graph $W$ has a theta core with the branch vertex $5$, since a core with first Betti number two and a vertex of degree $3$ is a theta graph when two disjoint cycles do not fit into five vertices. The linear term is $v_5\prod_{i\ne m}v_i\prod_iv_i^{d_F(i)}$, and by the multivariate Cayley formula $\sum_F\prod_iv_i^{d_F(i)}=v_1v_2v_3v_4(v_1+\dots+v_4)^2$ the sum of these terms is a multiple of $v_5(v_1+\dots+v_4)$. In $R$ we have $v_1+\dots+v_4=-v_5$, which proves the claim.

\emph{Conclusion.} By symmetry $\mathcal Q$ is divisible by $v_i^2$ for every $i$, hence by $e_5^2$, since the $v_i$ are pairwise non-associated primes of $R$. Both have degree $10$, so $\mathcal Q=\alpha e_5^2$ in $R$ with a constant $\alpha$. At $v=(1,1,1,1,-4)$ only the $W$ with the branch vertex $5$ contribute, each with $(v_p^{-1}-v_q^{-1})^2=\frac{25}{16}$ and the factor $(-4)^{d_W(5)}$. There are $4\cdot16=64$ of them with $d_W(5)=3$, as above, and $12$ with $d_W(5)=4$: one neighbour $k$ of $5$ is a leaf, and the other two edges form one of the three paths on the remaining three vertices. Hence $\mathcal Q=-\frac{25}{16}\bigl(64\cdot(-64)+12\cdot256\bigr)=1600=16\alpha$, and $\alpha=100$.
\end{proof}

\begin{theorem}[Unit lengths]\label{thm:K5unit}
Let $t_{ij}=1$ for all $i<j$, and let $u\in\R^5$ be such that the four differences $u_2-u_1,\dots,u_5-u_1$ are linearly independent over $\mathbb Q$. Then for every $\eta>0$ there is a closed interval $I\subset(0,\eta)$ of positive length such that the real parts of the zeros of $F_{\mathbf 1,u}$ with imaginary part in $I$ form a relatively dense subset of $\R$. In particular the Fourier transform of the permutohedron $\Pi_5$ has non-real zeros, arbitrarily close to the real axis, along every line outside countably many hyperplanes of directions.
\end{theorem}
\begin{proof}
The coordinates of $u$ are distinct, the hypothesis is invariant under permutations of the labels, and these are symmetries of $Z_{\mathbf 1}$; so we may assume $u_1<\dots<u_5$. Let $v$ be as in Lemma~\ref{lem:K5triple}, $x^0=(v_iv_j)$ and $\mathcal Q_0=\mathcal Q(x^0,u)=100\prod_iv_i^2>0$. As in the proof of Proposition~\ref{prop:node}, $E_u(\varphi)=\Phi(X,b)$ with $X_{ij}=(\varphi_j-\varphi_i)/b_{ij}$ and $\Phi(X,b)=T(X)+\mathcal Q(X,b)+O(|X|^8)$. For $\varphi=\rho v+\rho^{5/3}\zeta u$ this is $X=\rho\,(x^0+\rho^{2/3}\zeta\mathbf 1)$. Since $T$ and $\mathcal Q(\cdot,b)$ are homogeneous of degrees $4$ and $6$, Lemma~\ref{lem:K5triple}\textup{(a)} gives
\begin{align*}
\rho^{-6}E_u\bigl(\rho v+\rho^{5/3}\zeta u\bigr)&=25\,\zeta^3\bigl(5\rho^{2/3}\zeta-|v|^2\bigr)+\mathcal Q\bigl(x^0+\rho^{2/3}\zeta\mathbf 1,u\bigr)+O(\rho^2)\\
&\longrightarrow\ -25\,|v|^2\zeta^3+\mathcal Q_0\qquad(\rho\to0),
\end{align*}
uniformly for $\zeta$ in compact subsets of $\C$. The limit has the simple zero $\zeta_0=(\mathcal Q_0/25|v|^2)^{1/3}e^{2\pi i/3}$ in the upper half plane.

Fix $\rho>0$ so small that $\zeta\mapsto E_u(\rho v+\rho^{5/3}\zeta u)$ has exactly one zero in a disc $D$ about $\zeta_0$, with $\overline D$ in the upper half plane and $\rho^{5/3}\sup_D\Imag\zeta<\eta$, and does not vanish on $\partial D$. The function $E_u$ is $2\pi$-periodic in each coordinate of $\varphi$, since $N_{A,u}$ has the frequencies $k\in\{\pm1\}^{10}$ in the variables $\tau_{ij}=\varphi_j-\varphi_i$, and it is invariant under $\varphi\mapsto\varphi+c\mathbf 1$. So it is a function on the torus $\R^5/(2\pi\mathbb Z^5+\R\mathbf 1)$ of dimension four, with the coordinates $\varphi_j-\varphi_1$, and on this torus the flow $x\mapsto xu$ is minimal, by the rational independence of the $u_j-u_1$. Hence the set of $x\in\R$ for which $xu$ lies in a given neighbourhood of $\rho v$ in the torus is relatively dense. If the neighbourhood is small enough, uniform continuity on $\partial D$ and Rouch\'e's theorem give a zero of $\zeta\mapsto E_u(xu+\rho^{5/3}\zeta u)$ in $D$ for each such $x$. Since $E_u(zu)$ is a non-zero multiple of $z^4F_{\mathbf 1,u}(z)$ by \eqref{eq:Ntau}, this is a zero of $F_{\mathbf 1,u}$ at $z=x+\rho^{5/3}\zeta$ with $\zeta\in D$. Its imaginary part lies in $I=\rho^{5/3}\,\Imag\overline D$, and its real part differs from $x$ by a bounded amount. The directions which are excluded satisfy a non-trivial rational relation between the differences of their coordinates.
\end{proof}

\begin{remark}\label{rem:K5unit}
(i) The point $x^0$ is not a node in the sense of Section~\ref{sec:K5}: $\zeta\mapsto T(x^0+\zeta\mathbf 1)$ has a triple zero, and the three zeros of $E_u$ near it leave in the directions of the three cube roots. Two of these are not real whatever the sign of the second order term, so only $\mathcal Q_0\ne0$ is used, and no choice of a vector in a positive plane as in Lemma~\ref{lem:K5hess}\textup{(c)} is needed. The phase $\rho v$ can be approached along the line $\R u$ because for unit lengths the phases live on a torus of dimension four; in Theorem~\ref{thm:K5phase}\textup{(3)} the torus of the ten projected lengths is used.

(ii) By Theorem~\ref{thm:relations}, property \textup{(R)} in a direction can only be gained when the heights acquire integer relations. So for all lengths $t$ on $K_5$ with $K_t\subseteq K_{\mathbf 1}$, in the notation of the proof of Corollary~\ref{cor:intweights}, the function $F_{t,u}$ has a non-real zero for every $u$ outside countably many hyperplanes. The condition says that every integer relation among the vectors $t_{ij}a_{ij}$ is a relation among the $a_{ij}$. Among rational lengths it holds only for the multiples of $\mathbf 1$: for a triangle $i<j<k$ the relation with the coefficients $t_{jk}t_{ik}$, $t_{ij}t_{ik}$, $-t_{ij}t_{jk}$ forces $t_{ij}=t_{jk}=t_{ik}$. For other integral lengths the conductances $t_{ij}v_iv_j$ do not give a Laplacian of rank one, and we have no substitute; see Question~\ref{q:onedir} of Section~\ref{subsec:questions}.

(iii) The zero of $F_{Z_{K_5}(1),u'}$ certified in Appendix~\ref{sec:eff}, which gives a zero of $F_{\Pi_5,u'}$ after doubling, lies in one explicit rational direction, with an explicit disc. Theorem~\ref{thm:K5unit} is not effective, but covers almost every direction.
\end{remark}

\section{An effective version}\label{sec:eff}

The proof of Theorem~\ref{conj:schottky} is indirect (Remark~\ref{rem:where}), but its main step can be turned into an explicit construction. Let $A$ consist of integral vectors, let the lengths $t_l$ be positive integers (rational lengths reduce to this case by scaling), and let $u$ satisfy $b_l=\ip{a_l}u>0$ for all $l$.

\begin{theorem}[Explicit non-real zeros]\label{thm:effective}
Let $\psi\in\R^n$, $x_l=t_l\ip{a_l}\psi/b_l$, $c$ the coefficient of $s^2$ in $T(x+st)$ and $\mathcal Q_0=\mathcal Q(x,u)$, and assume $c\,\mathcal Q_0>0$. Put $\zeta_0=i\sqrt{\mathcal Q_0/c}$, $g_r(\zeta)=r^{-n-2}E_u(r\psi+r^2\zeta u)$ and $\delta(r)=\sup_{|\zeta-\zeta_0|\le|\zeta_0|/2}|g_r(\zeta)-c\zeta^2-\mathcal Q_0|$. If $\delta(r)<\frac34|\mathcal Q_0|$ for some $r>0$, then for every sufficiently large $M\in\mathbb N$, with $k_M\in\mathbb Z^n$ a nearest integral point to $Mu$ and $u_M=(r\psi+2\pi k_M)/(2\pi M)$, the function $F_{Z(A\cdot t),u_M}$ has exactly one zero in the disc $|z-2\pi M-r^2\zeta_0|<r^2|\zeta_0|/2$, which lies in the upper half-plane.
\end{theorem}
\begin{proof}
On the circle $|\zeta-\zeta_0|=|\zeta_0|/2$ we have $|c\zeta^2+\mathcal Q_0|=|c|\,|\zeta-\zeta_0|\,|\zeta+\zeta_0|\ge\frac34|\mathcal Q_0|>\delta(r)$. Since the $a_l$ are integral and the $t_l$ are integers, $N_{A,u'}$ is $2\pi$-periodic in each variable and $t_l\ip{a_l}{2\pi k}\in2\pi\mathbb Z$ for $k\in\mathbb Z^n$, so $E_{u'}(\varphi+2\pi k)=E_{u'}(\varphi)$ for every direction $u'$. For $z=2\pi M+r^2\zeta$ we have $zu_M=r\psi+2\pi k_M+r^2\zeta u_M$, so by \eqref{eq:Ntau} $F_{Z(A\cdot t),u_M}(z)$ is a non-zero multiple of $z^{-n}E_{u_M}(r\psi+r^2\zeta u_M)=z^{-n}r^{n+2}g_{r,M}(\zeta)$, where $g_{r,M}$ is defined like $g_r$ with $u_M$ in place of $u$. Since $|u_M-u|=O(1/M)$, the orientation of the generators is the same for $u$ and $u_M$, and $E_{u'}(\varphi)$ depends on $u'$ only through the factors $1/\ip{a_l}{u'}$ and through $\varphi$, we have $g_{r,M}\to g_r$ uniformly on the disc $|\zeta-\zeta_0|\le|\zeta_0|/2$, with an explicit rate. By Rouch\'e's theorem, for large $M$ the function $g_{r,M}$ has exactly one zero $\zeta$ in the open disc, as $c\zeta^2+\mathcal Q_0$ has. Then $\Imag\zeta>|\zeta_0|/2$, and the corresponding zero $z=2\pi M+r^2\zeta$ of $F_{Z(A\cdot t),u_M}$ has $\Imag z>r^2|\zeta_0|/2$.
\end{proof}

For the excluded systems $K_5$, $K_{3,3}\subset G\subset K_6$ and $R_{10}$ the data of the proofs of Theorems~\ref{thm:K5all}, \ref{thm:K33all} and~\ref{thm:rank5} satisfy the hypothesis for suitable parameters, by the argument of Proposition~\ref{prop:node}(b), and $\delta(r)$ can be bounded explicitly by Cauchy's inequality; so for these systems, with integral weights, a direction and a disc containing a non-real zero are obtained by a finite computation. For instance, for the graphical zonotope $Z_{K_5}(1)=2\Pi_5-6(1,1,1,1,1)$ with unit weights the direction $u'=(1,\frac{157399}{100000},\frac{3902047}{1000000},\frac{1214551}{500000},-\frac{939987}{500000})$ gives a zero $z=6283.18720333706\ldots+0.00533163575\ldots\,i$ of $F_{Z_{K_5}(1),u'}$, so $2z$ is a zero of $F_{\Pi_5,u'}$; the zero is certified in interval arithmetic (ancillary file \texttt{cert\_effective\_zeros.py}). Closed-form bounds on the parameters in terms of the weights, and an explicit treatment of the limits in Proposition~\ref{prop:faces} and Theorem~\ref{thm:projection} for a general non-Jacobian, remain to be done.

Certified zeros for rational weights can be moved to unit weights by subdividing edges. In the following, $F_{K,u}$ is defined by the formula of the introduction for every $u\ne0$, not only for unit vectors.

\begin{proposition}[Subdivision]\label{prop:subdiv}
Let $G$ be a graph, and let $H$ be obtained by replacing every edge $e=ij$ by a path of $k_e\ge1$ edges with weights $\lambda_{e,1},\dots,\lambda_{e,k_e}>0$. Give $G$ the weights $\mu_e=\bigl(\sum_s\lambda_{e,s}^{-1}\bigr)^{-1}$. For $u\in\R^{V(G)}$ let $\tilde u\in\R^{V(H)}$ be its harmonic extension along the paths, so that $\lambda_{e,s}$ times the difference of $\tilde u$ along the $s$-th edge of the path of $e$ equals $\mu_e(u_i-u_j)$ for every $s$. Then
\[
F_{Z_H(\lambda),\tilde u}(z)=F_{Z_G(\mu),u}(z)\prod_{e=ij}\operatorname{sinc}\bigl(\mu_e(u_i-u_j)z\bigr)^{k_e-1}.
\]
In particular both functions have the same non-real zeros, with multiplicities.
\end{proposition}
\begin{proof}
It suffices to subdivide one edge $e=ij$ by a vertex $v$ into two edges $e'=iv$, $e''=vj$ with weights $\alpha$, $\beta$. Then $\mu_e=\alpha\beta/(\alpha+\beta)$, $\tilde u_v=(\alpha u_i+\beta u_j)/(\alpha+\beta)$, and the generators of $e'$, $e''$ and $e$ have the same height $\eta=\mu_e(u_i-u_j)$ in the direction. Take a generic lift for $G$ and give $e'$, $e''$ lifts which add up to that of $e$. The bases of $H$ are the sets $S\cup\{e',e''\}$ for the spanning trees $S\cup\{e\}$ of $G$, with the signs of $G$, and the sets $S_0\cup\{e'\}$, $S_0\cup\{e''\}$ for the spanning trees $S_0$ of $G$ not containing $e$, where the omitted new edge has the sign of $e$. So the cosine phases in \eqref{eq:tileformula} agree. A term of the first kind is the term of $G$ multiplied by $(\alpha\beta/\mu_e)\operatorname{sinc}(\eta z)$. The two terms of the second kind together are the term of $G$ multiplied by $(\alpha+\beta)\operatorname{sinc}(\eta z)$. Since $\alpha\beta/\mu_e=\alpha+\beta$, the right-hand side of \eqref{eq:tileformula} for $H$ is $(\alpha+\beta)\operatorname{sinc}(\eta z)$ times that for $G$. Comparing the values at $z=0$ gives the assertion.
\end{proof}

For rational weights $\rho_e>0$ choose $L>0$ such that all $k_e=L/\rho_e$ are integers, and subdivide each edge $e$ into $k_e$ edges of weight $1$. Then $\mu_e=\rho_e/L$, and $F_{Z_G(\rho/L),Lu}=F_{Z_G(\rho),u}$. So Proposition~\ref{prop:subdiv} moves every certified non-real zero of Theorem~\ref{thm:effective} for $Z_G(\rho)$, with its disc, to the graphical zonotope with unit weights of a subdivision of $G$.

\subsection{The Jensen defect and escaping zeros}\label{subsec:escape}
Theorem~\ref{thm:effective} finds a non-real zero, but not how far out it lies. The following shows that no bound for its position can be given in terms of the mean amount of non-reality alone. Let $u$ satisfy $b_l=\ip{a_l}u>0$ for all $l$, let $N=N_{A,u}=\sum_kc_ke^{i\ip k\tau}$ be as in \eqref{eq:Ntau}, $c=c_{(-1,\dots,-1)}\ne0$, and put
\[
\delta_A(u)=\int_{[0,2\pi]^m}\log|N(\theta)|\,\frac{d\theta}{(2\pi)^m}-\log|c| .
\]
This depends on $A$ and $u$, but not on the lengths $t$.

\begin{proposition}[The Jensen defect]\label{prop:jensendefect}
Let $t\in(0,\infty)^m$ and $\beta_l=t_lb_l$, and let $\mathcal Z^+$ be the zeros of $F_{Z(A\cdot t),u}$ in the upper half-plane, with multiplicity.
\begin{enumerate}
\item[\textup{(a)}] The limit $J=\lim_{X\to\infty}\frac1{2X}\int_{-X}^X\log|N(x\beta)|\,dx$ exists, and
\[
J-\log|c|=2\pi\lim_{X\to\infty}\frac1{2X}\sum_{\rho\in\mathcal Z^+,\ |\Real\rho|<X}\Imag\rho .
\]
\item[\textup{(b)}] If $\beta_1,\dots,\beta_m$ are linearly independent over $\mathbb Q$, the right hand side of \textup{(a)} equals $\delta_A(u)$. It is positive if $P_A$ is not real stable, and $0$ if $P_A$ is real stable.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is Jensen's formula for almost periodic functions, in the form of Jessen and Tornehave \cite{JT45}, applied to the exponential polynomial $N(z\beta)$ with real frequencies; the zeros of $N(z\beta)$ are the zeros of $F_{Z(A\cdot t),u}$ together with a zero of order $n$ at the origin. (b) For frequencies which are linearly independent over $\mathbb Q$, the mean value of $\log|N(x\beta)|$ along the line equals the mean value of $\log|N|$ over the torus $(\R/2\pi\mathbb Z)^m$, by Jessen's generalization of Jensen's formula \cite{Jes33}; so $J=\delta_A(u)+\log|c|$. If $P_A$ is not real stable, Theorem~\ref{thm:stabcrit} ((i$'$)$\Rightarrow$(ii)) shows that $F_{Z(A\cdot t),u}$ has a non-real zero, so $\mathcal Z^+\neq\emptyset$; since $N(z\beta)$ is almost periodic in horizontal strips, Bohr's theorem and Rouch\'e's theorem, as in the proof of Theorem~\ref{thm:K5phase}\textup{(3)}, give zeros near the translates of a non-real zero by a relatively dense set of real numbers, with imaginary parts bounded below; so the right hand side of (a) is positive. If $P_A$ is real stable, all zeros are real by Theorem~\ref{thm:stabframe}.
\end{proof}

So the mean non-reality of the zeros is the same for all lengths with $\mathbb Q$-independent heights. The position of the first non-real zero is not.

\begin{theorem}[Non-real zeros escape, the defect stays]\label{thm:escape}
Let $A\notin\mathcal C$, and fix a direction $u$ with $b_l=\ip{a_l}u>0$ for all $l$ \textup{(}after reorienting\textup{)} for which $P_A$ is not real stable; such $u$ exists by Theorem~\ref{thm:stabcrit}. Let $B\in\B(A)$ be a basis, let $p_1,\dots,p_m$ be distinct primes, $s_l=\sqrt{p_l}/b_l$, and for $\gamma\ge0$ let $t_l(\gamma)=s_l$ for $l\in B$ and $t_l(\gamma)=\gamma s_l$ for $l\notin B$. Write $F_\gamma=F_{Z(A\cdot t(\gamma)),u}$. Then there are $\kappa>0$ and $\gamma_0>0$ such that:
\begin{enumerate}
\item[\textup{(a)}] for $0<\gamma<\gamma_0$, all zeros of $F_\gamma$ in the disc $|z|\le\kappa\,\gamma^{-1/2}$ are real;
\item[\textup{(b)}] for every rational $\gamma>0$,
\[
2\pi\lim_{X\to\infty}\frac1{2X}\sum_{F_\gamma(\rho)=0,\ |\Real\rho|<X,\ \Imag\rho>0}\Imag\rho=\delta_A(u)>0,
\]
independently of $\gamma$;
\item[\textup{(c)}] for $\gamma=0$, $Z(A\cdot t(0))$ is the parallelotope $\sum_{l\in B}s_l[-a_l,a_l]$ of the same dimension $n$, $F_0(z)=\prod_{l\in B}\operatorname{sinc}(\sqrt{p_l}\,z)$, and all its zeros are real.
\end{enumerate}
In particular this applies to the graphical zonotope of every non-planar graph $G$ and every spanning tree $B$ of $G$.
\end{theorem}
\begin{proof}
Let $\beta_l(\gamma)=t_l(\gamma)b_l$, so $\beta_l=\sqrt{p_l}$ for $l\in B$ and $\beta_l=\gamma\sqrt{p_l}$ otherwise, and $g_\gamma(z)=N(z\beta(\gamma))$, which by \eqref{eq:Ntau} is a non-zero constant times $z^nF_\gamma(z)$ for $\gamma>0$. In the sum defining $N$, every basis $S\ne B$ contains some $l\notin B$, whose factor $\sin(\gamma\sqrt{p_l}z)$ tends to $0$; hence $g_\gamma\to g_0=C\prod_{l\in B}\sin(\sqrt{p_l}z)$ with $C=|\det A_B|\prod_{l\in B}b_l^{-1}\ne0$, and (c) follows.

(a) The zeros of $g_0$ are $0$, of order $n$, and the simple zeros $k\pi/\sqrt{p_l}$, $k\in\mathbb Z\setminus0$, $l\in B$; they are distinct, since $k^2p_{l'}\ne k'^2p_l$ for $l\ne l'$. For $|k\pi/\sqrt{p_l}|,|k'\pi/\sqrt{p_{l'}}|\le3R$,
\[
\Bigl|\frac{k\pi}{\sqrt{p_l}}-\frac{k'\pi}{\sqrt{p_{l'}}}\Bigr|=\frac{\pi\,|k^2p_{l'}-k'^2p_l|}{\sqrt{p_lp_{l'}}\,(|k|\sqrt{p_{l'}}+|k'|\sqrt{p_l})}\ge\frac{c_0}{R}
\]
when $kk'>0$, with $c_0>0$ depending only on the primes, which we also take smaller than the distance $\pi/\max_l\sqrt{p_l}$ of the non-zero zeros from $0$; zeros of opposite signs are even farther apart. Let $R\ge1$, $0<\eta<c_0/3$, and let $\mathcal D$ be the union of the discs of radius $\eta/R$ about the zeros of $g_0$ in $|z|\le3R$; every zero of $\sin(\sqrt{p_l}z)$ within distance $\eta/R$ of a point with $|z|\le2R$ is among their centres. For $z\notin\mathcal D$ with $|z|\le2R$ and $l\in B$ we have $|\sin(\sqrt{p_l}z)|\ge c_1(\eta/R)\,e^{\sqrt{p_l}|\Imag z|}$, using $|\sin w|\ge c\,\min(1,\operatorname{dist}(w,\pi\mathbb Z))\,e^{|\Imag w|}$. Let $S\ne B$ be a basis and $j=|S\setminus B|=|B\setminus S|\ge1$. The phase of the cosine in the term of $S$ contains the $\beta_l$, $l\notin S$, so its modulus is at most $\exp\bigl((\sum_{l\in B\setminus S}\sqrt{p_l}+\gamma\sum_{l\notin B}\sqrt{p_l})|\Imag z|\bigr)$, and $|\sin(\gamma\sqrt{p_l}z)|\le\gamma\sqrt{p_l}|z|e^{\gamma\sqrt{p_l}|\Imag z|}$. Dividing by $g_0$, the exponential factors of $B\setminus S$ cancel, and the term of $S$ is at most $|g_0(z)|\cdot C_2\bigl(\gamma R^2/\eta\bigr)^je^{C_3\gamma R}$. The term of $B$ differs from $g_0$ by the factor $\cos\bigl(\sum_{l\notin B}\varepsilon^B_l\gamma\sqrt{p_l}z\bigr)$, which is $1+O\bigl((\gamma R)^2e^{C_3\gamma R}\bigr)$. Hence, for $|z|\le2R$ outside $\mathcal D$,
\[
|g_\gamma(z)-g_0(z)|\le C_4\bigl(\gamma R^2/\eta+(\gamma R)^2\bigr)e^{C_3\gamma R}\,|g_0(z)|<|g_0(z)|
\]
if $R=\kappa\gamma^{-1/2}$ with $\kappa$ small and $\gamma<\gamma_0$. The discs of $\mathcal D$ number $O(R)$ and have radius $\eta/R$, so there is $R'\in[R,2R]$ with $\{|z|=R'\}\cap\mathcal D=\emptyset$. By Rouch\'e's theorem $g_\gamma$ has no zeros in $|z|<R'$ outside $\mathcal D$, exactly one zero in each disc about a non-zero zero of $g_0$, and $n$ zeros in the disc about $0$, which are the zero of order $n$ of $g_\gamma$ at the origin. The disc about a real zero is symmetric with respect to the real axis and $g_\gamma$ is real on $\R$, so the single zero in it is real. Hence all zeros of $F_\gamma$ in $|z|<R'$, in particular in $|z|\le\kappa\gamma^{-1/2}$, are real.

(b) For rational $\gamma>0$ the numbers $\beta_l(\gamma)$ are non-zero rational multiples of the square roots of distinct primes, hence linearly independent over $\mathbb Q$ \cite{Bes40}. Proposition~\ref{prop:jensendefect}(b) applies, and its right hand side does not depend on $\gamma$.

For the last statement: if $G$ is not planar, then by Theorem~\ref{thm:intrograph}(b) some $Z_G(\lambda)$ fails property (R), so $A_G\notin\mathcal C$, and the bases of $A_G$ are the spanning trees.
\end{proof}

\begin{remark}\label{rem:escape}
(a) The defect $\delta_A(u)$ does not depend on the lengths. The mean of $\Imag\rho$ over the zeros $\rho\in\mathcal Z^+$ in Proposition~\ref{prop:jensendefect}(a), multiplied by $2\pi$, equals $\delta_A(u)$ whenever the heights are linearly independent over $\mathbb Q$, in particular for every rational $\gamma>0$, and it is $0$ for the limit function $g_0$ at $\gamma=0$, which has only real zeros. For other $\gamma>0$ we make no claim. Meanwhile the first non-real zero moves out to distance at least $\kappa\gamma^{-1/2}$, while the real zeros of the tree part stay at bounded positions; this is not an overall rescaling. Every effective bound on the size of a non-real zero, as asked for in item~\ref{q:effective} of Section~\ref{subsec:questions}, must therefore involve a measure of the degeneracy of the lengths, and cannot be a function of $\delta_A(u)$ alone.

(b) The statement is for a fixed direction $u$; we do not claim that the first non-real zero escapes when the direction is optimized for each $\gamma$. Nor do we claim that the exponent $\frac12$ is optimal: the estimate above uses the worst case $|\sin(\sqrt{p_l}z)|\gtrsim\eta/R$ near the zeros of $g_0$, and the first non-real zero may well lie farther out.

(c) The only property of graphs used in Theorem~\ref{thm:escape} is the existence of one direction in which $P_A$ is not real stable. The construction works for every family $A\notin\mathcal C$ and every basis of it.
\end{remark}

\section{Certificate for Appendix~\ref{sec:K5phase}}\label{app:K5phase}
The polynomial identities used in Lemmas~\ref{lem:K5equal} and~\ref{lem:K5hess} are verified by the ancillary script \texttt{k5\_phase/verify.py} (SymPy, exact arithmetic in $\mathbb Z[a,b,c,d]$). It forms the $120$ coefficients $w_p$ for $u=(0,a,a+b,a+b+c,a+b+c+d)$, checks the eleven coefficient identities of the factorization of $P(q)$, prints the numbers of monomials and the extreme coefficients of $A$, $2A+C\mp2B$ and $2A-C$, and checks the $55$ entries of $H$ against the closed formulas of Lemma~\ref{lem:K5hess}(b). The analytic steps of the proof of Theorem~\ref{thm:K5phase} (the limit and the applications of Rouch\'e's theorem) are not part of the certificate.

\end{document}